\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,enumitem,xcolor}
\definecolor{paperlink}{RGB}{0,0,114}
\usepackage[colorlinks=true,linktoc=all,linkcolor=paperlink,citecolor=paperlink,urlcolor=paperlink,pdfstartview=Fit]{hyperref}
\hypersetup{
 pdftitle={Multiple q-Zeta Values in Tautological Integrals on Hilbert Schemes of Points},
 pdfauthor={Yexu Xing}
}
\hypersetup{bookmarksdepth=2}
\setlist[enumerate]{leftmargin=2.1em,label=\textup{(\roman*)},itemsep=2pt,topsep=4pt}
\newtheorem{main}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{cor}[lemma]{Corollary}
\newcommand{\QM}{\mathrm{QM}}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\PP}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\qspace}[1]{\mathbf{qMZV}_{\le #1}}
\newcommand{\E}{\mathcal E}
\newcommand{\F}{\mathcal F}
\newcommand{\T}{\mathcal T}

\newcommand{\bk}{\mathbf k}
\newcommand{\bs}{\mathbf s}
\newcommand{\dd}{\mathrm d}

\newcommand{\CT}{\operatorname{CT}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\td}{\operatorname{td}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\D}{\mathcal D}

\newcommand{\eqp}[2]{\mathbf{qMZV}_{\le #1}^{(#2)}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Multiple $q$-Zeta Values in Tautological Integrals\\[3pt]on Hilbert Schemes of Points}
\author{Yexu Xing}
\date{}
\begin{document}
\makeatletter
\begin{center}
 \vspace*{8pt}
 {\LARGE\@title\par}
 \vspace{13pt}
 {\large\@author\par}
\end{center}
\makeatother
\begin{abstract}
We study normalized generating series for tautological integrals on Hilbert schemes of points on smooth projective surfaces, allowing independently twisted Ext insertions. We examine how a Hirzebruch refinement affects weight bounds in Okounkov's algebra of multiple $q$-zeta values and the parity of the weights in the half-canonical case. We also investigate how intersection numbers on the surface govern the quasimodularity of entire families of mixed moments and cumulants.
\end{abstract}

\section{Introduction and main results}\label{sec:main}
Okounkov asked whether normalized integrals of tautological Chern characters on Hilbert schemes of points admit expressions in multiple $q$-zeta values of bounded weight~\cite[Conjecture 2]{O}. For a half-canonical line bundle he also predicted the parity of the weights. We prove both assertions in ordinary cohomology using Okounkov's prescribed letters.

Theorem~\ref{th:ext} gives the general weight bound. It allows independent line bundle twists and specializes to Okounkov's problem (Theorem~\ref{th:main}), its Hirzebruch refinement (Theorem~\ref{th:refined}) and the mixed integrals of Theorem~\ref{th:mixed}. Theorem~\ref{th:odd} identifies possible obstructions to quasimodularity for connected series with an odd Ext index. Theorems~\ref{th:qin} and~\ref{th:twistedqm} give criteria for entire families of moments and cumulants.

\subsection{Tautological integrals and the weight filtration}
Let $S$ be a smooth complex projective surface with tangent bundle $TS$ and canonical line bundle $K_S$. Fix a line bundle $L$ on $S$. We work in rational cohomology and write $H^*(X)$ for the cohomology ring of a space $X$. For a vector bundle $V$ with Chern roots $x_1,\ldots,x_d$, write $c(V)=\prod_a(1+x_a)$ for its total Chern class, $c_i(V)$ for its $i$th Chern class and $\td(V)$ for its Todd class. We measure degree in complex codimension. For $\alpha\in H^*(X)$ we write $[\alpha]_b$ for its component in $H^{2b}(X)$. The Chern character is
\[
 \ch(V)=\sum_{k\ge0}\ch_k(V),\qquad
 \ch_k(V)=\frac{1}{k!}\sum_{a=1}^d x_a^k,\qquad \ch_0(V)=d.
\]
Write $K=c_1(K_S)$ and $\lambda=c_1(L)$.\phantomsection\label{nt:K} We abbreviate $c_i(TS)$ and $\td(TS)$ to $c_i(S)$ and $\td(S)$. Write $e(S)=\int_S c_2(S)$ for the topological Euler characteristic. For divisor classes $u,v$ put $u\cdot v=\int_S uv$. In numerical formulas $K^2$ means $K\cdot K$.

For an integer $n\ge0$ let $X_n=S^{[n]}$ be the Hilbert scheme of subschemes of length $n$ on $S$. Write $\mathcal Z_n\subset S\times X_n$ for the universal family and $\pi_S,\pi_X$ for its projections to the two factors. With $\pi_S^*$ denoting pullback and $(\pi_X)_*$ direct image of sheaves, put
\[
 T_n=TX_n,\qquad E_n=L^{[n]}=(\pi_X)_*\pi_S^*L .
\]
These are the tangent bundle of rank $2n$ and the tautological bundle of rank $n$, respectively. We take $X_0$ to be a point and $E_0=0$. Integration over $X_n$ selects codimension $2n$.

\paragraph{Moments and connected series.}
Let $q$ and $z$ be independent formal variables, and let $\Q[[q,z^2]]$ denote the ring of formal series in $q$ and $z^2$ over the rationals. We write $[m]f$ for the coefficient of a monomial $m$ in a series $f$, allowing Laurent monomials when appropriate. For a condition $A$, $\mathbf1_A$ is one if $A$ holds and zero otherwise. For the Chern roots of $V$ as above, define\phantomsection\label{nt:hir}
\[
 h(t)=\frac{t}{2}\coth\frac{t}{2},\quad h(0)=1,\qquad
 Q_z(x)=h(zx)+xh(z),\qquad \T_z(V)=\prod_{a=1}^d Q_z(x_a).
\]
The class $\T_z(V)$ is a series in $z^2$ with $\T_0(V)=c(V)$.

Fix a nonempty list $\bk=(k_1,\ldots,k_r)$ of nonnegative integers. The positions are labelled, even when some indices coincide.\phantomsection\label{nt:weights} Put
\[
 D=\sum_{i=1}^r k_i,\qquad W=\sum_{i=1}^r(k_i+2)=D+2r.
\]
Let $\F^{\bk}_{S,L}(q,z)$ denote the normalized moment and $F^{\bk}_{S,L,g}(q)$ its coefficient of $z^{2g}$ for $g\ge0$. Explicitly,
\begin{equation}\label{eq:moment}
 \F^{\bk}_{S,L}(q,z)=
 \frac{\sum_{n\ge0}q^n\int_{X_n}\T_z(T_n)\prod_{i=1}^r\ch_{k_i}(E_n)}
 {\sum_{n\ge0}q^n\int_{X_n}\T_z(T_n)}
 =\sum_{g\ge0}F^{\bk}_{S,L,g}(q)z^{2g}\,.
\end{equation}
The denominator has constant term one in $q$, so the quotient lies in $\Q[[q,z^2]]$. With $S,L$ fixed we write $\F^{\bk}=\F^{\bk}_{S,L}$ and $F^{\bk}_g=F^{\bk}_{S,L,g}$. Thus $\F^{\bk}$ is a series in two variables and $F^{\bk}_g=[z^{2g}]\F^{\bk}$ is a series in $q$ alone.

For an integer $h\ge0$ put $[h]=\{1,\ldots,h\}$, with $[0]=\varnothing$. For $I\subseteq[r]$ let $\bk_I$ be the corresponding sublist. Introduce commuting variables $t_i$ with $t_i^2=0$ and put $t_I=\prod_{i\in I}t_i$. Empty products equal one. The connected series $C^{\bk}=C^{\bk}_{S,L}$ is the joint cumulant of the labelled insertions. We define it and its coefficients $C^{\bk}_g=C^{\bk}_{S,L,g}$ by
\begin{equation}\label{eq:connected}
 C^{\bk}(q,z)=[t_{[r]}]\log\bigg(1+\sum_{\varnothing\ne I\subseteq[r]}t_I\F^{\bk_I}(q,z)\bigg),
 \qquad C^{\bk}_g=[z^{2g}]C^{\bk}(q,z).
\end{equation}
In particular the logarithm precedes the extraction of $[z^{2g}]$. With two insertions of indices $k,l$ this gives
\[
 C_g^{(k,l)}=F_g^{(k,l)}-\sum_{a=0}^g F_a^{(k)}F_{g-a}^{(l)}.
\]
In general, exponentiating gives $\F^{\bk}=\sum_\pi\prod_{I\in\pi}C^{\bk_I}$ over all set partitions $\pi$ of $[r]$. We use this same rule for every labelled list, assigning one variable to each position and using the moment of the corresponding sublist in each summand of~\eqref{eq:connected}.

\paragraph{Okounkov's weight filtration.}\phantomsection\label{nt:words}
For an integer $a\ge1$ put $p_{2a}(x)=x^a$ and $p_{2a+1}(x)=x^a(1+x)$. We call $p_s(x)/(1-x)^s$ the letter of weight $s$ for $s\ge2$. For a word $\bs=(s_1,\ldots,s_b)$ of integers $s_i\ge2$, its weight $|\bs|$ and multiple $q$-zeta value $Z(\bs)$ are given by~\cite[\S\S1.2--1.3]{O}
\[
 |\bs|=\sum_{i=1}^b s_i,\qquad
 Z(\bs)=\sum_{n_1>\cdots>n_b>0}\prod_{i=1}^b
          \frac{p_{s_i}(q^{n_i})}{(1-q^{n_i})^{s_i}}.
\]
We write $Z(s)$ for the one-letter series and set $Z(\varnothing)=1$, $|\varnothing|=0$.

For a nonnegative integer $w$ and an integer $a$ define two subspaces of $\Q[[q]]$ by
\begin{equation}\label{eq:filtration}
\begin{aligned}
 \qspace{w}
    &=\operatorname{Span}_{\Q}\{Z(\bs)\mid |\bs|\le w\},\\
 \eqp{w}{a}
    &=\operatorname{Span}_{\Q}\{Z(\bs)\mid |\bs|\le w,\ |\bs|\equiv a\pmod 2\}.
\end{aligned}
\end{equation}
The subscript bounds the weight of every word in a finite rational linear combination. The optional superscript restricts those weights to the parity of $a$. For example,
\[
 \qspace{3}=\operatorname{Span}_{\Q}\{1,Z(2),Z(3)\},\qquad
 \eqp{3}{0}=\operatorname{Span}_{\Q}\{1,Z(2)\},\qquad
 \eqp{3}{1}=\Q Z(3).
\]
We require only the existence of such an expression. We assume neither linear independence across weights nor uniqueness of the expression.

To express single letters as divisor sums, put\phantomsection\label{nt:allLam}~$\mathsf L_b=\sum_{n,d\ge1}d^{b-1}q^{nd}$ for integers~$b\ge2$. The coefficients of~$x^d$ in the letters of weights three and five are~$d^2$ and~$(d^4-d^2)/12$. Thus~$Z(3)=\mathsf L_3$ and~$Z(5)=(\mathsf L_5-\mathsf L_3)/12$. Passing to powers of~$d$ preserves parity but can introduce lower weights.

At $z=0$, G\"ottsche's Euler product~\cite[\S2.4]{O} gives
\begin{equation}\label{eq:original}
 F_0^{\bk}=
 \frac{\sum_{n\ge0}q^n\int_{X_n} c(T_n)\prod_i\ch_{k_i}(E_n)}
 {\prod_{m\ge1}(1-q^m)^{-e(S)}}\,,
\end{equation}
where the denominator is the generating series of the Euler characteristics of the $X_n$.

\subsection{A line bundle twist and the Hirzebruch refinement}
Okounkov's formulation~\cite[\S\S2.2--2.5]{O} allows a second line bundle $M$ on $S$, independent of $L$. Put $\mu=c_1(M)$.\phantomsection\label{nt:mu} Let $p:S\times X_n\to X_n$ be the projection and suppress pullbacks from $S$. Denote the ideal sheaf of $\mathcal Z_n$ by $\mathfrak I_n$. Write $[\mathcal G]$ for the $K$-theory class of a coherent sheaf $\mathcal G$, and put $\mathcal U_n=[\mathcal O_{\mathcal Z_n}]=1-[\mathfrak I_n]$. In $K$-theory we use derived products, write $\vee$ for derived duality and $p_!$ for derived pushforward. The diagonal restriction $T_n(M)$ of the Ext class of Carlsson and Okounkov~\cite[\S\S1.2--1.3]{CO} is
\begin{equation}\label{eq:ext}
 T_n(M)=p_!\big(M(\mathcal U_n+\mathcal U_n^\vee-\mathcal U_n^\vee\mathcal U_n)\big).
\end{equation}
For a subscheme $Z$ with ideal $I_Z$, let $\chi(M)$ be the alternating sum of the cohomology groups of $M$ and $\chi(I_Z,I_Z\otimes M)$ the alternating sum of the corresponding Ext groups. The fiber class is $\chi(M)-\chi(I_Z,I_Z\otimes M)$. Its rank is $2n$ by~\cite[\S1.3]{CO}, and $T_n(\mathcal O_S)=T_n$ by~\cite[Proposition 2.2]{EGL}. For virtual bundles we use $c(A-B)=c(A)/c(B)$ and $\ch(A-B)=\ch(A)-\ch(B)$.

Put $e_M(S)=\int_S c_2(TS\otimes M)=e(S)+\int_S(\mu^2-K\mu)$. The trace formula~\cite[Corollary 1 and \S2.1.2]{CO} gives
\[
 \sum_{n\ge0}q^n\int_{X_n}c(T_n(M))=\prod_{d\ge1}(1-q^d)^{-e_M(S)}.
\]
Write $F^{\bk}_{S,L;M}$ for the normalized moment at $z=0$ with twist $M$ after the semicolon. Thus
\begin{equation}\label{eq:twisted}
 F^{\bk}_{S,L;M}(q)=
 \frac{\sum_{n\ge0}q^n\int_{X_n}c(T_n(M))\prod_{i=1}^r\ch_{k_i}(E_n)}
 {\prod_{d\ge1}(1-q^d)^{-e_M(S)}}.
\end{equation}
The corresponding connected series uses the same twist for every sublist,\phantomsection\label{nt:twc}
\[
 C^{\bk}_{S,L;M}(q)=[t_{[r]}]\log\bigg(1+
      \sum_{\varnothing\ne I\subseteq[r]}t_I F^{\bk_I}_{S,L;M}(q)\bigg).
\]
For $M=\mathcal O_S$ these series are $F^{\bk}_{S,L,0}$ and $C^{\bk}_{S,L,0}$, respectively.

\begin{main}\label{th:main}
Let $S$ be a smooth complex projective surface and $L,M$ line bundles on $S$. For every nonempty list $\bk=(k_1,\ldots,k_r)$ of nonnegative integers, put $W=\sum_i(k_i+2)$. The normalized moment and its connected series satisfy
\[
 F^{\bk}_{S,L;M},\ C^{\bk}_{S,L;M}\in\qspace{W}.
\]
If $2\lambda=K$, each series admits an expression using only words of weight at most $W$ and of the same parity as $W$.
\end{main}
This gives the filtered non-equivariant form of~\cite[Conjecture 2]{O} at scalar mass one. In~\eqref{eq:COtrace} we explain how the auxiliary mass parameter packages the Chern classes of $T_n(M)$. The parity condition holds whenever $L^{\otimes2}\cong K_S$, with no restriction on $M$. For $M=\mathcal O_S$ the moment bound is~\cite[Conjecture 1.1]{AQ}.

For a single odd index~$k$, the bound~$k+2$ is sharp precisely when~$K\cdot(2\mu-K)\ne0$. In particular, the quadric~$\PP^1\times\PP^1$ with~$L=\mathcal O(-1,-1)$ and~$M=\mathcal O_S$ attains all these bounds. We prove this in Appendix~\ref{sec:oddcusp} by computing radial limits.

We first refine the integral for $M=\mathcal O_S$. The next three theorems use the ordinary tangent bundle. Theorem~\ref{th:ext} then allows independent twists in the characteristic class and in the insertions.

\begin{main}\label{th:refined}
For $S,L,\bk,W$ as in Theorem~\ref{th:main} and every integer $g\ge0$, the coefficients of $z^{2g}$ in the normalized moment~\eqref{eq:moment} and its connected series~\eqref{eq:connected} satisfy
\[
 \begin{aligned}
 F_g^{\bk},\ C_g^{\bk}&\in\qspace{W+2g},\\
 F_g^{\bk},\ C_g^{\bk}&\in\eqp{W+2g}{W}&&\text{if }2\lambda=K.
 \end{aligned}
\]
\end{main}
By~\eqref{eq:filtration}, the superscript $(W)$ allows only even weights when $W$ is even and only odd weights when $W$ is odd. This restriction is the same at every order $g$.

\subsection{Mixed integrals and quasimodularity}
Let $r,\ell\ge0$ with $r+\ell>0$. Choose line bundles $L_1,\ldots,L_r$ on $S$, with repetitions allowed, and put $\lambda_i=c_1(L_i)$. For nonnegative integers $k_i,j_a$ let $\mathcal I$ be the labelled list of $r$ tautological and $\ell$ tangent insertions whose product on $X_n$ is
\begin{equation}\label{eq:mixed}
 \mathcal I_n=\prod_{i=1}^r \ch_{k_i}(L_i^{[n]})\,
 \prod_{a=1}^{\ell} \ch_{j_a}(T_n).
\end{equation}
The index sum $D$ counts only the tautological factors.\phantomsection\label{nt:mixedw} The weight bound $W_{\mathcal I}$ counts all factors, with an even contribution from every tangent insertion,
\[
 D=\sum_{i=1}^r k_i,\qquad
 W_{\mathcal I}=D+2r+\sum_{a=1}^{\ell}(2\lfloor j_a/2\rfloor+2).
\]
In particular $W_{\mathcal I}\equiv D\pmod 2$, and $D=0$ if $r=0$.

Write $\mathcal I|_B$ for the sublist on a set $B\subseteq[r+\ell]$ of positions. For each $g\ge0$, the mixed moment $M_g(\mathcal I)$ and its connected coefficient $C_g(\mathcal I)$ are defined by
\begin{equation}\label{eq:mixedcoeff}
\begin{aligned}
 M_g(\mathcal I)&=[z^{2g}]\,
 \frac{\sum_{n\ge0}q^n\int_{X_n}\T_z(T_n)\,\mathcal I_n}
      {\sum_{n\ge0}q^n\int_{X_n}\T_z(T_n)},\\
 C_g(\mathcal I)&=[z^{2g}t_{[r+\ell]}]\log\bigg(1+
 \sum_{\varnothing\ne B\subseteq[r+\ell]}t_B
 \sum_{h\ge0} M_h(\mathcal I|_B)z^{2h}\bigg).
\end{aligned}
\end{equation}
Here $M_g$ denotes a moment, while $M$ without a subscript denotes a line bundle. When $\ell=0$ and all $L_i=L$, these coefficients are $F_g^{\bk}$ and $C_g^{\bk}$.

\paragraph{Quasimodular forms.}\phantomsection\label{nt:qm}
Define the Bernoulli numbers $\mathsf B_b$ by $t/(e^t-1)=\sum_{b\ge0}\mathsf B_b t^b/b!$. For even $b\ge2$ write
\[
 \mathsf E_b(q)=1-\frac{2b}{\mathsf B_b}\sum_{n,d\ge1} d^{b-1}q^{nd}
\]
for the normalized Eisenstein series of weight $b$. The ring of level-one quasimodular forms over $\Q$ is $\QM=\Q[\mathsf E_2,\mathsf E_4,\mathsf E_6]$. We write $\QM_{\le w}$ for the span of the monomials $\mathsf E_2^a\mathsf E_4^b\mathsf E_6^c$ with $a,b,c\ge0$ and $2a+4b+6c\le w$.

\begin{main}\label{th:qin}
Let $S$ be a smooth complex projective surface. Fix $N\ge1$ line bundles $L_1,\ldots,L_N$ on $S$ and put $\lambda_i=c_1(L_i)$. Take $M=\mathcal O_S$. The following conditions are equivalent.
\begin{enumerate}
\item For every $i$, the one-insertion series $F^{(1)}_{S,L_i,0}$ and $F^{(2)}_{S,L_i,0}$ belong to $\QM$.
\item $K^2=0$ and $K\cdot\lambda_i=0$ for $1\le i\le N$.
\item For every $g\ge0$ and every list~\eqref{eq:mixed} with tautological bundles $L_{i_1}^{[n]},\ldots,L_{i_r}^{[n]}$ chosen with repetition from this family and arbitrary tangent insertions,
\[
 M_g(\mathcal I),\, C_g(\mathcal I)\in\QM_{\le W_{\mathcal I}+2g}.
\]
\end{enumerate}
Under these conditions both series in \textup{(iii)} vanish if any specified tangent index is odd.
\end{main}
The lists in \textup{(iii)} include ranks and lists consisting entirely of tangent insertions. Corollary~\ref{cor:finite} gives a test using only the coefficient of~$q$ in each first-character series and the coefficient of~$q^2$ in one of them.

If all line bundles on $S$ are allowed, condition \textup{(ii)} for every finite family is equivalent to numerical triviality of $K$. Indeed every irreducible curve on a smooth surface defines a line bundle. Thus at $g=\ell=0$ we recover Qin's conjecture for distinct or repeated line bundles as formulated in~\cite[Conjecture 1.2]{Al}, including the common-bundle case of~\cite[Conjecture 1.2]{AQ}.

The intersection conditions in Theorem~\ref{th:qin} govern quasimodularity. The multiple $q$-zeta bound holds on every surface, even when these conditions fail.

\begin{main}\label{th:mixed}
For every smooth complex projective surface $S$, every list $\mathcal I$ in~\eqref{eq:mixed} and every $g\ge0$, the mixed moment and connected coefficient in~\eqref{eq:mixedcoeff} satisfy
\[
 \begin{aligned}
 M_g(\mathcal I),\,C_g(\mathcal I)&\in\qspace{W_{\mathcal I}+2g},\\
 M_g(\mathcal I),\,C_g(\mathcal I)&\in\eqp{W_{\mathcal I}+2g}{D}
       &&\text{if }2\lambda_i=K\text{ for every }i.
 \end{aligned}
\]
The superscript $(D)$ restricts the weights to the parity of the tautological index sum. For a list of tangent insertions alone, only even weights are needed.
\end{main}

\paragraph{Wang and Zhou's conjecture.}
For a sequence of insertions $A_n$ on $X_n$, write $\langle A_n\rangle_0$ for the quotient in~\eqref{eq:original} with $A_n$ in place of the product. Fix line bundles $L_1,\ldots,L_N$. For $1\le i\le N$ and $k,j\ge1$, introduce independent variables $x_{i,k}$ for tautological insertions and $y_j$ for tangent insertions. The normalized free energy at $z=0$ is
\begin{equation}\label{eq:free}
 \log\left\langle\exp\left(
 \sum_{i=1}^N\sum_{k\ge1} x_{i,k}\ch_k(L_i^{[n]})
 +\sum_{j\ge1} y_j\ch_j(T_n)\right)\right\rangle_0 .
\end{equation}
Theorem~\ref{th:mixed} puts every coefficient of~\eqref{eq:free} in $\bigcup_{w\ge0}\qspace{w}$ and bounds the corresponding normalized moments by $W_{\mathcal I}$. This proves part~\textup{(b)} and the non-equivariant weight bound in~\cite[Conjecture 1, p.~11]{WZ}. We read the index $n_j$ in the last sum of their bound as the tangent index $k_j$ of the displayed correlator, in accord with their equation~(25). Our statements concern projective surfaces with ordinary cohomology. We do not address the general equivariant settings of~\cite[Conjecture 2]{O} and~\cite[Conjecture 1(a)]{WZ}.

\subsection{Independent twists and odd Ext indices}
We can vary the twist in the characteristic class independently of the twists in the insertions. This distinction is important for the quasimodularity question.
Since $Q_z(0)=1$, the class $\T_z(V')$ is invertible. Multiplicativity makes $\T_z(V-V')=\T_z(V)/\T_z(V')$ well defined on virtual bundles.

Choose line bundles $M,P_1,\ldots,P_\ell$ independently on $S$. Replace~\eqref{eq:mixed} by the list $\mathcal J$ with product
\[
 \mathcal J_n=\prod_{i=1}^r\ch_{k_i}(L_i^{[n]})
                  \prod_{a=1}^{\ell}\ch_{j_a}(T_n(P_a)).
\]
Keep $r+\ell>0$ and set $W_{\mathcal J}=W_{\mathcal I}$. Define the moments $\mathsf M_{g,M}(\mathcal J)$ with twist $M$ by
\begin{equation}\label{eq:extmoment}
 \sum_{g\ge0}\mathsf M_{g,M}(\mathcal J)z^{2g}=
 \frac{\sum_{n\ge0}q^n\int_{X_n}\T_z(T_n(M))\,\mathcal J_n}
      {\sum_{n\ge0}q^n\int_{X_n}\T_z(T_n(M))}.
\end{equation}
The denominator has constant term one in $q$. The connected coefficient $\mathsf C_{g,M}(\mathcal J)$ is defined by~\eqref{eq:mixedcoeff} with $\mathcal J$ in place of $\mathcal I$ and $\mathsf M_{h,M}$ in place of $M_h$ for every sublist.

\begin{main}\label{th:ext}
For every such list on a smooth complex projective surface and every $g\ge0$, put $w=W_{\mathcal J}+2g$. Then
\[
 \begin{aligned}
 \mathsf M_{g,M}(\mathcal J),\,\mathsf C_{g,M}(\mathcal J)&\in\qspace{w},\\
 \mathsf M_{g,M}(\mathcal J),\,\mathsf C_{g,M}(\mathcal J)&\in\eqp{w}{D}
                   &&\text{if }2\lambda_i=K\text{ for all }i.
 \end{aligned}
\]
Neither assertion requires any condition on $M$ or the $P_a$.
\end{main}
Taking $g=\ell=0$ and all $L_i=L$ gives Theorem~\ref{th:main}. Taking $M$ and all $P_a$ trivial gives Theorem~\ref{th:mixed}, which specializes to Theorem~\ref{th:refined} for $\ell=0$ and all $L_i=L$. For Ext insertions alone the parity is even.

\paragraph{Odd indices in connected series.}\phantomsection\label{nt:odd}
Let $o$ count the odd indices among the specified $j_a$, with multiplicity. For a line bundle $P$ put
\[
 \beta_P=2c_1(P)-K,\qquad \delta_i=\lambda_i-K/2.
\]
Put $\D=q\,\dd/\dd q$, with $\D^0$ the identity.\phantomsection\label{nt:der} For $w\ge0$ define
\[
 \mathcal V_w=
 \sum_{\substack{s\ge3\ {\rm odd},\ h\ge0\\s+2h\le w}}
 \QM_{\le w-s-2h}\,\D^h Z(s).
\]
Thus $\mathcal V_w$ is spanned over $\Q$ by products of a quasimodular form and one odd series $\D^h Z(s)$ with the displayed bounds.

\begin{main}\label{th:odd}
Use the notation of Theorem~\ref{th:ext} and suppose $o\ge1$. Denote the twists at the first two odd indices, when present, by $P$ and $P'$. Then
\begin{enumerate}
 \item If $o\ge3$, or if $o=2$ and $D$ is odd, then $\mathsf C_{g,M}(\mathcal J)=0$.
 \item If $D$ is even and $o\in\{1,2\}$, there is a series $U\in\QM_{\le w}$ such that
 \[
 \mathsf C_{g,M}(\mathcal J)=
 \begin{cases}
   (\beta_P\cdot\beta_M)U & (o=1),\\
   (\beta_P\cdot\beta_{P'})U & (o=2).
 \end{cases}
 \]
 \item If $o=1$ and $D$ is odd, there are series $U_i\in\QM_{\le w-1}$ for $k_i>0$ and $V\in\mathcal V_w$ such that
 \begin{equation}\label{eq:oddcase}
 \mathsf C_{g,M}(\mathcal J)=
 \sum_{i:\,k_i>0}(\beta_P\cdot\delta_i)U_i
       +(\beta_P\cdot K)V.
 \end{equation}
\end{enumerate}
The scalar series in each case depend only on the indices and $g$.
\end{main}

For ordinary tangent insertions and $M=\mathcal O_S$, all the $\beta$'s equal $-K$. Only case \textup{(iii)} can obstruct quasimodularity, and the possible obstruction is proportional to $K^2$. Thus all connected series with an odd tangent index satisfy the quasimodular bound when $K^2=0$. The converse follows from one pair of divisors (Corollary~\ref{cor:odd}).

At $g=0$ this proves the bound for two odd tangent indices in~\cite[Theorem 1.8, p.~11]{WZ} and for one odd index when $D$ is even or $K^2=0$. The vanishing for three or more odd tangent indices already follows for ordinary tangent classes from~\cite[Theorem 1.2, (22)]{WZ}. Proposition~\ref{prop:divisors} disproves the unrestricted assertion for one odd index in version~1, even without a weight bound. This example satisfies the multiple $q$-zeta bound of Theorem~\ref{th:mixed}.

\subsection{A criterion for independent twists}
Fix a smooth complex projective surface $S$ and a line bundle $M$ for the characteristic class in~\eqref{eq:extmoment}. Choose $N\ge1$ line bundles $L_1,\ldots,L_N$ on $S$ and a finite, possibly empty, set $\mathcal P$ of line bundles on $S$. Allow all nonempty lists $\mathcal J$ in~\eqref{eq:extmoment} formed from the tautological bundles $L_i^{[n]}$ and the Ext classes $T_n(P)$ with $P\in\mathcal P$. Indices are nonnegative and repetitions are allowed. In particular, the lists always include those with only tautological insertions.

Put $\lambda_i=c_1(L_i)$ for $1\le i\le N$. For these indices and for the allowed twists $P$ write\phantomsection\label{nt:tests}
\[
 A_i=\ch_1(L_i^{[n]}),\qquad B_P=\ch_1(T_n(P)),\qquad
 \kappa_M(A_i,B_P)=\mathsf C_{0,M}\big((A_i,B_P)\big).
\]
Here $(A_i,B_P)$ denotes the two-element list. The one-point moments below use~\eqref{eq:twisted}.

\begin{main}\label{th:twistedqm}
For $S,M,L_1,\ldots,L_N$ and $\mathcal P$ as above, the following conditions are equivalent.
\begin{enumerate}
\item For every allowed list $\mathcal J$ and every $g\ge0$,
\[
 \mathsf M_{g,M}(\mathcal J),\ \mathsf C_{g,M}(\mathcal J)
       \in\QM_{\le W_{\mathcal J}+2g}.
\]
\item Each series in the following list belongs to $\QM$ without any prescribed weight bound.
\[
 F^{(1)}_{S,L_1;M},\quad F^{(2)}_{S,L_i;M}\ (1\le i\le N),\quad
 F^{(4)}_{S,L_1;M},\quad \kappa_M(A_1,B_P)\ (P\in\mathcal P).
\]
\item The intersection numbers satisfy
\[
 K^2=K\cdot\mu=0,\qquad K\cdot\lambda_i=0\ (1\le i\le N),\qquad
 K\cdot c_1(P)=0\ (P\in\mathcal P).
\]
\end{enumerate}
\end{main}
For the test of quasimodularity in~\textup{(ii)}, one may omit~$F^{(2)}_{S,L_1;M}$. Indeed, Lemma~\ref{lem:shiftedtests} shows that~$F^{(4)}_{S,L_1;M}$ alone detects both~$K^2$ and~$K\cdot\lambda_1$. The finite coefficient tests in Section~\ref{sec:finite} use the full displayed list.

Taking $M=\mathcal O_S$ and $\mathcal P=\{\mathcal O_S\}$ recovers the quasimodularity criterion of Theorem~\ref{th:qin}. In that case the first index already detects $K^2$. For general $M$ it detects $K\cdot(2\mu-K)$, which can vanish even if $K^2\ne0$. The fourth index separates these possibilities through the square $Z(3)^2$.

Section~\ref{sec:twistedqm} proves the theorem. Corollary~\ref{cor:finiteG} shows that one can decide \textup{(iii)} from the coefficients through $q^3$ of the full list in \textup{(ii)}, or through $q^2$ if two more series are used. Proposition~\ref{prop:sharp} proves that both orders are optimal for the respective lists of series. For the smaller collection of connected series with at least one odd Ext index, Corollary~\ref{cor:odd} gives a separate criterion when $\mathcal P\ne\varnothing$.

\subsection{Previous work and strategy of proof}
Qin and Yu~\cite[Theorems 1.2--1.3 and p.~3]{QY} isolate a leading term and discuss the difficulty of rewriting the lower terms. Alhwaimel and Qin~\cite[Theorem 1.3]{AQ} give the weight-four formula for one $\ch_2$ on any surface. Its odd letter cancels at $2\lambda=K$. Mozgovoy~\cite[Theorems 0.1 and 7.3]{M} proves membership in the algebra $\mathfrak Z_q$ for the untwisted series at mass one. His definition permits letters $g(x)/(1-x)^k$ with $\deg g\le k$ and requires the first letter to vanish at zero~\cite[(5.4)--(5.5)]{M}. In the algebra $\mathfrak Z_{q,1}$ of his Remark~5.1, every letter vanishes at both zero and infinity. Section~\ref{sec:arith} identifies the latter letters of pole order at most $w$ with the span of Okounkov's letters of weight at most $w$. We use Mozgovoy's operators and trace expansion to obtain the bounds in~\eqref{eq:filtration}. The argument requires no strict inclusion between the two algebras of series.

For numerically trivial canonical divisor, Alhwaimel~\cite[Theorem 1.3]{Al} studies two divisor insertions. Alekseev, Chakravarty, Choi and Xu~\cite[Theorems 1.2--1.3]{ACCX} prove Qin's conjecture and a version with general cohomology labels. Hong-Minh and Mozgovoy~\cite[Theorem 5.2]{HM} give a proof for vector bundles. Wang and Zhou~\cite[Theorem 1.6]{WZ} include tangent insertions. Their explicit weight bound for moments uses even tangent indices. The vanishing for odd tangent indices in this setting follows from the last assertion of their Theorem~1.2. In Section~\ref{sec:qm} we explain how these results also imply the sufficiency of the intersection conditions in Theorem~\ref{th:qin} for positive indices. Our proof uses the unmarked graphs directly. The proofs of Theorems~\ref{th:main}--\ref{th:twistedqm} are independent of the results of Wang and Zhou.

\paragraph{Proof of the weight bounds.}
The proof of Theorem~\ref{th:ext} starts by centering the tautological operators at $K/2$. In the resulting graph expansion (Section~\ref{sec:graph}), the twist $M$ changes only the sign-independent part of an unpaired factor. We mark each mode sign on a leg and each absolute value at a vertex. Each mark contributes a factor of $K$. A connected graph gives a single integral over the surface, so terms with more than two marks vanish.

This leaves three calculations. With no marks, constant terms suffice (Section~\ref{sec:zero}). With one mark, a local inverse reduces the sum to derivatives of single Lambert series (Section~\ref{sec:one}). With two marks, two summation levels interact. Section~\ref{sec:arith} develops the arithmetic needed here, using weakly ordered sums and conjugation of partitions to give a three-term test for the polynomial in the two levels and their multiplicities.

Sections~\ref{sec:two} and~\ref{sec:primitive} verify this test. A transport equation along the path between the two marks separates an endpoint contribution from a local term. The three substitutions in the test change the endpoints in a way that gives an explicit primitive. Its mixed terms cancel the endpoint correction, yielding~\eqref{eq:weakkernel}.

The three calculations give the centered estimate~\eqref{eq:centerbound}. Section~\ref{sec:transfer} passes to mixed integrals. The logarithm in~\eqref{eq:ratio} inserts Ext Chern characters of controlled weight. We contract each connected product to one surface integral and vary the line bundles independently to extend the formula to all surfaces. Section~\ref{sec:provebounds} completes the proof of Theorem~\ref{th:ext} and deduces Theorems~\ref{th:main}, \ref{th:refined} and~\ref{th:mixed}.

\paragraph{Proof of the quasimodularity criteria.}
The unmarked terms are quasimodular. Section~\ref{sec:quasi} uses this fact and a Mellin transform to prove Theorem~\ref{th:qin}, then counts divisor factors to prove Theorem~\ref{th:odd}. Section~\ref{sec:end} exhibits the obstruction from one odd Ext index and proves the converse in Corollary~\ref{cor:odd}. For arbitrary twists, a second obstruction appears at weight six. Section~\ref{sec:twistedqm} computes it and proves Theorem~\ref{th:twistedqm}. Section~\ref{sec:finite} recovers the required intersection numbers from low coefficients. Appendix~\ref{sec:supp} treats ranks and illustrates the three-term test on two vertices and on a single vertex of index six. It ends with a sharpness result for odd one-point series.

\section{Arithmetic of the letters}\label{sec:arith}
The graph expansion in Section~\ref{sec:graph} leads to two kinds of sums. With one mark the calculation in Section~\ref{sec:one} produces derivatives of single series. With two marks we encounter terms with exponent $dn+em$ in $q$. A polynomial factor can mix the ordered part sizes $d,e$ with their multiplicities $n,m$, so the two levels must be treated together.

Lemma~\ref{lem:deriv} controls the derivatives. Lemma~\ref{lem:three} gives a three-term test for the polynomial factor, applied at the end of Section~\ref{sec:primitive}. Both estimates rest on a parity calculation for weakly ordered sums. We invert $q$ only in finite rational identities and then pass to formal series.

Recall the letter $p_k(x)/(1-x)^k$ of weight $k\ge2$ and the two spaces in~\eqref{eq:filtration}. Put
\[
 U=\frac{x}{(1-x)^2},\qquad H=\frac{1+x}{1-x}.
\]
The letters of weights $2a$ and $2a+1$ are $U^a$ and $HU^a$, respectively, for $a\ge1$. In this section call a rational function over~$\Q$ proper if it vanishes at~$0$ and~$\infty$ and has no poles away from~$1$. In the coordinate~$H$, the proper functions of pole order at most~$w$ are polynomials of degree at most~$w$ divisible by~$H^2-1=4U$. The letters of weight at most~$w$ form a basis, since they have distinct degrees from~$2$ to~$w$. Inversion~$x\mapsto x^{-1}$ sends~$H$ to~$-H$, so the letter of weight~$k$ has inversion sign~$(-1)^k$.

Given words $\bs,\bs'$, form $Z(\bs)Z(\bs')$ by ordering the combined summation indices and multiplying the letters at coincident indices. The pole orders at such an index add and the inversion signs multiply. For subspaces of $\Q[[q]]$ we use juxtaposition to denote the span of pairwise products. Expanding back in the basis gives, for weight bounds $v,w$ and parities $a,b$,
\begin{equation}\label{eq:prod}
 \eqp{v}{a}\eqp{w}{b}\subseteq\eqp{v+w}{a+b}\,.
\end{equation}
Without parity restrictions we obtain $\qspace{v}\qspace{w}\subseteq\qspace{v+w}$.

For a second basis let $\partial_x$ denote differentiation with respect to $x$. Set $g_1(x)=x/(1-x)$ and
\begin{equation*}
 g_k(x)=\frac{(x\partial_x)^{k-1}g_1(x)}{(k-1)!}
       =\sum_{n>0}\frac{n^{k-1}}{(k-1)!}x^n\qquad(k\ge2)\,.
\end{equation*}
Since~$g_2=U$ and~$x\partial_x$ raises the pole order by one and reverses the inversion sign, the~$g_k$ for~$2\le k\le w$ give a basis with the same filtration and parity. For a word $\bs=(s_1,\ldots,s_b)$ with $s_i\ge2$ put
\[
 g_{\bs}=\sum_{n_1>\cdots>n_b>0}\prod_{i=1}^b g_{s_i}(q^{n_i}),\qquad
 g_{(k)}=\sum_{n>0} g_k(q^n),\qquad g_\varnothing=1 .
\]
Thus $g_{(k)}$ denotes the sum associated to the single letter $g_k$.

\subsection{Weak inequalities and finite inversion}
For an indeterminate $X$ write
\[
 v(X)=g_1(X),\qquad u(X)=1+v(X),\qquad
 F_b(X)=(X\partial_X)^b v(X)=b!g_{b+1}(X)\quad(b\ge1).
\]
Let $h\ge1$ be an integer and $f\in\Q[d_1,\ldots,d_h]$ homogeneous of degree $p$ and divisible by $d_h$. Sum over weakly decreasing positive integers $d_i$ to define
\begin{equation}\label{eq:weak}
 R(f)=\sum_{d_1\ge\cdots\ge d_h>0} f(d_1,\ldots,d_h)\prod_{i=1}^h v(q^{d_i})\,.
\end{equation}
The number of variables is part of the notation, even if some variables do not occur in $f$. For a division $\pi$ of $[h]$ into consecutive nonempty blocks, form $f_\pi$ by identifying variables within each block. It has $|\pi|$ variables, one for each block in the original order. We include the division into singletons.

Say that a pair $(P,P')$ of series in $\Q[[q]]$ has a \emph{paired expression of bound~$w$} if the same rational coefficients~$c_{\bs}$ give
\begin{equation*}
 P=\sum_{|\bs|\le w}c_{\bs}Z(\bs),\qquad
 P'=\sum_{|\bs|\le w}(-1)^{|\bs|}c_{\bs}Z(\bs)\,.
\end{equation*}
The signs act on an expression, so we need no independence between weights. Paired expressions multiply componentwise with additive bounds by the letter calculation in~\eqref{eq:prod}. If $P'=(-1)^\epsilon P$ for some parity $\epsilon$, then~$(P+(-1)^\epsilon P')/2=P$ uses only words of parity~$\epsilon$.

To express $R(f)$ using increasing indices, expand each $v(q^{d_i})$ in powers $q^{d_i n_i}$ with $n_i>0$. Put $d_{h+1}=0$. For $1\le i\le h$ use
\begin{equation*}
 l_i=d_i-d_{i+1},\qquad M_i=n_1+\cdots+n_i,\qquad
 \sum_i d_i n_i=\sum_i l_iM_i\,.
\end{equation*}
This is a bijective change of variables to~$l_1,\ldots,l_{h-1}\ge0$, $l_h>0$ and~$0<M_1<\cdots<M_h$. Expand~$f$ using~$d_i=\sum_{j=i}^h l_j$. Each monomial~$\prod_i l_i^{b_i}$ has nonnegative exponents with $\sum_i b_i=p$ and~$b_h>0$, since $d_h=l_h$ divides $f$. Summation over~$l_i$ gives~$F_{b_i}(q^{M_i})$ when~$b_i>0$. For~$b_i=0$ the zero value of~$l_i$ is allowed, giving~$u(q^{M_i})$. The last letter is therefore proper.

For an integer $N\ge1$ let $Z_N(\bs)$ denote $Z(\bs)$ with all summation indices less than $N$, and put $Z_N(\varnothing)=1$. To define a finite analogue $R_N^\diamond(f;q)$ of $R(f)$, use the expansion in the $l_i$ above and work one monomial at a time. Sum over $0<M_1\le\cdots\le M_h<N$. If $b_i>0$, use the factor $F_{b_i}(q^{M_i})$ and require $M_i<M_{i+1}$ when $i<h$. If $b_i=0$, replace $u(q^{M_i})$ by
\begin{equation}\label{eq:diamond}
 \mathbf1_{M_i<M_{i+1}}u(q^{M_i})+v(q^{N-M_i})\,.
\end{equation}
Here $i<h$ since $b_h>0$. Extend the rule linearly in the coefficients of $f$.

\begin{lemma}\label{lem:arithfinite}
There are rational numbers $c_{\bs}$ independent of $N$ and $q$ such that
\[
 R_N^\diamond(f;q)=\sum_{|\bs|\le p+h}c_{\bs}Z_N(\bs)
 \qquad(N\ge1).
\]
\end{lemma}
\begin{proof}
For $k\ge1$ use the Bradley--Zhao letters of Hirose, Maesaka and Watanabe~\cite[pp.~2--3]{HMW} in order of increasing summation indices,
\begin{equation*}
 B_k(X)=\frac{X^{k-1}}{(1-X)^k},\qquad
 B_1=u,\qquad B_k=v^{k-2}v(1+v)\quad(k\ge2)\,.
\end{equation*}
In the coordinate~$v$, the endpoints~$0,\infty$ of~$X$ correspond to~$0,-1$. Thus~$B_2,\ldots,B_{b+1}$ span the proper functions of pole order at most~$b+1$. Expand each~$F_b$ in this basis. Assign $B_k$ weight $k$. The resulting words have weight at most~$p+h$ and last index at least two.

For each such word the rule~\eqref{eq:diamond} gives exactly the diamond sum of~\cite[p.~3]{HMW}. The positions where the second term is chosen form the subset in its definition. The last index is at least two, as required by the second identity of~\cite[Theorem 1.2]{HMW}. It expresses the sum as an integer linear combination of strictly increasing sums of Bradley--Zhao words, with all letter indices at least two and summation indices less than $N$.

We check the weight bound and the independence of the coefficients. Split the input sequence of indices into runs of $\ell-1$ ones followed by an index $k+1$, with $\ell,k\ge1$. For $r$ runs record these pairs $(\ell,k)$ in a tuple $c=(c_1,\ldots,c_{2r})$. Its sum $|c|=\sum_i c_i$ is the input weight. In the noncommutative alphabet $x,y$ of~\cite[p.~2]{HMW}, an index $k$ is encoded by $yx^{k-1}$, so weight is word length. Hirose, Maesaka and Watanabe~\cite[\S2.1 and Definition 3.6, pp.~5--6, 13]{HMW} define a linear combination of words $E_q^1(c)$ recursively. With $\theta$ the automorphism negating each letter, their output is $D_q(c)=(-1)^{|c|}\theta(E_q^1(c))$. It suffices to bound the length of every word in $E_q^1(c)$ by $|c|$.

The recursion starts with the empty word. Each step deletes a set $S$ of positions with entry one and subtracts one at a set $B$ of positions with entry greater than one. The tuple sum drops by $\#S+\#B$. In the first two sums of the recursion $S=\varnothing$ and $B\ne\varnothing$. Let $\alpha(B)$ count the pairs $\{2i,2i+1\}$ meeting $B$ for $0\le i\le r$, and let $\beta(B)$ count the pairs $\{2i-1,2i\}$ meeting $B$ for $1\le i\le r$. Each count is at most $\#B$. The suffix appended to the word for the smaller tuple is either $x^{\alpha(B)}$ or $yx^{j-1}$ with $\min(\alpha(B),\beta(B))<j\le\max(\alpha(B),\beta(B))$, where reversing the summation range changes the sign.

In the last sum $S$ is a nonempty union of disjoint adjacent pairs, with no two chosen odd-even pairs adjacent. Put $\kappa=\#S/2$ and let $\beta_S(B)$ count the odd-even pairs meeting the renumbered $B$ after deletion of $S$. The suffix has the form
\begin{equation*}
 yx^{j+\kappa+\beta_S(B)-1},\qquad
 1\le j\le\kappa,\qquad j+\kappa+\beta_S(B)\le\#S+\#B\,.
\end{equation*}
Only signs and integer binomial coefficients occur, independently of $N$ and $q$. The length of each suffix is at most the decrease of the tuple sum, proving the bound by induction. Finally each output letter $B_k$ is proper of pole order $k$ and hence expands in the letters of Section~\ref{sec:main} of weight at most $k$. Reversing the order of each resulting word gives the asserted expansion in the $Z_N(\bs)$.
\end{proof}

\begin{lemma}\label{lem:arithinversion}
For every $N\ge1$ we have the identity in $\Q(q)$
\[
 R_N^\diamond(f;q^{-1})
 =(-1)^{p+h}\sum_{\pi}R_N^\diamond(f_\pi;q),
\]
where $\pi$ ranges over the divisions of $[h]$ into consecutive blocks. Consequently
\[
 \left(R(f),\quad (-1)^{p+h}\sum_\pi R(f_\pi)\right)
\]
has a paired expression of bound $p+h$.
\end{lemma}
\begin{proof}
In the term for $\prod_i l_i^{b_i}$ each proper letter $F_{b_i}$ acquires the sign $(-1)^{b_i+1}$. Since $u(X^{-1})=-v(X)$ and $v(X^{-1})=-u(X)$, the factor in~\eqref{eq:diamond} becomes
\begin{equation*}
 -\left(\mathbf1_{M_i<M_{i+1}}u(q^{M_i})+v(q^{N-M_i})
             +\mathbf1_{M_i=M_{i+1}}\right)\,.
\end{equation*}
Extracting all signs gives~$(-1)^{p+h}$. Choose the extra equality term at a subset of positions with~$b_i=0$ and delete those positions. Every shorter tuple lifts uniquely by copying the next retained value at each deleted position, since position~$h$ survives. This also handles consecutive deletions. The inequalities and the factors at the retained positions are exactly those of the shorter diamond sum.

Deleting position $i$ retains exactly the monomials with $b_i=0$, which amounts to setting $l_i=0$ and hence $d_i=d_{i+1}$. The remaining $l_j$ are the successive differences of the shorter list. The deleted positions specify precisely the adjacent identifications within the blocks of one division $\pi$. Conversely each division arises once, proving the finite identity.

For fixed $r\ge0$ the coefficient of $q^r$ in $R_N^\diamond(f;q)$ requires $M_h\le r$ because the last letter is proper. If $N>2r$, no term containing $v(q^{N-M_i})$ can contribute. The remaining inequalities are strict, so the coefficient stabilizes to $[q^r]R(f)$. The same argument applies to every $f_\pi$ and the strict sums $Z_N(\bs)$ converge coefficientwise to $Z(\bs)$.

In Lemma~\ref{lem:arithfinite}, inversion multiplies each $Z_N(\bs)$ by $(-1)^{|\bs|}$. Both the original and inverted identities are now regular at $q=0$. Taking their coefficientwise limits with the same $c_{\bs}$ proves the assertion.
\end{proof}

\subsection{Differentiating the weakly ordered sums}
To vary the argument at each level $d>0$, choose $s\ge0$, positive integers $a_1,\ldots,a_s$ and independent formal variables $\mathbf u=(u_1,\ldots,u_s)$. Define the deformed arguments $Q_d$, the coefficient operator $\mathcal L$ and the weight increment $A$ by
\begin{equation*}
 Q_d=q^d\exp\left(\sum_{\alpha=1}^s u_\alpha d^{a_\alpha}\right),\qquad
 \mathcal L=[u_1\cdots u_s],\qquad A=\sum_{\alpha=1}^s(a_\alpha+1)\,.
\end{equation*}
Let $R_{\mathbf u}(f)$ denote the sum~\eqref{eq:weak} with each $q^d$ replaced by $Q_d$. It lies in $\Q[[q,u_1,\ldots,u_s]]$, since only finitely many tuples occur at each power of $q$. In the expansion $v(Q_d)=\sum_{n>0}Q_d^n$, differentiating in $u_\alpha$ inserts the factor $nd^{a_\alpha}$. For $s=0$ the sum is $R(f)$, $\mathcal L$ is the identity and $A=0$.

To distinguish formal operations from identities of series, introduce a symbol $\mathsf R(f)$ for each polynomial allowed in~\eqref{eq:weak}. Work in the free commutative $\Q$-algebra on these symbols subject only to linearity in $f$ at fixed degree and number of variables. Give scalars bound zero and $\mathsf R(f)$ bound $p+h$, add bounds on products and take the maximum on sums. Let $\operatorname{ev}_{\mathbf u}$ and $\operatorname{ev}_0$ be the algebra maps sending $\mathsf R(f)$ to $R_{\mathbf u}(f)$ and $R(f)$, respectively. Define an algebra endomorphism $J$ by
\begin{equation*}
 J \mathsf R(f)=(-1)^{p+h}\sum_\pi \mathsf R(f_\pi)\,.
\end{equation*}
Every $f_\pi$ is homogeneous of degree $p$ and divisible by its last variable, with zero allowed. By Lemma~\ref{lem:arithinversion}, for any expression $Y$ of bound $b$ the pair $(\operatorname{ev}_0Y,\operatorname{ev}_0JY)$ has a paired expression of bound $b$. Indeed we can add such expressions and multiply them componentwise by~\eqref{eq:prod}.

For integers $a\ge1$ and $0\le j\le h$ let $I_{j,a}f$ be the polynomial $x^af(d_1,\ldots,d_h)$ in the ordered variables $(d_1,\ldots,d_j,x,d_{j+1},\ldots,d_h)$, where $x$ is a new variable. Define a derivation $\delta_a$ by
\begin{equation}\label{eq:delta}
 \delta_a \mathsf R(f)=\mathsf R\left(f\sum_i d_i^a\right)
 +\sum_{j=0}^{h}\mathsf R(I_{j,a} f)-\mathsf R(f)\mathsf R(x^a)\,.
\end{equation}
Both rules respect linearity in $f$, and the inserted polynomials remain divisible by the last variable even for $j=h$.

\begin{lemma}\label{lem:arithdelta}
For $a\ge1$ the derivation $\delta_a$ raises the bound by at most $a+1$ and satisfies
\[
 J\delta_a=(-1)^{a+1}\delta_aJ .
\]
For $1\le\alpha\le s$ and any expression $Y$,
\begin{equation*}
 \partial_{u_\alpha}\operatorname{ev}_{\mathbf u}Y
 =\operatorname{ev}_{\mathbf u}(\delta_{a_\alpha}Y)\,.
\end{equation*}
\end{lemma}
\begin{proof}
On a generator the three terms of~\eqref{eq:delta} increase the bound by $a$, $a+1$ and $a+1$, respectively. It suffices to check the identities on generators by the product rule and multiplicativity of $J$.

First compare $J\delta_a\mathsf R(f)$ with $(-1)^{a+1}\delta_aJ\mathsf R(f)$ after removing the common sign $(-1)^{p+h+a+1}$. Fix a division $\pi$ of the old list. In the insertion sum on the left consider all divisions which induce $\pi$ when the new position is erased. When the new position is a singleton block, there is one possible insertion in each gap between blocks and at each end, as in the insertion sum on the right.

If the new position joins a block of $b$ old entries with common variable $y$, there are $b+1$ choices in this block, including its two ends. All contribute the same factor $y^a$. The first term on the left has sign $(-1)^{p+h+a}$ before removing the common sign. Thus it subtracts $b$ copies of $y^a$, leaving one per block, exactly the first term on the right. The product terms agree since $J\mathsf R(x^a)=(-1)^{a+1}\mathsf R(x^a)$.

For the evaluation identity set $a=a_\alpha$. Since $Xv'(X)=v(X)+v(X)^2$, differentiating a factor at $d_i$ multiplies the summand by $d_i^a(1+v(Q_{d_i}))$. The first term of~\eqref{eq:delta} supplies $\sum_i d_i^a$. For a fixed tuple and a new value $x>0$ there are $1+\#\{i:d_i=x\}$ insertion positions preserving weak order. The product term removes one copy for each $x$. The remaining copies supply $\sum_i d_i^a v(Q_{d_i})$, proving the identity.
\end{proof}

\begin{lemma}\label{lem:weak}
For any expression $Y$ of bound $b$, the pair
\[
 \left(\mathcal L\operatorname{ev}_{\mathbf u}Y,\quad
 (-1)^A\mathcal L\operatorname{ev}_{\mathbf u}JY\right)
\]
has a paired expression of bound $b+A$. In particular, for $f$ as in~\eqref{eq:weak} and $w=p+h+A$, the following pair has a paired expression of bound $w$.
\begin{equation*}
 \left(\mathcal L R_{\mathbf u}(f),\quad
       (-1)^w\sum_{\pi}\mathcal L R_{\mathbf u}(f_\pi)\right)\,.
\end{equation*}
\end{lemma}
\begin{proof}
Put $Y'=\delta_{a_s}\cdots\delta_{a_1}Y$, taking the empty product of operators to be the identity. By Lemma~\ref{lem:arithdelta} this expression has bound $b+A$. Mixed differentiation once in each $u_\alpha$ at $\mathbf u=0$ gives $\mathcal L$ without a factorial, even for repeated exponents. The two identities of that lemma give
\[
 \operatorname{ev}_0Y'=\mathcal L\operatorname{ev}_{\mathbf u}Y,\qquad
 \operatorname{ev}_0JY'=(-1)^A\mathcal L\operatorname{ev}_{\mathbf u}JY .
\]
Apply the undeformed assertion to $Y'$ and then specialize to $Y=\mathsf R(f)$.
\end{proof}

\subsection{Derivatives and two levels}
Bachmann, Kanno and Maesaka~\cite[Corollary 1.7, pp.~8, 32]{BKM} prove closure under differentiation. Lemma~\ref{lem:weak} gives a proof that also tracks the weight bound and parity.

\begin{lemma}\label{lem:deriv}
For nonnegative integers $w,j$ and $\epsilon\in\{0,1\}$, the $j$th power of $\D=q\partial_q$ satisfies
\[
 \D^j\big(\eqp{w}{\epsilon}\big)\subseteq\eqp{w+2j}{\epsilon}.
\]
In particular, if $a,b$ are distinct nonnegative integers, then
\begin{equation}\label{eq:Lambert}
 \sum_{n,d>0}n^a d^b q^{nd}
 =|a-b|!\,\D^{\min(a,b)}g_{(|a-b|+1)}
 \in\eqp{a+b+1}{a+b+1}\,.
\end{equation}
\end{lemma}
\begin{proof}
For a nonempty list of integers $k_1,\ldots,k_h\ge2$ take
\begin{equation*}
 f=\prod_{i=1}^h\frac{(d_i-d_{i+1})^{k_i-1}}{(k_i-1)!},\qquad d_{h+1}=0\,.
\end{equation*}
The change to increasing indices gives $R(f)=g_{(k_h,\ldots,k_1)}$, since summing $l_i^{k_i-1}/(k_i-1)!$ at $M_i$ produces $g_{k_i}(q^{M_i})$. Every division with a nonsingleton block kills a positive power of a gap and hence kills $f$. Choose $s=j$ and all $a_\alpha=1$. This replaces $q$ by $q\exp(\sum_\alpha u_\alpha)$, so extracting $u_1\cdots u_j$ multiplies the coefficient of $q^N$ by $N^j$. The pair for $f$ in Lemma~\ref{lem:weak} is therefore
\[
 \left(\D^j R(f),\quad (-1)^{\sum_i k_i}\D^j R(f)\right)
\]
with bound $\sum_i k_i+2j$. Projecting to this parity proves the claim for each word in the $g_k$. The two letter bases have the same filtration and parity, and the empty word is constant.

The symmetry under $n\leftrightarrow d$ reduces~\eqref{eq:Lambert} to $a>b$. Applying $\D^b$ to $g_{(a-b+1)}$ multiplies $n^{a-b}/(a-b)!$ by $(nd)^b$ at $q^{nd}$. This gives the formula and bound $a-b+1+2b=a+b+1$.
\end{proof}

The restriction~$a\ne b$ matters. For~$a=b=1$ the first three coefficients in positive degree are~$1,4,6$. Matching the first two by~$Z(2),Z(3)$ forces coefficients~$1/2,1/2$, which give~$7$ at~$q^3$.

For two part sizes $d,e$ and their respective multiplicities $n,m$, define a linear map $\mathcal B\colon\Q[d,e,n,m]\to\Q[[q]]$ on polynomials $P$ by
\begin{equation}\label{eq:bracket}
 \mathcal B(P)=\sum_{\substack{d>e>0\\n,m>0}}P(d,e,n,m)q^{dn+em}
 +\frac12\sum_{d,n,m>0}P(d,d,n,m)q^{d(n+m)}\,.
\end{equation}
The half weight on the diagonal lets the two orders of the levels sum to an unrestricted product. For a general polynomial the diagonal correction in~\eqref{eq:diag} must be retained until symmetry has been checked. In particular, the equal-exponent case lies outside~\eqref{eq:Lambert}.

\begin{lemma}\label{lem:twolevels}
Let~$f\in\Q[d,e]$ be homogeneous of degree~$p$ and divisible by~$e$. For~$s\ge0$ and positive integers~$a_1,\ldots,a_s$ suppose~$w=p+2+\sum_i(a_i+1)$ is even. Then
\begin{equation*}
 \mathcal B\left(f(d,e)\prod_i(nd^{a_i}+me^{a_i})\right)\in\eqp{w}{0}\,.
\end{equation*}
\end{lemma}
\begin{proof}
Use the deformation of Lemma~\ref{lem:weak} with the indicated exponents. Put $f_\Delta(d)=f(d,d)$ and $Y=2\mathsf R(f)+\mathsf R(f_\Delta)$. The divisions of $[2]$ and $[1]$ give
\begin{equation*}
 J\mathsf R(f)=(-1)^p\big(\mathsf R(f)+\mathsf R(f_\Delta)\big),\qquad J\mathsf R(f_\Delta)=(-1)^{p+1}\mathsf R(f_\Delta)\,.
\end{equation*}
Thus $JY=(-1)^pY$. As $p+A$ is even, Lemma~\ref{lem:weak} gives $\mathcal L\operatorname{ev}_{\mathbf u}Y\in\eqp{w}{0}$.

Denote the polynomial in the statement by $P$. For $d>e$, coefficient extraction from $f(d,e)Q_d^nQ_e^m$ gives $P(d,e,n,m)q^{dn+em}$. For $d=e$, the contribution of $2\mathcal B(P)$ uses one copy of $f_\Delta(d)v(Q_d)^2$ before extraction, leaving one of the two copies in $2R_{\mathbf u}(f)$. Since $v(X)^2+v(X)=\sum_{n>0}nX^n$, we have
\begin{align*}
 \mathcal L\operatorname{ev}_{\mathbf u}Y-2\mathcal B(P)
 &=\mathcal L\sum_{d>0} f_\Delta(d)\big(v(Q_d)^2+v(Q_d)\big)\\
 &=f(1,1)\sum_{d,n>0}d^{p+\sum_i a_i}n^{s+1}q^{dn}.
\end{align*}
The two exponents sum to~$w-1$, which is odd. They are distinct, so~\eqref{eq:Lambert} puts this correction in~$\eqp{w}{0}$.
\end{proof}

\subsection{A three-term test for polynomials}\label{sec:criterion}

The factors in Lemma~\ref{lem:twolevels} with exponents~$1,2$ are
\begin{equation*}
 \Lambda=dn+em,\qquad \Xi=d^2n+e^2m\,.
\end{equation*}
For the polynomials arising from two Fourier modes it suffices to produce these factors after three substitutions. Consider the following linear substitutions $s,\iota,t$ on the four variables.
\begin{equation}\label{eq:subs}
\begin{aligned}
 s(d,e,n,m)&=(e,d,m,n),\\
 \iota(d,e,n,m)&=(n+m,n,e,d-e),\\
 t(d,e,n,m)&=(d,d-e,n+m,-m)\,.
\end{aligned}
\end{equation}
For a polynomial $P$ and substitutions $\sigma,\tau$ we write $P^\sigma=P\circ\sigma$ and $P^{\sigma\tau}=(P^\sigma)^\tau$. Here~$s$ exchanges the two levels and~$\iota$ conjugates the partition with~$n$ parts of size~$d$ and~$m$ parts of size~$e$. In particular~$\iota$ is an involution on~$d>e>0$, $n,m>0$ and preserves~$\Lambda$. Direct substitution gives~$t=\iota s\iota$. We use~$t$ on polynomials only, since it need not preserve positivity.

Fix an integer $v\ge2$. We shall prove Lemma~\ref{lem:three} by comparing exchange and conjugation modulo the even space of bound $v$. These operations act differently on the diagonal, so we first compute the correction needed for a polynomial without diagonal symmetry.

For a polynomial $P$ let $\mathcal B_{>}(P)$ denote the first sum in~\eqref{eq:bracket}. For nonnegative integers $a,c$ put
\begin{equation*}
 L(a,c)=\sum_{d,n>0}d^a n^c q^{dn}\,.
\end{equation*}
For series $U,V$ write $U\equiv V$ if $U-V\in\eqp{v}{0}$. We use these congruences only additively, since the subspace need not be an ideal.
For a polynomial~$F$ of bidegree~$(i,j)$ in~$(d,e)$ and~$(n,m)$, homogeneous in each pair, set
\begin{equation*}
 \alpha=F(1,1,1,0),\qquad \beta=F(1,1,0,1),\qquad
 \mathcal C(F)=\mathcal B_{>}(F)-\frac{\alpha}{2}L(i,j)\,.
\end{equation*}
Extend $\mathcal C$ by summing over bidegrees.

\begin{lemma}\label{lem:arithdiag}
For every polynomial $F\in\Q[d,e,n,m]$ we have $\mathcal C(F^\iota)=\mathcal C(F)$. If $F$ is homogeneous in each pair of variables with bidegree $(i,j)$, $i+j$ even and $i+j\le v-2$, then
\begin{equation}\label{eq:diag}
 \mathcal C(F)\equiv\mathcal B(F)+\frac{\beta-\alpha}{4}L(i,j)\,.
\end{equation}
Consequently $\mathcal C(F)\equiv\mathcal B(F)$ whenever $F$ has only even total degrees at most $v-2$ and $F(d,d,n,m)=F(d,d,m,n)$.
\end{lemma}
\begin{proof}
Conjugation preserves the strict sum. It also interchanges the bidegrees and fixes $(1,1,1,0)$. Since $L(i,j)=L(j,i)$, this proves the exact identity.

For the congruence take $F=d^ae^bn^cm^h$ with $a+b=i$ and $c+h=j$. The diagonal contribution at fixed $d$ and $N=n+m$ is $\frac12 d^i T(N)q^{dN}$, where
\begin{equation*}
 T(N)=\sum_{l=1}^{N-1} l^c(N-l)^h,\qquad \deg T\le j+1\,,
\end{equation*}
by summation of powers. Indeed, expand $l^c(N-l)^h$ in the basis $\binom{l}{k}$ over $\Q[N]$ and replace each $\binom{l}{k}$ by $\binom{l}{k+1}$. The resulting polynomial $A(l,N)$ has total degree at most $j+1$ and satisfies
\[
 A(l+1,N)-A(l,N)=l^c(N-l)^h .
\]
Thus $T(N)=A(N,N)-A(1,N)$ identically. For $N>0$ this gives $T(-N)=-\sum_{l=-N}^0 l^c(-N-l)^h$. Replacing $l$ by $-l$ and using $0^0=1$ at the endpoints yields
\begin{equation*}
 T(-N)=(-1)^{j+1}\big(T(N)+(\mathbf1_{c=0}+\mathbf1_{h=0})N^j\big)\,.
\end{equation*}
The endpoint coefficient is $\alpha+\beta$ for this monomial. Hence $T(N)+(\alpha+\beta)N^j/2$ has only powers $N^u$ of parity $j+1$. For these powers $i+u$ is odd and $i+u+1\le v$, so~\eqref{eq:Lambert} puts $L(i,u)$ in the even space of bound $v$. After summing over $d,N$ we obtain
\begin{equation*}
 \mathcal B(F)-\mathcal B_{>}(F)\equiv-\frac{\alpha+\beta}{4}L(i,j)\,.
\end{equation*}
Subtracting $\alpha L(i,j)/2$ from the strict part gives~\eqref{eq:diag} by linearity, retaining the correction even when $i=j$. Finally, setting $e=d$ preserves the bidegree. Diagonal symmetry therefore implies $\alpha=\beta$ separately in each bidegree.
\end{proof}

The next calculation separates those products of single sums to which~\eqref{eq:Lambert} need not apply.
Define a linear map $\mathcal P\colon\Q[d,e,n,m]\to\Q[[q]]$ on monomials by
\begin{equation*}
 \mathcal P(d^ae^bn^cm^h)=
 \begin{cases}
 L(a,c)L(b,h)&\text{if }a=c\text{ or }b=h,\\
 0&\text{otherwise}.
 \end{cases}
\end{equation*}

\begin{lemma}\label{lem:arithmeticexchange}
For every polynomial $F\in\Q[d,e,n,m]$ with only even total degrees at most $v-2$,
\begin{equation}\label{eq:pairrelations}
 \mathcal C(F)+\mathcal C(F^s)\equiv\mathcal P(F),\qquad
 \mathcal C(F)+\mathcal C(F^t)\equiv\mathcal P(F^{st})\,.
\end{equation}
\end{lemma}
\begin{proof}
It suffices to prove the first congruence for $F=d^ae^bn^cm^h$. Exchange interchanges $\alpha,\beta$ in~\eqref{eq:diag}, so the corrections cancel. Sorting the independent levels gives
\[
 \mathcal B(F)+\mathcal B(F^s)=L(a,c)L(b,h),
\]
since the two half diagonals agree after interchanging $n,m$ in one of them. When $a\ne c$ and $b\ne h$ the product belongs to $\eqp{v}{0}$ by~\eqref{eq:Lambert} and~\eqref{eq:prod}, with even bound $a+b+c+h+2\le v$. This proves the first congruence.

The linear substitutions preserve the degree and parity conditions. Apply the first congruence to $F^\iota$. Lemma~\ref{lem:arithdiag} gives
\[
 \mathcal C(F^{\iota s})=\mathcal C(F^{\iota s\iota})=\mathcal C(F^t).
\]
It remains to compare $\mathcal P(F^\iota)$ and $\mathcal P(F^{st})$. Direct substitution gives
\begin{equation*}
 F^\iota(d,e,n,m)=F^{st}(n,-m,d,-e)\,.
\end{equation*}
On a monomial of~$F^{st}$ the substitution reverses both exponent pairs and introduces~$(-1)^{b+h}$. The two single sums are unchanged by reversing their exponents. The sign is positive if~$b=h$, and also if~$a=c$ by even total degree. Thus~$\mathcal P(F^\iota)=\mathcal P(F^{st})$.
\end{proof}

\begin{lemma}\label{lem:three}
For an integer $v\ge2$, let~$P\in\Q[d,e,n,m]$ have degree at most~$v-2$, with only terms of even total degree, and suppose~$P(d,d,n,m)=P(d,d,m,n)$. If
\begin{equation}\label{eq:Gtest}
 G=P-P^t+P^{st}\ \in\ de\Q[d,e,\Lambda,\Xi]\,,
\end{equation}
then~$\mathcal B(P)\in\eqp{v}{0}$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:arithmeticexchange} to $P$ and $P^s$. The two congruences in~\eqref{eq:pairrelations} give
\begin{align*}
 \mathcal C(P^t)&\equiv\mathcal P(P^{st})-\mathcal C(P)\,,\\
 \mathcal C(P^{st})&\equiv\mathcal P(P^t)-\mathcal P(P)+\mathcal C(P)\,.
\end{align*}
Thus $\mathcal C(G)\equiv3\mathcal C(P)-\mathcal P(G)$. Every monomial $d^ae^bn^cm^h$ in $G$ satisfies $a>c$ and $b>h$ by~\eqref{eq:Gtest}. Indeed each occurrence of $n$ or $m$ in $\Lambda,\Xi$ brings at least one factor of $d$ or $e$, respectively, in addition to the prefactor $de$. Hence $\mathcal P(G)=0$. On the diagonal both $\Lambda$ and $\Xi$ depend on $n,m$ only through $n+m$. Lemma~\ref{lem:arithdiag} therefore applies to both $P$ and $G$, giving
\[
 3\mathcal B(P)\equiv\mathcal B(G).
\]

The linear system expressing $\Lambda,\Xi$ in terms of $n,m$ has determinant $de(e-d)$ and is invertible over $\Q(d,e)$. Thus $d,e,\Lambda,\Xi$ are algebraically independent. Assign them degrees $1,1,2,3$, respectively. The substitution into $\Q[d,e,n,m]$ preserves degrees, and injectivity rules out cancellation of a nonzero homogeneous part. Every monomial $d^r e^s\Lambda^a\Xi^b$ of $G$ in these generators has $r,s\ge1$ and even degree $r+s+2a+3b\le v-2$. Lemma~\ref{lem:twolevels} applies with $f=d^r e^s$ and with $a$ entries equal to one and $b$ equal to two in the exponent list. It gives $\mathcal B(G)\equiv0$, as required.
\end{proof}

We shall also use the test with coefficients in the rational algebra generated by the even Lambert series $L(b-1,0)$ for even $b\ge2$ (Section~\ref{sec:zero}). Assign each generator weight $b$, add weights in products and give constants weight zero. By~\eqref{eq:Lambert} and~\eqref{eq:prod} products of weight at most $w$ lie in $\eqp{w}{0}$. Count coefficient weight toward the degree bound. Choose a weight cutoff large enough to include the coefficients of $P$ and of a representation in~\eqref{eq:Gtest}. Up to this cutoff the filtration has finite-dimensional steps, so choose a rational basis adapted to the filtration. For a basis element of level $b$ the corresponding coordinate polynomial has degree at most $v-b-2$. The substitutions, diagonal symmetry and condition~\eqref{eq:Gtest} pass to each coordinate by linearity. Apply the lemma with bound $v-b$ to each nonzero coordinate and multiply back by the basis element using~\eqref{eq:prod}.

\section{Centering the tautological operators}\label{sec:graph}
From here through Section~\ref{sec:products} we assume~$H^{\mathrm{odd}}(S)=0$. Section~\ref{sec:tuples} removes this hypothesis. For a line bundle $M$ on $S$ and a family of classes $\phi_\bullet=(\phi_n)_{n\ge0}$ with $\phi_n\in H^*(X_n)$, write $\langle\phi_\bullet\rangle_M$ for~\eqref{eq:twisted} with the product of insertions replaced by $\phi_n$. Denote joint cumulants of such families by $\langle\cdot\rangle_M^c$ as in~\eqref{eq:connected}. Thus $\langle\cdot\rangle_{\mathcal O_S}=\langle\cdot\rangle_0$.

Let $p\colon S\times X_n\to X_n$ be the projection in~\eqref{eq:ext}, and write $p_*$ for integration along $S$. Put $C=\ch(\mathcal U_n)$ on $S\times X_n$. For a homogeneous label $\alpha\in H^{2a}(S)$ and an integer $j\ge0$ define classes on $X_n$ by
\begin{equation}\label{eq:H}
 G_j(\alpha)=[p_*(C\,\td(S)\alpha)]_{j+a},\qquad
 H_j(\alpha)=\sum_{i=0}^j G_{j-i}\bigg(\frac{K^i\alpha}{2^i i!}\bigg) \,.
\end{equation}
Both classes have codimension $j+a$. We suppress $n$ and extend the definitions linearly in $\alpha$. The support of $\mathcal O_{\mathcal Z_n}$ has codimension at least two, so the rank and first Chern class vanish. Thus $\sum_{j\ge0} H_j(\alpha)$ is obtained by inserting $e^{K/2}$ next to $\td(S)$ in the pushforward. By Grothendieck--Riemann--Roch, $\ch(E_n)=p_*(C\,\td(S)e^\lambda)$. Factoring $e^\lambda=e^{K/2}e^{\lambda-K/2}$ now gives, in the notation of~\cite[(2.3)--(2.5)]{M},
\begin{equation}\label{eq:L}
 \ch_k(E_n)=\sum_{i=0}^k H_{k-i}\bigg(\frac{(\lambda-K/2)^i}{i!}\bigg)\,.
\end{equation}
Here $1$ is the unit of $H^*(S)$. In particular $H_0(1)=n$ on $X_n$, and $H_k(1)=\ch_k(E_n)$ if $2\lambda=K$. The centered classes $H_k(\alpha)$ themselves make sense on every surface, whether or not $K_S$ admits a square root.

In Sections~\ref{sec:graph}--\ref{sec:primitive} take a nonempty list of centered insertions $H_{k_i}(\alpha_i)$ with $k_i\ge0$ and homogeneous labels $\alpha_i\in H^*(S)$. For their index list $\bk=(k_1,\ldots,k_r)$ write $D=\sum_i k_i$ and $W=D+2r$. We use the same convention for sublists after the expansion~\eqref{eq:L}.

\subsection{The twisted trace}
Let an auxiliary $\mathbb C^\times$ act trivially on $S$ and $L$ and with weight one on the fibers of $M$. Write $M(t)$ for this linearization, $t$ for the first Chern class of the weight-one character and $B=t+\mu$ for the equivariant first Chern class of $M(t)$. On $\bigoplus_{n\ge0}H^*(X_n)$ let $N$ act by $n$ on the $n$th summand and $\Phi_\bullet$ by cup product with $\phi_n$. We use $G_j(\alpha)$ and $H_j(\alpha)$ also for the corresponding multiplication operators.

For a formal spectral variable $\xi$ let $W_{\rm CO}(M(t),\xi^{-1})$ be the Ext operator of~\cite[(3)]{CO}. For $a,b\ge0$ its block from $H^*(X_a)$ to $H^*(X_b)$ has kernel $\xi^{a-b}$ times the top Chern class of the rank $a+b$ Ext class on $X_a\times X_b$. As in~\eqref{eq:ext}, this class is the derived pushforward along $S$ of $M(t)(\mathcal U_a^\vee+\mathcal U_b-\mathcal U_a^\vee\mathcal U_b)$, with pullbacks understood. In the trace $\operatorname{Tr}$ the factor $q^N$ weights the $n$th diagonal block by $q^n$.

\begin{lemma}\label{lem:twistedtrace}
For every family $\phi_\bullet$ the trace is
\begin{equation}\label{eq:COtrace}
 \operatorname{Tr}\big(q^N\Phi_\bullet W_{\rm CO}(M(t),\xi^{-1})\big)
 =\sum_{n\ge0}q^n\int_{X_n}\phi_n\sum_{j=0}^{2n}t^{2n-j}c_j(T_n(M)).
\end{equation}
If each $\phi_n$ has codimension $d$, dividing this trace by the trace for $\phi_n=1$ gives $t^d\langle\phi_\bullet\rangle_M$.
\end{lemma}
\begin{proof}
Since $S$ has even cohomology, only terms of even total Hodge degree occur in G\"ottsche's product~\cite[Theorem 2.1]{GGS}. Hence $H^{\mathrm{odd}}(X_n)=0$ for every $n$ and the supertrace is an ordinary trace. The trace of a correspondence followed by multiplication by $\phi_n$ integrates its kernel on the diagonal against $\phi_n$. This follows by expanding the diagonal in dual cohomology bases. The kernel of~\cite[\S\S1.3--1.4 and 2.1.2]{CO} restricts there to the equivariant top Chern class of $T_n(M)$ with scalar action of weight one.

For a formal variable $u$ and a virtual bundle $V$ of rank $\ell$ put $c_u(V)=\sum_{j\ge0}u^jc_j(V)$. Denote by $V(t)$ the twist by a character of first Chern class $t$. The splitting principle on the two bundles representing $V$ gives
\[
 c_u(V(t))=(1+tu)^\ell c_{u/(1+tu)}(V).
\]
For $V=T_n(M)$ the coefficient of $u^{2n}$ is the inner sum in~\eqref{eq:COtrace}. Only $j=2n-d$ contributes against $\phi_n$ of codimension $d$, with both sides zero on this summand if $d>2n$. For the unit insertion the power of $t$ is zero. This proves the normalized identity by~\eqref{eq:twisted}.
\end{proof}

For the product in~\eqref{eq:twisted} the normalized trace is therefore $t^{\sum_i k_i}F^{\bk}_{S,L;M}$.

To compare operator conventions, let $*$ denote transpose with respect to the Poincar\'e pairings on the $X_n$. On each diagonal block $\Phi_\bullet^*=\Phi_\bullet$, so transposing $W_{\rm CO}$ leaves the trace unchanged by cyclicity. For an integer $d>0$ and $\gamma\in H^*(S)$ the Nakajima creation operator $\alpha_{-d}(\gamma)$ maps $H^*(X_n)$ to $H^*(X_{n+d})$. It is defined by the correspondence of nested subschemes whose difference is supported at one point of $S$, weighted by $\gamma$ pulled back along the support map to $S$. The operators $\alpha$ of~\cite[\S1.5]{CO} and $\mathfrak a$ of~\cite[\S2.1]{M} are related, with the common label suppressed, by
\[
 \alpha_d=\alpha_{-d}^*,\qquad \mathfrak a_{-d}=\alpha_{-d},\qquad
 \mathfrak a_d=(-1)^d\alpha_d.
\]
Extend the labels $\Q[t]$-linearly and write $w$ for the transpose of $W_{\rm CO}(M(t),\xi^{-1})$.

\begin{lemma}\label{lem:twistedvertex}
With these conventions,
\begin{equation}\label{eq:COvertex}
 w:=W_{\rm CO}(M(t),\xi^{-1})^*
 =\exp\!\left(\sum_{d>0}\frac{\xi^d}{d}\mathfrak a_{-d}(B-K)\right)
  \exp\!\left(-\sum_{d>0}\frac{\xi^{-d}}{d}\mathfrak a_d(B)\right).
\end{equation}
Let $(u,v)=-\int_S uv$ be the surface pairing. The trace of this operator satisfies
\[
 \frac{\operatorname{Tr}(q^N w)}{\operatorname{Tr}(q^N)}
 =\prod_{d\ge1}(1-q^d)^{(B-K,B)},\qquad
 (B-K,B)=\int_S\mu(K-\mu).
\]
\end{lemma}
\begin{proof}
In~\cite[Theorem 1, (6)]{CO} the first exponential has creation label $B$ and coefficient $(-1)^{d-1}\xi^{-d}/d$, and the second has annihilation label $K-B$ and coefficient $-\xi^d/d$. Transposition reverses the order. The new creation label is $-(K-B)$, and the sign for $\mathfrak a_d(B)$ is $(-1)^{d-1}(-1)^d=-1$. This proves~\eqref{eq:COvertex}.

In the notation of~\cite[(6.12)--(6.13)]{M} the resulting product is $W_{u,v}(\xi)$ with $u=B-K$ and $v=B$. Apply Lemma~6.10 of~\cite{M}. Integration over $S$ retains only the codimension-two part of $(B-K)B$ on the surface, so the exponent is independent of $t$.
\end{proof}

By Lemmas~\ref{lem:twistedtrace} and~\ref{lem:twistedvertex}, the denominator for normalizing~\eqref{eq:COtrace} is the full trace $\operatorname{Tr}(q^N w)$. The twisted Wick formula~\cite[Theorem 6.8 and (6.14)]{M} expresses the normalized trace of a product of Nakajima operators as a sum over partitions into pairs and singletons. A mode is a nonzero integer $n$ indexing a factor $\mathfrak a_n(\gamma)$. Set $\rho(n)=1/(1-q^n)$, expanded at $q=0$ for either sign of $n$. The pair contractions are unchanged by the twist, and an unpaired mode $n$ with label $\gamma$ contributes
\[
 \xi^n\rho(n)
 \begin{cases}
  (\gamma,B-K), & n>0,\\
  (\gamma,B), & n<0.
 \end{cases}
\]
We now set $t=1$, so $B=1+\mu$.

\subsection{The graph formula}
For the joint cumulant of the $H_{k_i}(\alpha_i)$ use one labelled vertex $i$ per insertion and fix a total order of the vertices. At vertex $i$ of index $k=k_i$ sum over ordered lists of $r'\ge2$ nonzero integer modes $\nu_1,\ldots,\nu_{r'}$ with sum zero. Each position in the list is a \emph{flag} at the vertex. A pair of flags forms an edge and an unpaired flag is a leg.

For this list write $p_2=\sum_{j=1}^{r'}\nu_j^2$ and $\nu_I=\sum_{j\in I}\nu_j$ for $I\subseteq[r']$. In the following sums $\sqcup$ denotes an ordered decomposition into disjoint subsets. The parts $I,J$ must be nonempty and $A$ may be empty. Put
\begin{align*}
 B_{r'}&=\sum_{I\sqcup J=[r']} (|I|-1)!(|J|-1)!\,|\nu_I|\,,\\
 R_{r'}&=\sum_{I\sqcup J\sqcup A=[r']} (|I|-1)!(|J|-1)!\,|A|!\,|\nu_I|\,|\nu_J|\,.
\end{align*}
Call a choice of $I,J$ in $B_{r'}$ a \emph{cut}. In $R_{r'}$ each of $I,J$ defines a cut separating it from its complement. Count each absolute value in these two sums as one \emph{mark}. Put $\mathfrak e=-c_2(S)\in H^4(S)$, so $\int_S\mathfrak e=-e(S)$.

To each mode list and a vertex class we associate a product of Nakajima operators as follows. Distribute the class among the flags by the adjoint of $r'$-fold multiplication for the surface pairing. Apply $\mathfrak a_{\nu_j}$ to the label on flag $j$ and take the normally ordered product, with all negative modes to the left of all positive modes. Extend this prescription linearly to sums of tensors.

\begin{lemma}\label{lem:centeredvertex}
The operator $H_k(\alpha_i)$ is the sum of these normally ordered products with vertex class $(-1)^k\alpha_i/r'!$ times the following factor. All other lengths are excluded.
\begin{equation}\label{eq:table}
\begin{array}{c|l}
 r' &\text{factor}\\ \hline
 k+2 & 1\\[2pt]
 k+1 & -K B_{r'}/(4(r'-1)!)\\[2pt]
 k & \mathfrak e(p_2-2)/24+K^2\big(-1/24+p_2/48+R_{r'}/(8r'!)\big)\,.
\end{array}
\end{equation}
\end{lemma}
\begin{proof}
For $G_j$ the expansion~\cite[(2.7) and Corollary 3.11]{M} has overall sign $(-1)^j$. For lists of length $r'\ge2$ the following coefficients apply. The coefficients of $1$ and $\mathfrak e$ are $1$ at length $j+2$ and $(p_2-2)/24$ at length $j$, respectively. The coefficients $g_K,g_{K^2}$ of $K,K^2$ at lengths $j+1,j$ are
\[
 g_K=\frac12-\frac{B_{r'}}{4(r'-1)!},\qquad
 g_{K^2}=\frac1{12}+\frac{p_2}{48}
       -\frac{B_{r'}}{8(r'-1)!}+\frac{R_{r'}}{8r'!}.
\]
In~\eqref{eq:H} only shifts by zero, one and two can contribute since $K^3=0$ on $S$. After extracting $(-1)^k$, the coefficients at lengths $k+1$ and $k$ for the powers of $K$ become
\[
 g_K-\frac12,\qquad
 g_{K^2}-\frac12g_K+\frac18.
\]
This cancels the constant in the first and the single cut in the second. The coefficient of $\mathfrak e$ is unchanged. A length-one list of nonzero modes cannot have sum zero. At $k=0$ only the first row occurs by~\cite[(2.8)]{M}.

If a mode $a$ has multiplicity $m_a$, the original denominator is $\prod_a m_a!$. Normal ordering and symmetry of the distributed class make all $r'!/\prod_a m_a!$ orderings give the same operator. Summing over ordered lists therefore replaces the denominator by $r'!$. On $H^*(X_n)$ only lists with total positive mode at most $n$ can act nontrivially, since all annihilation operators act first. Thus the sum is finite on each summand.
\end{proof}

Choose any collection of disjoint pairs of flags with opposite modes. A pair at one vertex is a loop. An edge between distinct vertices contributes $n\rho(n)$ for the mode $n$ at its earlier end. A loop of modes $n,-n$ contributes $|n|q^{|n|}/(1-q^{|n|})$. For the legs put $a=1+\mu-K/2$ and write $\sgn(n)=n/|n|$ for $n\ne0$. A leg of mode $n$ contributes
\begin{equation}\label{eq:leg}
 \rho(n)\left(a-\frac K2\sgn(n)\right).
\end{equation}
Choosing $-K\sgn(n)/2$ in the parentheses gives a \emph{signed leg} and one further mark. Choosing $a$ gives an unsigned leg. Let $m$ be the total number of marks from cuts and signed legs.

\begin{lemma}\label{lem:centeredgraphs}
For each connected graph let $b_1$ denote its number of independent cycles, including loops. The joint cumulant of the $H_{k_i}(\alpha_i)$ is the sum over connected graphs with the mode lists and pairings just described. For each graph multiply the vertex, edge and leg factors, insert $\mathfrak e^{\,b_1}$ and apply $-\int_S$. The sum is finite in each coefficient of $q$.
\end{lemma}
\begin{proof}
Apply the twisted Wick formula to the products of Lemma~\ref{lem:centeredvertex}. We use the proof of~\cite[Theorem 7.4]{M} with the labels $B-K,B$ in place of $t-K,t$. This substitution is valid because the normalized Wick formula~\cite[Theorem 6.8 and (6.14)]{M} allows arbitrary surface labels. The twist enters only through the unpaired flags.

Pair contractions vanish unless the modes are opposite. For different vertices they occur in vertex order, giving $n\rho(n)$ times the surface pairing by~\cite[(6.4)]{M}. For a loop the negative mode occurs first by normal ordering, giving $-|n|\rho(-|n|)=|n|q^{|n|}/(1-q^{|n|})$. The leg modes in each component sum to zero since all vertex sums are zero and paired modes cancel. Thus the powers of $\xi$ cancel. At $t=1$ the two leg labels are $1+\mu-K$ and $1+\mu$, giving~\eqref{eq:leg} after pairing.

In each component contract the edges of a spanning tree. Each contraction multiplies the two vertex classes, and the remaining $b_1$ edges each insert the Euler element $\mathfrak e$. Pairing the legs multiplies by their labels. The surface counit is $-\int_S$ by~\cite[Lemma 1.2 and Remark 2.1]{M}.

To see local finiteness, orient edges between distinct vertices from earlier to later and direct the legs to a common final vertex. Use the mode at the source as flow. For a fixed integer $b\ge0$ a term contributing to $q^b$ has sum of absolute values of negative flows at most $b$, because every negative mode at a source costs at least its absolute value in powers of $q$. The same bound applies to the absolute mode on each loop. At each initial segment of the vertex order the sum of flows crossing its boundary is zero by conservation. Thus every positive flow crossing it is at most $b$. Every nonloop edge and every leg crosses such a boundary. This bounds all modes, and the possible lengths are bounded by~\eqref{eq:table}.

For any sublist use the induced vertex order. The weight of a graph factors over its connected components, and a partition of the labelled vertices with one connected graph on each block specifies a unique graph. The moment is therefore the sum over partitions of products of connected sums. Equation~\eqref{eq:connected} identifies the connected sum with the cumulant.
\end{proof}

The insertion operators act by cup product with even classes~\cite[(2.6)]{M}, so the cumulant is independent of the order. We average the expansion of Lemma~\ref{lem:centeredgraphs} uniformly over the $r!$ orders of the labelled vertices, taking the induced order on each sublist.

\begin{lemma}\label{lem:parity}
After averaging over vertex orders only graphs with $m\equiv D\pmod 2$ need be retained. Each nonzero contribution has at most two marks. Every nonzero marked contribution comes from a tree. A term with two marks requires degree-zero labels and has surface factor $\int_S K^2\prod_i\alpha_i$ up to sign.
\end{lemma}
\begin{proof}
Each mark costs one factor $K$ and each cycle costs a class of codimension two. Since $S$ has dimension two, a nonzero marked graph is a tree with at most two marks. With two marks only degree-zero labels and the constant term $1$ of the unsigned leg factor $a$ can contribute.

Let $c$ count the absolute values in the vertex factors and $s$ the signed legs, so $m=c+s$. By~\eqref{eq:table} the total number of flags is congruent to $D-c$ modulo two. Pairing removes two flags at a time, so the number of legs has the same parity. Reverse the order and negate every mode. Edge weights and the $c$ absolute values are unchanged. Since $\rho(-n)=-q^n\rho(n)$ and the leg modes sum to zero, the product of the $\rho$ factors on the legs acquires the sign $(-1)^{D-c}$. Every signed leg gives a further minus sign. Thus the two contributions cancel unless $D\equiv c+s\pmod 2$.
\end{proof}

From now on the sum for each number of marks means this average, including when we consider its scalar coefficients before evaluating the surface integral. The reversal argument in Lemma~\ref{lem:parity} applies to those coefficients separately.

\section{Terms without marks}\label{sec:zero}
We impose conservation at each vertex by taking a constant term. The method of~\cite[\S4]{M} evaluates these constant terms by residues. We first justify the analytic calculation and then track the weight as each variable is eliminated.

For a Laurent series~$G(x)$ on an annulus and a circle of radius~$R$ in it, write~$\CT_x G=[x^0]G$. This equals~$(2\pi\mathrm i)^{-1}\int_{|x|=R}G(x)\,\dd x/x$ with positive orientation. In several variables we fix all radii before taking constant terms.

The graph sums of Section~\ref{sec:graph} converge absolutely and locally uniformly for~$|q|<1$. Indeed fix the graph and the vertex order. Let~$N$ be the sum of the absolute values of the negative modes on edges and legs in the acyclic orientation there, plus the sum of the absolute loop modes, counted once per loop. Conservation across initial segments of the order bounds each positive flow by~$N$. Thus the number of mode assignments at fixed~$N$ grows at most polynomially. For~$|q|\le q_0<1$, the denominators~$1-q^{|n|}$ for~$n\ne0$ are bounded away from zero, and each assignment contributes at most a polynomial in~$N$ times~$q_0^N$ in absolute value. This argument allows any fixed polynomial growth in the modes, including the marked factors. We may therefore work with real~$0<q<1$ and recover formal identities by Taylor expansion at zero.

Recall~$\rho(n)=(1-q^n)^{-1}$ for integers~$n\ne0$. On the fundamental annulus~$q<|x|<1$ define the function~$\Phi$ and the Euler derivative~$\partial$ by
\begin{equation}\label{eq:phi}
 \Phi(x)=\sum_{n\ne0}\rho(n)x^n,\qquad \partial=x\frac{\dd}{\dd x}\,.
\end{equation}
Splitting the positive and negative modes gives
\begin{equation*}
 \Phi(x)=\frac{x}{1-x}+\sum_{n>0}\frac{q^n}{1-q^n}(x^n-x^{-n})\,.
\end{equation*}
The sum converges normally on compact subsets of~$q<|x|<1/q$. Comparing Laurent expansions on~$1<|x|<1/q$ gives~$\Phi(qx)=\Phi(x)+1$, which continues~$\Phi$ meromorphically to the punctured plane with poles at~$q^j$ for~$j\in\Z$. On the fundamental annulus~$\rho(-n)=-q^n\rho(n)$ gives~$\Phi(q/x)=-\Phi(x)$. Thus, writing~$\partial\Phi$ for the derivative taken before evaluation, we have
\begin{equation*}
 \Phi(1/x)=-1-\Phi(x),\qquad
 (\partial\Phi)(1/x)=(\partial\Phi)(x)\,.
\end{equation*}
Let~$\E$\phantomsection\label{nt:Lam} be the~$\Q$-algebra generated by the Lambert series~$\mathsf L_b$ with even~$b\ge2$. Give~$\mathsf L_b$ weight~$b$ and rational scalars weight zero. A polynomial expression has bound~$w$ if the weights in each monomial sum to at most~$w$. By~\eqref{eq:Lambert} and~\eqref{eq:prod}, such an expression in~$\E$ belongs to~$\eqp{w}{0}$. We do not assume uniqueness of the expression.

\begin{lemma}\label{lem:CT}
For any integer~$p\ge1$ fix variables~$x_1,\ldots,x_p$ on distinct radii in the fundamental annulus and put~$x_0=1$. For integers~$h\ge0$ and distinct~$i,j\in\{0,\ldots,p\}$ give~$(\partial^h\Phi)(x_i/x_j)$ weight~$h+1$. In polynomials over~$\E$ in these generators, taking a constant term in any of~$x_1,\ldots,x_p$ preserves the polynomial description in the remaining variables and does not raise the weight bound.
\end{lemma}
\begin{proof}
We first record the expansion needed at a pole~$q^j$, $j\in\Z$. Use the local coordinate~$u$ given by~$x=q^j e^u$. Recall from Section~\ref{sec:main} that the Bernoulli numbers~$\mathsf B_b$ satisfy~$u/(e^u-1)=\sum_{b\ge0}\mathsf B_b u^b/b!$. Expanding at~$1$ and adding the shift~$j$ gives
\begin{equation}\label{eq:local}
 \Phi(q^j e^u)=-\frac1u+j-\frac12+
 \sum_{\substack{b\ge2\\ b\ {\rm even}}}
  \left(-\frac{\mathsf B_b}{b!}+\frac{2\mathsf L_b}{(b-1)!}\right)u^{b-1}\,.
\end{equation}
Assigning weight~$-1$ to~$u$ and weight one to~$j$ gives bound one. Each application of~$\partial=\dd/\dd u$ raises the bound by at most one. At a regular point the same rule holds for the Taylor expansion, since the coefficient of~$u^k$ uses~$k$ further Euler derivatives.

For the variable~$x$ to be integrated put~$(\Delta P)(x)=P(qx)-P(x)$ for a function~$P$. We solve~$\Delta P=G$ for any integrand~$G$ of bound~$w$. Call functions invariant under~$x\mapsto qx$ periodic. The factors involving~$x$ with at least one derivative are periodic. For any remaining~$x_i$, including~$x_0$, both~$\Phi(x/x_i)-\Phi(x)$ and~$\Phi(x_i/x)+\Phi(x)$ are periodic of bound one. Thus we can expand~$G$ in the binomial polynomials~$\binom{\Phi(x)}{k}$ with periodic coefficients of bound at most~$w-k$. Indeed the change from powers to binomial polynomials uses only rational coefficients and lower degrees. Replace each binomial by~$\binom{\Phi(x)}{k+1}$. The resulting~$P$ has bound at most~$w+1$ and satisfies~$\Delta P=G$ by the shift identity.

Integrating~$\Delta P$ on the circle of radius~$R$ gives the integral of~$P$ on the circle of radius~$qR$ minus that on the circle of radius~$R$, with the same normalized measure. Thus~$\CT_x G$ is minus the sum of residues of~$P(x)\dd x/x$ between those circles. The possible poles are~$x=q^j x_i$ for a remaining~$x_i$, including~$x_0=1$. The distinct radii ensure that none lies on the boundary and that the poles for different~$i$ are distinct.

At such a pole put~$x=q^j x_i e^u$. Singular factors use~\eqref{eq:local} with~$u$ or~$-u$. The regular factors have Taylor coefficients given by derivatives at ratios of remaining variables shifted by powers of~$q$. Each shift adds only a constant to~$\Phi$ and fixes its derivatives. Since~$\dd x/x=\dd u$, taking the residue extracts~$[u^{-1}]$, lowering the bound from~$w+1$ to~$w$. This gives the asserted polynomial description.
\end{proof}

To apply the lemma, number the vertices in their chosen order and give them variables~$x_i$ of increasing radii in the fundamental annulus. Then~$q<|x_i/x_j|<1$ for~$i<j$. Unsigned legs, apart from the surface factor~$a$ in~\eqref{eq:leg}, give~$\Phi(x_i)$ and ordinary edges give~$(\partial\Phi)(x_i/x_j)$ for~$i<j$. The exponent of~$x_i$ is the sum of the flag modes there, so the simultaneous constant term imposes exactly conservation. A loop summed over its two orientations gives~$2\mathsf L_2$.

Each flag thus accounts for one unit of weight. At a vertex of index~$k$, the unmarked terms in~\eqref{eq:table} use either~$k+2$ flags or~$k$ flags. Only the latter can supply an extra mode square. It gives~$2\mathsf L_4$ on a loop or two more derivatives on a leg or an edge. Hence the initial bound is at most~$W$. Iterating Lemma~\ref{lem:CT} puts the scalar sums in~$\E$ with that bound, hence in~$\eqp{W}{0}$. For odd~$D$ this sector vanishes by Lemma~\ref{lem:parity}.

\section{The cancellation for one mark}\label{sec:one}
Fix the list~$\bk=(k_1,\ldots,k_r)$ of centered indices with surface labels~$\alpha_i$ as in Section~\ref{sec:graph}. A single mark comes either from a signed leg or from a cut. Only trees contribute by Lemma~\ref{lem:parity}. The unmarked terms in the last row of~\eqref{eq:table} already have codimension two, so their products with the factor~$K$ of the mark vanish.

A tree has~$r-1$ edges. With a signed leg we have~$D+2r$ flags, of which~$2(r-1)$ form edges and one carries the sign. With one cut factor~$B_{r'}$ we have one fewer flag and no signed leg. Thus both terms have~$D+1$ ordinary legs. Separate the common geometric factor
\begin{equation}\label{eq:geo}
 (-1)^D\left(-\int_S K a^{D+1}\prod_i\alpha_i\right)
\end{equation}
before taking the surface trace. Denote the remaining scalar sum by~$S_{\bk}$. This factorization of the graph rules involves no division by an intersection number, so it defines~$S_{\bk}$ even when~\eqref{eq:geo} vanishes.

\begin{prop}\label{prop:one}
For every nonempty list~$\bk$, the scalar~$S_{\bk}$ belongs to~$\eqp{W}{1}$ and is zero for even~$D$.
\end{prop}

The vanishing follows from reversal in Lemma~\ref{lem:parity}. To prove the weight bound we root each tree at its mark. The two possible marks then give a single quadratic expression in Fourier coefficients. We compute these coefficients using a local inverse at each pole. Consecutive poles contribute opposite boundary terms, leaving a difference of two inverses whose powers lead to the Lambert sums of~\eqref{eq:Lambert}.

\subsection{Rooted trees and a quadratic expression}
Use the commuting square-zero variables~$\mathbf t=(t_1,\ldots,t_r)$ of~\eqref{eq:connected} as labels for the vertices. Label degree means total degree in these variables. For an indeterminate~$y$ use primes for differentiation in~$y$ and define the polynomials
\begin{equation*}
 V(y)=\sum_{i=1}^r t_i\frac{y^{k_i+2}}{(k_i+2)!},\qquad T(y)=V''(y)\,.
\end{equation*}
Assign~$y$ weight one and~$t_i$ weight~$-k_i-2$. A Laurent series has bound~$b$ if each monomial, including its coefficient in~$\E$, has weight at most~$b$. For a subset~$I\subseteq[r]$ extracting the coefficient of~$t_I=\prod_{i\in I}t_i$ gives bound~$b+\sum_{i\in I}(k_i+2)$. For instance~$V,V',T$ have bounds~$0,-1,-2$, respectively.

Attach independent uniform times~$s_i\in[0,1]$ to the vertices. Ties have measure zero and each of the~$r!$ orders occupies volume~$1/r!$. Integrating over the cube therefore gives the prescribed average. For a Laurent series~$G(x)$ on the fundamental annulus write~$G_n=[x^n]G$ for its Fourier coefficient of mode~$n\in\Z$. Let~$s,u\in[0,1]$ denote times and~$\partial_s$ differentiation in~$s$. Define the fields~$f_s(x)$ recursively, suppressing the argument~$x$ in~$V'(f_u)$, by
\begin{equation}\label{eq:field}
 f_s(x)=\Phi(x)+\int_0^1\sum_{n\ne0}n\big(\rho(n)-\mathbf1_{u<s}\big)x^n
 \big(V'(f_u)\big)_n\,\dd u\,.
\end{equation}
The field starts at~$\Phi$ in label degree zero. Each substitution of~$V'$ adds a label, so iteration terminates. At every step the Fourier series and their derivatives converge normally on compact subannuli, uniformly in time. Indeed a product of such fields is holomorphic on the annulus, and the multiplier in~\eqref{eq:field} grows at most linearly in~$|n|$. Cauchy estimates on slightly smaller and larger circles absorb this factor. This also justifies integration term by term.

The field counts the possibilities at one flag of a vertex at time~$s$. A leg gives~$\Phi$ from~\eqref{eq:phi}. If the flag carries an edge of mode~$n$ to a vertex at time~$u$, its weight is~$n\rho(n)$ for~$u>s$ and~$-n\rho(-n)=n(\rho(n)-1)$ for~$u<s$. The flag at the other end has mode~$-n$, so the remaining flags there must have total mode~$n$. This explains the coefficient in~\eqref{eq:field}. At a new vertex of index~$k$ there are~$k+2$ choices for the arriving flag. They turn the denominator~$(k+2)!$ into~$(k+1)!$ as in~$V'$. The other flags receive unmarked branches recursively. Multiplying their fields assigns disjoint label sets to the branches since~$t_i^2=0$.

To include the root, let~$\sigma$ multiply mode~$n$ by~$\sgn(n)$, with zero multiplier at zero, and put~$\vartheta=\partial\sigma$, whose multiplier is~$|n|$. Here and in Sections~\ref{sec:two}--\ref{sec:primitive}, $\Res_y$ extracts~$[y^{-1}]$ at infinity with no minus sign. This raises the weight bound by one. At a finite point such as~$u=0$, $\Res_{u=0}$ denotes the usual residue of a differential. Set~$\Omega_s(y,x)=-\log(1-f_s(x)/y)$, so~$[y^{-i}]\Omega_s=f_s^i/i$ for~$i\ge1$. With the Fourier operators acting in~$x$, we have
\begin{equation}\label{eq:energy}
 S_{\bk}=-\frac14[t_{[r]}]\Res_y\int_0^1 T(y)\,
 \CT_x\big(\Omega_s\vartheta\Omega_s+2\Omega_s\sigma\Phi\big)\,\dd s\,.
\end{equation}
Indeed the unique mark specifies the root. Its time is integrated once, and~$T$ supplies the root label with factor~$y^k/k!$ for an index~$k$. For a cut at the root, the ordered parts have sizes~$i,j\ge1$ with~$i+j=k+1$. Choosing the flags of the first part and including the factorials from~$B_{k+1}$ and the vertex gives
\begin{equation*}
 \binom{i+j}{i}\frac{(i-1)!(j-1)!}{(i+j)!}=\frac1{ij}\,.
\end{equation*}
This is the factor from the two powers in~$\Omega_s\vartheta\Omega_s$. The operator~$\vartheta$ supplies the absolute value of the total mode on the second part, equal to that on the first by conservation. The cut coefficient in~\eqref{eq:table} supplies the factor~$-1/4$ after removing~$K$ and~$1/k!$.

For a signed leg the~$k+2$ choices at the root leave~$f_s^{k+1}/(k+1)!$ for the other flags. The signed factor is~$-\sigma\Phi/2$ after removing~$K$ by~\eqref{eq:leg}. Since~$[y^{-k-1}]\Omega_s=f_s^{k+1}/(k+1)$, this gives precisely the second term in~\eqref{eq:energy}. In both terms the constant term imposes conservation at the root and~$[t_{[r]}]$ uses every vertex exactly once.

\begin{lemma}\label{lem:flow}
The fields~$f_s$ are polynomials in~$\Phi$ and its Euler derivatives over~$\E$ with coefficients polynomial in~$s$ and the labels. They have weight bound one, with time of weight zero. They satisfy
\begin{equation}\label{eq:flow}
 \partial_s f_s=-\partial V'(f_s),\qquad f_0(qx)=1+f_1(x)\,.
\end{equation}
The correction~$f_0-\Phi$ is regular at~$x=q$.
\end{lemma}
\begin{proof}
Induct on label degree in~\eqref{eq:field}. At degree zero the assertion on polynomials and weights holds for~$\Phi$. The terms of~$V'(f_u)$ at the next step have bound~$-1$, since~$t_i f_u^{k_i+1}$ has bound~$-k_i-2+k_i+1$. For the multiplier~$n\rho(n)$ introduce an auxiliary variable~$\zeta$ with~$q<|x|<|\zeta|<1$. The corresponding sum is
\begin{equation*}
 \CT_\zeta\big((\partial\Phi)(x/\zeta)V'(f_u(\zeta))\big)\,.
\end{equation*}
Lemma~\ref{lem:CT} gives bound~$2-1=1$. The term subtracted for~$u<s$ is~$\partial V'(f_u)$, of bound at most zero. Integrating the first expression on~$[0,1]$ and the second on~$[0,s]$ preserves polynomial dependence on time. Differentiation in~$s$ gives the first equation of~\eqref{eq:flow}.

For the second equation we must evaluate the correction~$f_0-\Phi$ at~$qx$. Fix a radius~$R$ with~$q<R<1$. By Cauchy's formula the coefficients of~$V'(f_u)$ at modes~$-n$, $n>0$, are~$O(R^n)$ uniformly in~$u$ at each label coefficient. At time zero the multiplier~$-n\rho(-n)$ is~$O(nq^n)$. Thus the correction is holomorphic on~$qR<|x|<1$, in particular at~$q$. Given~$q<|x|<1$, choose~$R<|x|$ in this interval. At~$qx$ the negative modes are then bounded by a multiple of~$n(R/|x|)^n$. The identity~$q^n\rho(n)=\rho(n)-1$ now shows term by term that~$(f_0-\Phi)(qx)=(f_1-\Phi)(x)$. Use the shift of~$\Phi$ and meromorphic continuation to conclude.
\end{proof}

\subsection{The inverse at a pole}\phantomsection\label{nt:inv}
We need the Fourier modes of~$\Phi+\partial\Omega_s$. At a pole~$q^j$, $j\in\Z$, we will change from the local coordinate~$u$ given by~$x=q^j e^u$ to the field value~$y$. Write~$\E[j,s]((y^{-1}))$ for Laurent series in~$y^{-1}$ with coefficients polynomial in~$j,s$ over~$\E$ and only finitely many positive powers of~$y$. We seek the inverse~$u=w_{s,j}(y)$ with each label coefficient in this ring, satisfying
\begin{equation}\label{eq:inverse}
 f_s(q^j e^{w_{s,j}(y)})=y\,.
\end{equation}
First set the labels to zero. By~\eqref{eq:local}, the reciprocal of~$\Phi(q^j e^u)$ starts with~$-u$, so it has a unique compositional inverse starting with~$-y^{-1}$ in the variable~$y^{-1}$. Write~$w^{(0)}$ for this inverse. The recursion preserves bound~$-1$ when~$u$ has weight~$-1$ and~$y,j$ weight one. Indeed multiplying~\eqref{eq:local} by~$u/y$ expresses~$u$ as~$-y^{-1}$ plus terms divisible by~$u/y$ of bound at most~$-1$. Successive substitution determines one further power of~$y^{-1}$ at each step.

For positive label degree expand~\eqref{eq:inverse} about~$w^{(0)}$. The unknown coefficient enters linearly with multiplier~$(\partial\Phi)(q^j e^{w^{(0)}})$, which starts with~$y^2$ and has bound two. Its reciprocal has bound~$-2$ by geometric expansion after factoring out~$y^2$. By Lemma~\ref{lem:flow} and~\eqref{eq:local} the known terms, including their labels, have bound one. Indeed each derivative in~$u$ is accompanied by a correction to the inverse of bound~$-1$. Division therefore gives bound~$-1$ for the inverse at every label degree, with coefficients polynomial in~$j,s$ over~$\E$.

These substitutions are well defined in both directions. Each Taylor expansion in a correction of positive label degree terminates by nilpotence. At degree zero, substitution of~$1/f_s$ into a series in~$y^{-1}$ uses a local parameter starting with~$-u$, and substitution of~$w^{(0)}$ into a series in~$u$ uses one starting with~$-y^{-1}$. Thus each coefficient uses finitely many terms. Substitution of~$1/f_s(q^j e^u)$ for~$y^{-1}$ is an isomorphism of the Laurent series rings with labels. Indeed, after composition with the inverse of its degree-zero substitution, it is the identity plus an operator raising label degree, invertible by a finite geometric series. Hence~\eqref{eq:inverse} gives a two-sided inverse.

Differentiate~\eqref{eq:inverse} in time at fixed~$y$. Equation~\eqref{eq:flow} gives
\begin{equation*}
 0=(\partial f_s)(q^j e^{w_{s,j}})\big(\partial_s w_{s,j}-T(y)\big)\,,
\end{equation*}
and the first factor is invertible. Also, if~$f_1(q^j e^u)=y$ then~$f_0(q^{j+1}e^u)=y+1$ by~\eqref{eq:flow}. Denote the inverse at time zero and pole~$q$ by~$w(y)$. We obtain
\begin{equation}\label{eq:inverseflow}
 \partial_s w_{s,j}=T(y),\qquad w_{1,j}(y)=w_{0,j+1}(y+1),\qquad
 w(y):=w_{0,1}(y)=-y^{-1}+O(y^{-2})\,.
\end{equation}
The last expansion holds in all label degrees because~$f_0-\Phi$ is regular at~$q$. Thus~$f_0(qe^u)$ retains the principal part~$-1/u$ even with the labels present.

For a Laurent series~$P$ in~$y^{-1}$ write~$P_-$ for its strictly negative powers of~$y$ and~$P_+=P-P_-$ for its polynomial part. We expand exponentials of the inverses at~$y=\infty$ coefficientwise in the labels. In particular, for an integer~$m$ every Laurent coefficient of~$e^{mw_{s,j}}$ at fixed labels is polynomial in~$m,j,s$ over~$\E$. Indeed we need only finitely many powers of the correction, and the label-free exponent has only negative powers of~$y$.

We write~$(G)_n=[x^n]G$ for a Fourier coefficient, in particular~$(f_s)_n$ when the time index~$s$ is present. Set~$J(y,x)=\Phi(x)+\partial\Omega_s(y,x)$, keeping~$s$ implicit.

\begin{lemma}\label{lem:onemodes}
For an integer~$n>0$ the modes~$J_{\pm n}(y)$ are given by the following sums over pole indices~$l\le0$ and~$j\ge1$, respectively.
\begin{align}
 J_n&=\sum_{l\le0}q^{-nl}\big(1+(e^{-nw_{s,l}})_-\big),\notag\\
 J_{-n}&=-\sum_{j\ge1}q^{nj}\big(1+(e^{nw_{s,j}})_-\big)\,.\label{eq:modes}
\end{align}
\end{lemma}
\begin{proof}
At~$x=q^j e^u$ put~$Y=f_s(q^j e^u)$, so~$u=w_{s,j}(Y)$. For an integer~$b\ge1$ we have~$[y^{-b}]\partial\Omega_s=f_s^{b-1}\partial f_s$. Since~$\partial=\dd/\dd u$ in this coordinate, for any integer~$m$ we get
\begin{equation*}
 \Res_{u=0} e^{mu} f_s^{b-1}\,\dd f_s=-[Y^{-b}]\,e^{mw_{s,j}(Y)}\,.
\end{equation*}
To see the sign, test the substitution on Laurent differentials in~$Y$. Every monomial differential except~$\dd Y/Y$ is exact and has zero residue. The exception has residue~$-1$ in~$u$. Indeed the label-free part of~$Y$ has a simple pole, and dividing~$Y$ by this part leaves one plus a nilpotent series, whose logarithm is a finite sum. Its logarithmic differential is exact. Thus the residue in~$u$ is minus the coefficient of~$Y^{-1}$ in~$Y^{b-1}e^{mw_{s,j}(Y)}$, as asserted. The term~$\Phi$ in~$J$ adds residue~$-1$, so altogether
\begin{equation*}
 \Res_{x=q^j} x^m J(y,x)\frac{\dd x}{x}
 =-q^{jm}\big(1+(e^{mw_{s,j}(y)})_-\big)\,.
\end{equation*}

Fix~$q<R<1$ and let the positive integer~$N$ tend to infinity. For~$J_n$ integrate with~$m=-n$ and move the circle of radius~$R$ out to~$q^{-N}R$. We subtract the residues at~$q^l$ for~$1-N\le l\le0$. For~$J_{-n}$ use~$m=n$ and move the circle in to~$q^N R$, adding the residues at~$q^j$ for~$1\le j\le N$.

At each label and Laurent coefficient in~$y$, Lemma~\ref{lem:flow} expresses~$J$ as a polynomial in~$\Phi$ and its derivatives. Since a shift by~$q^{\pm N}$ adds~$\pm N$ to~$\Phi$ and fixes its derivatives, this coefficient grows at most polynomially in~$N$ on the displaced circles. The factor~$x^m$ decays as~$O(q^{Nn})$ in either direction, so the displaced integrals tend to zero. This proves~\eqref{eq:modes}.
\end{proof}

\subsection{Cancellation of the intermediate residues}
In the product of modes~$J_nJ_{-n}$ we will group pairs of poles by the difference of their indices. For a positive integer~$d$ put~$U_d(y)=w_{0,d+1}(y)-w(y)$. By~\eqref{eq:inverseflow} we have~$w_{0,j+1}(y)=w_{0,j}(y-1)+T(y-1)$. Iterating gives
\begin{equation}\label{eq:diff}
 U_d(y)=w_{0,d+1}(y)-w(y)=w(y-d)-w(y)+\sum_{i=1}^d T(y-i)\,.
\end{equation}

\begin{lemma}\label{lem:res}
With~$n,d$ ranging over positive integers, the scalar of Proposition~\ref{prop:one} satisfies
\begin{equation}\label{eq:res}
 S_{\bk}=-\frac12[t_{[r]}]\sum_{n,d\ge1}\frac{q^{nd}}{n^2}\Res_y\exp(nU_d(y))\,.
\end{equation}
\end{lemma}
\begin{proof}
Pair the modes~$n$ and~$-n$ in~\eqref{eq:energy}. For~$n>0$ put~$\omega_{\pm n}=(\Omega_s)_{\pm n}$. Expanding~$J_{\pm n}=\Phi_{\pm n}\pm n\omega_{\pm n}$ gives
\begin{equation*}
 \frac{J_nJ_{-n}-\Phi_n\Phi_{-n}}{n}
 =-n\omega_n\omega_{-n}+\omega_n\Phi_{-n}-\omega_{-n}\Phi_n\,.
\end{equation*}
The pair contributes~$2n\omega_n\omega_{-n}$ to~$\CT_x\Omega_s\vartheta\Omega_s$ and~$\omega_{-n}\Phi_n-\omega_n\Phi_{-n}$ to~$\CT_x\Omega_s\sigma\Phi$. Hence the factor~$-\CT_x(\cdots)/4$ in~\eqref{eq:energy} equals
\begin{equation*}
 \frac12\sum_{n>0}\frac{J_nJ_{-n}-\Phi_n\Phi_{-n}}{n}\,.
\end{equation*}
By Lemma~\ref{lem:onemodes}, group the pairs of pole indices by~$d=j-l$, so~$1\le j\le d$. For fixed~$n,d,j$ abbreviate
\begin{equation*}
 A=e^{nw_{s,j}},\qquad B=e^{-nw_{s,j-d}},\qquad P=A_-,\qquad Q=B_-\,.
\end{equation*}
In~\eqref{eq:modes} the constant terms in~$y$ are~$\Phi_n,\Phi_{-n}$. The pair contributes~$-q^{nd}(PQ+P+Q)$ to~$J_nJ_{-n}-\Phi_n\Phi_{-n}$. For each label and Laurent coefficient the factor multiplying~$q^{nd}$ is polynomial in~$n,j,d,s$ over~$\E$. Summing over~$1\le j\le d$ introduces at most polynomial growth in~$d$. The sums therefore converge absolutely, uniformly in~$s$, and define Taylor series at~$q=0$ since the Lambert coefficients converge normally for~$|q|<1$.

To integrate in time we use
\begin{equation}\label{eq:primitive}
 \Res_y T(PQ+P+Q)=\frac1n\frac{\dd}{\dd s}\Res_y(A_+Q+P-Q)\,.
\end{equation}
Indeed~\eqref{eq:inverseflow} gives~$\partial_s A=nTA$ and~$\partial_s B=-nTB$. In the residue of a product with~$Q$ we may discard a strictly negative part, since two such parts multiply to powers at most~$-2$. Against~$A_+$ we may discard a polynomial. Hence
\begin{align*}
 \frac1n\frac{\dd}{\dd s}\Res_y(A_+Q)
 &=\Res_y\big((TA)_+Q-A_+(TB)_-\big)\\
 &=\Res_y T(AQ-A_+B)
  =\Res_y T(PQ-A_+B_+)
  =\Res_y TPQ\,.
\end{align*}
Here~$T$ is polynomial. The derivative of~$P-Q$ divided by~$n$ contributes the residue of~$T(A+B)$, equal to that of~$T(P+Q)$. This proves~\eqref{eq:primitive}.

At~$s=1$ both inverses defining~$A,B$ become their time-zero values with the pole index increased by one and~$y$ replaced by~$y+1$, by~\eqref{eq:inverseflow}. Translation preserves polynomials, strictly negative powers as a subspace, and the coefficient of~$y^{-1}$. Thus it commutes with both projections and preserves~$\Res_y$. The endpoint at~$s=1$ for~$j$ therefore equals the endpoint at~$s=0$ for~$j+1$. Integrating~\eqref{eq:primitive} and summing over~$j$ leaves the difference of the time-zero residues at~$j=d+1$ and~$j=1$, divided by~$n$.

At~$j=d+1$ we have~$B=e^{-nw}$, so~$B_+=1$. Since~$PQ$ has zero residue, the upper residue is~$\Res_y(AB-B)$. At~$j=1$ we have~$A=e^{nw}$, so~$A_+=1$ and the lower residue is~$\Res_y A$. Their difference is
\begin{equation*}
 \Res_y\big(\exp(nU_d(y))-e^{-nw(y)}-e^{nw(y)}\big)
 =\Res_y\exp(nU_d(y))\,,
\end{equation*}
since~$w(y)=-y^{-1}+O(y^{-2})$. Together with the factor~$-q^{nd}/(2n)$ from the mode pair this gives~\eqref{eq:res}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:one}]
The constant and linear terms of the exponential in~\eqref{eq:res} have zero residue. Indeed the translates~$w(y-d)$ and~$w(y)$ in~\eqref{eq:diff} have the same residue, and the remaining sum is polynomial in~$y$. Each Laurent coefficient of~$U_d$ is polynomial in~$d$ by expansion at infinity and summation of powers. It vanishes at~$d=0$. Hence for each integer~$b\ge2$ there are coefficients~$c_\ell\in\E$, depending on~$b$, such that
\begin{equation*}
 [t_{[r]}]\Res_y U_d^b=\sum_{\ell\ge b}c_\ell d^\ell\,.
\end{equation*}

Assign~$d$ weight one. Replacing~$y$ by~$y-d$ preserves the bound, and summing powers from~$1$ to~$d$ raises the bound on~$T$ by at most one. Thus~$U_d$ has bound~$-1$. Extracting~$[t_{[r]}]$ and~$\Res_y$ adds~$W+1$, so~$c_\ell$ has bound~$W-b+1-\ell$. Since~$\E$ has no negative weights, only~$b\le\ell\le W-b+1$ can occur. In particular only finitely many powers of the exponential contribute.

For parity set~$t_i^*=(-1)^{k_i}t_i$ and~$\mathbf t^*=(t_i^*)_i$. We display the label dependence as~$V_{\mathbf t}$ and by a final argument~$\mathbf t$ in~$f_s,w,T,U_d$. In~\eqref{eq:field} reflection of the modes and of time gives~$f_s(q/x;\mathbf t)=-f_{1-s}(x;\mathbf t^*)$. To check this by induction on label degree, use~$\rho(-n)-\mathbf1_{u<s}=-(\rho(n)-\mathbf1_{u>s})$ away from ties. The factor~$q^{-n}$ from reflection acts on the input coefficient. Indeed
\begin{equation*}
 q^{-n}\big(V'_{\mathbf t}(f_u(\,\cdot\,;\mathbf t))\big)_{-n}
 =\big(V'_{\mathbf t}(-f_{1-u}(\,\cdot\,;\mathbf t^*))\big)_n
 =-\big(V'_{\mathbf t^*}(f_{1-u}(\,\cdot\,;\mathbf t^*))\big)_n\,.
\end{equation*}
The induction starts at~$\Phi(q/x)=-\Phi(x)$. The reflection holds by meromorphic continuation. At~$s=0$ put~$x=e^{-w(y;\mathbf t)}$, so~$f_0(q/x;\mathbf t)=y$. The shift in~\eqref{eq:flow} then gives
\begin{equation*}
 f_0(qe^{-w(y;\mathbf t)};\mathbf t^*)
 =1+f_1(e^{-w(y;\mathbf t)};\mathbf t^*)=1-y\,.
\end{equation*}
By uniqueness, $w(1-y;\mathbf t^*)=-w(y;\mathbf t)$. The finite sum in~\eqref{eq:diff}, extended polynomially to~$-d$, is minus the sum over~$1-d,\ldots,0$. Reindexing by~$i\mapsto1-i$ and using~$T(-y;\mathbf t^*)=T(y;\mathbf t)$ gives
\begin{equation*}
 U_{-d}(1-y;\mathbf t^*)=-U_d(y;\mathbf t)\,.
\end{equation*}
Reflection~$y\mapsto1-y$ negates the residue. In the coefficient of~$t_{[r]}d^\ell$ of~$\Res_y U_d^b$, negating~$d$ and changing the labels contributes~$(-1)^{\ell+D}$, while the reflected expression contributes~$(-1)^{b+1}$. Hence~$\ell+D+1\equiv b\pmod 2$ for every surviving term.

In~\eqref{eq:res} the term indexed by~$b,\ell$ is a rational multiple of~$c_\ell\sum_{n,d>0}n^{b-2}d^\ell q^{nd}$. The exponents differ by at least two. Lemma~\ref{lem:deriv} gives the sum bound~$b+\ell-1$ and parity~$b+\ell-1\equiv D\pmod 2$. Multiplication by~$c_\ell$ preserves that parity and gives bound~$W$ by~\eqref{eq:prod}. This proves the assertion for odd~$D$. The even case follows from Lemma~\ref{lem:parity}.
\end{proof}

\paragraph{One odd insertion.}
We specialize~\eqref{eq:res} to the list~$(k)$ with~$k$ odd. The resulting formula will be used for the fourth Chern character and for the sharpness of Theorem~\ref{th:main}. Put~$Y=y-1/2$ and let~$w_\circ(Y)$ be~$w(Y+1/2)$ at zero labels. By~\eqref{eq:local} it is odd in~$Y$. For~$d\ge1$ set
\begin{equation*}
 B_{k,d}(Y)=\sum_{i=1}^d(Y+\tfrac12-i)^k,\qquad
 \nabla_d(Y)=w_\circ(Y-d)-w_\circ(Y)\,.
\end{equation*}
The constant term of~$U_d$ in~$t_1$ is~$\nabla_d=O(Y^{-2})$. By~\eqref{eq:inverseflow} and~\eqref{eq:diff}, its linear coefficient is~$B_{k,d}/k!+O(Y^{-3})$. The error is a difference of translates of a series starting at~$Y^{-2}$ and has zero residue even after multiplication by~$\exp(n\nabla_d)$. Extracting~$t_1$ gives
\begin{equation}\label{eq:oddone}
 S_{(k)}=-\frac1{2k!}\sum_{b=1}^{(k+1)/2}\frac1{b!}
 \sum_{n,d\ge1} n^{b-1}q^{nd}\Res_Y B_{k,d}(Y)\nabla_d(Y)^b\,.
\end{equation}
The constant term of the exponential gives no residue against a polynomial. The upper limit follows from~$\deg_Y B_{k,d}=k$. Write~$\varpi_j=[Y^{-2j-1}]w_\circ(Y)$ for~$j\ge0$. Translating the first term of the difference in the residue for~$b=1$ yields
\begin{equation}\label{eq:oddtranslate}
 \Res_Y B_{k,d}\nabla_d
 =2\sum_{j=0}^{(k-1)/2}\binom{k}{2j}\varpi_j\sum_{i=1}^d(i-\tfrac12)^{k-2j}\,.
\end{equation}
Indeed the polynomial multiplying~$w_\circ(Y)$ becomes~$B_{k,d}(Y+d)-B_{k,d}(Y)$, whose even powers of~$Y$ give the displayed sum.

\section{Two marks and the transport equation}\label{sec:two}
Fix a nonempty list~$\bk=(k_1,\ldots,k_r)$ of nonnegative indices with even sum~$D$ and write~$W=D+2r$. We consider the two-mark terms in~\eqref{eq:table}--\eqref{eq:leg}. By Lemma~\ref{lem:parity} we need only trees with degree-zero labels. We set these labels equal to~$1$ to compute the scalar. The two marks account for the entire surface degree, so the number of cuts at each vertex selects the row of~\eqref{eq:table}. Two cuts select only the~$R_{r'}$ term. On an unsigned leg we retain only~$\rho(n)$. Let~$B_{\bk}$ be the scalar obtained by factoring out~$K^2$ before the surface trace and averaging over the vertex orders. This definition involves no division by an intersection number.

\begin{prop}\label{prop:two}
For every nonempty list~$\bk$ of nonnegative indices of even total~$D$ one has~$B_{\bk}\in\eqp{W}{0}$.
\end{prop}
We prove the proposition at the end of Section~\ref{sec:primitive}. First we reduce both marks to positive Fourier modes. The unique path between their vertices then gives a recursion. Solving the associated transport equation separates the sum into an integral over time and a boundary term. One part of the boundary term reduces to products of single sums. The rest must be combined with the integral before we can apply the three-term test of Section~\ref{sec:criterion}.

\subsection{Orienting the cuts}
Order the two marks and take the unique path between their vertices, allowing the empty path when they coincide. For a signed leg use its flag mode. For a cut in~$B_{r'}$ at an endpoint of a nonempty path, use the sum of the modes on the side excluding the path flag. If the cut shares its vertex with a signed leg, exclude that leg instead. The two sides give opposite sums by conservation, so this choice preserves the absolute value. For the two cuts in~$R_{r'}$ use~$\nu_I,\nu_J$ in that order.

Let~$\chi$ be a bounded rational-valued function on the nonzero integers.\phantomsection\label{nt:modes} Write~$S(\chi)$ for the ordered sum below, replacing the sign of each marked mode~$n$ by~$\chi(n)$. Thus a cut carries~$n\chi(n)$ and a marked leg carries~$\rho(n)\chi(n)$. A cut of mode zero contributes zero.

Fix the vertex order and give the labelled vertices variables of increasing radii between~$q$ and~$1$ as in Section~\ref{sec:zero}. Sum over spanning trees and ordered pairs of vertices for the marks, allowing repetition. For slots with variables~$x,x'$ joined by an edge use~$(\partial\Phi)(x/x')$, independent of orientation. An ordinary free slot carries a leg~$\Phi(x)$. Take the constant term in all variables. In the following rules omit any choice with a negative size or a negative number of free slots.
\begin{enumerate}
\item At an unmarked vertex of index $k$ with $j$ incident tree edges use $k+2-j$ free slots and divide by $(k+2-j)!$.
\item At a marked vertex of index~$k$ sum over sizes~$p\ge0$ for each mark there. Size zero represents a signed leg and positive size a cut. Use a group of~$p$ slots for each mark and a main group of size~$k-\sum p$, summing over the marks at this vertex. The path edge at a marked endpoint, if present, is already assigned to the vertex variable. Distribute all other incident edges among these groups. For a group of size $c$ assigned $j$ edges, include $c!/(c-j)!$ and $c-j$ free slots. Divide once by $k!$ at the vertex.
\item The main group uses the vertex variable $x$. A mark of size zero supplies an extra leg $\sum_{n\ne0}\rho(n)\chi(n)x^n$. For a mark of positive size give its group a fresh variable~$\xi$ of the same radius as~$x$. Use the following expression as a Fourier multiplier acting by coefficient extraction in~$\xi$.
\begin{equation}\label{eq:cutfactor}
 \frac{1}{p}\sum_{n\ne0}n \chi(n)x^n\xi^{-n}.
\end{equation}
If $F(\xi)$ is the product on the group before including~\eqref{eq:cutfactor}, its contribution after taking the constant term in $\xi$ is $p^{-1}\sum_{n\ne0}n\chi(n)x^n[\xi^n]F(\xi)$. No edge joins copies of the same vertex, so $F$ is holomorphic in an annulus about this circle. Cauchy estimates on either side give exponential decay of $x^n[\xi^n]F(\xi)$ as $|n|\to\infty$. Thus the multiplier acts by an absolutely convergent sum even though the kernel alone need not converge on $|x|=|\xi|$.
\end{enumerate}
Finally average over the vertex orders. Write~$S_{++}=S(\mathbf1_{n>0})$ for the sum in which both marked modes are positive.\phantomsection\label{nt:pp}

\begin{lemma}\label{lem:cuts}
For~$D$ even, the sum with constant multiplier satisfies~$S(1)\in\eqp{W}{0}$, and
\begin{equation}\label{eq:proj}
 8B_{\bk}=S(\sgn)=4S_{++}-S(1)\,.
\end{equation}
\end{lemma}
\begin{proof}
The product of the vertex signs is~$(-1)^D=1$. First compare the slot counts at a marked vertex of index~$k$. For a single signed leg at a path endpoint, choose the path flag and the signed leg in~$(k+2)(k+1)$ ways. Dividing by~$(k+2)!$ leaves~$1/k!$, and the mark contributes~$-K/2$ times its sign. For two signed legs at one vertex the choice is unordered, leaving~$1/(2k!)$.

For a single cut, distinguish the path flag or, if the other mark is at this vertex, the signed leg. The cut separates~$p\ge1$ flags from this distinguished flag. There are~$k+1$ choices of the flag and~$\binom{k}{p}$ choices of the separated group. Including both orders of the parts in~$B_{k+1}$ and dividing by~$(k+1)!$ gives
\[
  \frac{2(k+1)\binom{k}{p}(p-1)!(k-p)!}{(k+1)!}=\frac2p\,.
\]
The factor~$-K/(4k!)$ in~\eqref{eq:table} thus leaves~$-K/(2pk!)$. For two cuts at one vertex the multinomial count for the ordered parts of sizes~$p,p',k-p-p'$ gives~$1/(pp')$ after including the factorials in~$R_k$ and dividing by~$k!$. The remaining factor is~$K^2/(8k!)$. In each case the falling factorials in the rules above assign the remaining distinguishable edges to slots.

For distinct endpoints the sum~$S(\sgn)$ counts each choice twice, once for each order. At a single vertex a cut and a leg likewise occur in both orders. For two legs at that vertex the factor~$1/2$ was already found in the slot count, and for two cuts the parts in~$R_k$ are already ordered. Thus the common factor relating the graph sum to~$S(\sgn)$ is~$(-K/2)^2/2$, proving the first equality.

For nonzero modes~$n,m$, their sign product is twice the indicator of equal signs minus one. The sums with both modes positive and both negative agree. Indeed, if there are~$c$ cuts, there are~$D+2-c$ legs in the tree. Under reversal as in Lemma~\ref{lem:parity} the leg factors~$\rho$ and the~$c$ bare cut modes together give sign~$(-1)^{D+2-c+c}=1$. This proves the second equality.

For~$S(1)$ a cut acting on a group with product~$F$ gives~$(\partial F)(x)/p$ by~\eqref{eq:cutfactor}, with the constant term killed by the derivative. Apply each derivative by the product rule before identifying the group variable with the vertex variable. The resulting factors are generators of Lemma~\ref{lem:CT}. The~$W-c$ flags contribute at most~$W-c$ to the weight and the~$c$ derivatives add at most~$c$. Taking constant terms proves the bound.
\end{proof}

\subsection{The path between the marks}\label{sec:path}
Return to the polynomials~$V,T=V''$, the fields~$f_s,\Omega_s$ and the independent uniform vertex times of Section~\ref{sec:one}. Here~$s,u\in[0,1]$ denote times, $\partial=x\,\dd/\dd x$ acts on the Fourier variable, and~$\Res_y$ extracts~$[y^{-1}]$ at infinity. For the field~$\Phi+\partial\Omega_s$ write~$J_a(y)$ for its Fourier coefficient at mode~$a$, suppressing~$s$. Define its positive part~$J_s^+$ by
\[
 J_s^+(y,x)=\sum_{a>0}J_a(y)x^a,\qquad J_a(y)=[x^a](\Phi+\partial\Omega_s).
\]
Thus the superscript~$+$ selects strictly positive modes in~$x$ as in~\eqref{eq:modes}. The subscripts~$+,-$ on Laurent series in~$y$ select nonnegative and strictly negative powers, respectively. Define the source~$b_s$ for a marked endpoint by
\begin{equation}\label{eq:source}
 b_s(x)=\Res_y\frac{T(y)J_s^+(y,x)}{y-f_s(x)}\,.
\end{equation}
Define the path field~$\mathcal H_s(x)$ by its Fourier coefficients, writing~$(G)_a=[x^a]G$. For~$a\in\Z\setminus\{0\}$ use the integral below and set the zero mode to zero.
\begin{equation}\label{eq:Hpath}
 (\mathcal H_s)_a=\int_0^1\big(\rho(a)-\mathbf1_{u<s}\big)
 \big(b_u+T(f_u)\partial \mathcal H_u\big)_a\,\dd u,\qquad (\mathcal H_s)_0=0.
\end{equation}
Each factor~$T$ adds one label, so the equation determines the field successively in total label degree.

\begin{lemma}\label{lem:markedpath}
For the ordered marks of Lemma~\ref{lem:cuts} the positive-mode sum is
\begin{equation}\label{eq:fullpath}
 S_{++}=[t_{[r]}]\int_0^1\CT_x\left(
 \Res_y\frac{T(y)(J_s^+)^2}{y-f_s(x)}+b_s\partial \mathcal H_s\right)\dd s\,.
\end{equation}
\end{lemma}
\begin{proof}
At time~$s$ each slot in the main group or a positive-size group can carry a leg or an entire unmarked branch. The sum over these choices is~$f_s$ by~\eqref{eq:field}. In a power~$f_s^c$, assigning~$j$ specified branches to distinct factors gives the required~$c!/(c-j)!$. Expanding~$\Omega_s=\sum_{p\ge1}f_s^p/(py^p)$ accounts for the positive sizes. For $p>0$ the $y^{-p}$ coefficient of $J_s^+$ gives the positive modes of $\partial(f_s^p)/p$ as in~\eqref{eq:cutfactor}. Its~$y^0$ coefficient gives a positive leg. For any Laurent series~$R$ bounded above in~$y$,
\[
 \Res_y\frac{R(y)}{y-f_s(x)}=R_+(f_s(x))
\]
by geometric expansion in~$f_s(x)/y$. For the term~$t_i y^{k_i}/k_i!$ of~$T(y)$ the denominator in~\eqref{eq:source} therefore supplies~$f_s^{k_i-p}$ for the main group if~$p\le k_i$ and zero otherwise. For two marks at the same vertex use the two factors of~$(J_s^+)^2$ in their assigned order. The main group then has size~$k_i-p-p'$ for the two sizes~$p,p'$. This gives the first summand of~\eqref{eq:fullpath}.

For distinct vertices follow the path from the first mark to the second. If the first edge goes from time~$s$ to time~$u$ and has mode~$a$ at the first end, the other end has mode~$-a$. Conservation selects mode~$a$ from the remaining factors there. The edge weight is~$a(\rho(a)-\mathbf1_{u<s})$ by~\eqref{eq:field}. This is precisely the multiplier in~$\partial\mathcal H_s$. The term~$b_u$ ends the path at the second mark. At an interior vertex the incoming and outgoing flags are ordered, so choosing them leaves~$1/k!$ from~$1/(k+2)!$. The resulting factor~$T(f_u)$ multiplies the next path edge~$\partial\mathcal H_u$.

Thus each nonempty path occurs once in~$b_s\partial\mathcal H_s$. The constant term imposes conservation at the first endpoint. Multiplication of the square-zero labels distributes disjoint vertex sets to the branches, and integration over the independent times averages their joint order. Extracting~$[t_{[r]}]$ completes the count.
\end{proof}

Differentiation of~\eqref{eq:Hpath} removes the integral over the next time. To eliminate the remaining path field we construct a particular solution with source~$b_s$. For a positive mode~$n$ and an integer shift~$l\le0$ put~$E_{s,l,n}(y)=\exp(-nw_{s,l}(y))$ using~\eqref{eq:inverse}. Define auxiliary fields~$\mathcal Q_s,\Psi_s$ by
\begin{equation}\label{eq:transportfields}
 \mathcal Q_s(x)=\sum_{n>0,\,l\le0}\frac{q^{-ln}x^n}{n}
 \left.(1-(E_{s,l,n})_+)\right|_{y=f_s(x)},\qquad
 \Psi_s=\mathcal H_s+\mathcal Q_s .
\end{equation}
Project in~$y$ before substituting~$y=f_s(x)$. On fields in~$x$ let~$\partial_s$ differentiate at fixed~$x$ and set~$\mathcal L_s=\partial_s+T(f_s)\partial$. For a time-dependent quantity~$F_s$ write~$[F_s]_{s=0}^{s=1}=F_1-F_0$.

\begin{lemma}\label{lem:pathtransport}
For~$0\le s\le1$ the fields satisfy
\begin{equation}\label{eq:transport}
 \mathcal L_s f_s=0,\qquad \mathcal L_s \mathcal Q_s=b_s,\qquad
 \mathcal L_s\Psi_s=0\pmod{\text{functions independent of }x}.
\end{equation}
Consequently the contribution of nonempty paths before label extraction satisfies
\begin{equation}\label{eq:split}
 \int_0^1\CT_x b_s\partial \mathcal H_s\,\dd s
 =\left[\CT_x \mathcal Q_s\partial\Psi_s\right]_{s=0}^{s=1}
    -\int_0^1\CT_x b_s\partial \mathcal Q_s\,\dd s .
\end{equation}
\end{lemma}
\begin{proof}
For fixed real $0<q<1$ the fields above converge normally on compact subannuli of $q<|x|<1$, coefficientwise in the labels. Each projection used in~\eqref{eq:source} and~\eqref{eq:transportfields} requires only finitely many Laurent coefficients for a fixed list. These coefficients are polynomial in the shift and the mode, uniformly bounded in $s$ for fixed shift and mode. This follows from the strictly negative zero-label inverse in~\eqref{eq:inverse} and nilpotence. In~\eqref{eq:transportfields} the sum over $l$ has geometric decay and $|x|<1$ controls $n$. The bounded multipliers in~\eqref{eq:Hpath} preserve analyticity on the annulus, and derivatives can be taken on smaller compact subannuli. The time dependence is polynomial by induction. Thus we may take the derivatives and integrals below coefficientwise.

By~\eqref{eq:flow}, $\partial_s f_s=-T(f_s)\partial f_s$. Thus transport of a polynomial evaluated at~$f_s$ differentiates its coefficients only. Write~$E=E_{s,l,n}$. At fixed~$y$, equation~\eqref{eq:inverseflow} gives~$\partial_s E=-nTE$. In~\eqref{eq:transportfields}, transport also differentiates~$x^n$, so the factor multiplying~$q^{-ln}x^n$ becomes
\begin{equation*}
 (TE)_++T(1-E_+)=\big(T(1+E_-)\big)_+
\end{equation*}
evaluated at~$f_s$. This is the corresponding term in~$b_s$ by~\eqref{eq:modes} and~\eqref{eq:source}.

Differentiating the term integrated from~$0$ to~$s$ in~\eqref{eq:Hpath} gives~$\partial_s(\mathcal H_s)_a=-(b_s+T(f_s)\partial\mathcal H_s)_a$ for~$a\ne0$. Since~$(\mathcal H_s)_0=0$, we have
\begin{equation*}
 \mathcal L_s\mathcal H_s=-b_s+\CT_x\big(b_s+T(f_s)\partial\mathcal H_s\big)\,.
\end{equation*}
Adding the equation for~$\mathcal Q_s$ proves~\eqref{eq:transport}. The residual constant disappears under~$\partial$. Differentiating the boundary expression gives
\[
 \frac{\dd}{\dd s}\CT_x \mathcal Q_s\partial\Psi_s
 =\CT_x b_s\partial\Psi_s-\CT_x\partial\big(\mathcal Q_s T(f_s)\partial\Psi_s\big)
 =\CT_x b_s\partial\Psi_s .
\]
The last equality uses~$\CT_x\partial G=0$ for every Laurent series~$G$. Integrate over~$s$ and use~$\Psi_s=\mathcal H_s+\mathcal Q_s$ to obtain~\eqref{eq:split}.
\end{proof}

Call the bracket in~\eqref{eq:split} the \emph{endpoint term}. Before extracting the labels, the rest of~\eqref{eq:fullpath} is the \emph{local term}
\begin{equation}\label{eq:localterm}
 \int_0^1\CT_x\left(\Res_y\frac{T(y)(J_s^+)^2}{y-f_s(x)}
                           -b_s\partial\mathcal Q_s\right)\dd s\,.
\end{equation}
Its integrand involves fields at just one time. Section~\ref{sec:primitive} will evaluate it together with a correction from the endpoint term.

\subsection{The endpoint term}\label{sec:endpoint}
We compare the two boundary values on concentric circles. The only possible pole between them is at~$x=1$. Near~$x=1$ use the coordinate~$y$ with inverse given by~$w=w_{0,1}$ from~\eqref{eq:inverseflow}, so that
\[
 y=1+f_1(x),\qquad x=e^{w(y)}.
\]
Indeed~\eqref{eq:flow} gives $f_1(x)-\Phi(x)=f_0(qx)-\Phi(qx)$, regular at $1$. Thus $y=-1/\log x+O(1)$ with fixed principal part, so functions regular at $1$ give only nonpositive powers of $y$ and conversely. For a field $F_s(x)$ write $\widehat F_1(y)=F_1(e^{w(y)})$ for its expansion in this coordinate. A prime on a function of $y$ means $\dd/\dd y$. For a positive integer level~$d$ and mode~$n>0$ define the shift difference~$\Delta_d$, the endpoint factors~$K_{d,n},J_{d,n}$ and the series~$\mathcal K$ by
\begin{align}
 \Delta_d(y)&=w(y)-w_{0,1-d}(y)
 =w(y)-w(y+d)+\sum_{i=0}^{d-1}T(y+i),\notag\\
 K_{d,n}(y)&=e^{n\Delta_d(y)},\qquad
 J_{d,n}(y)=e^{nw(y)}\big(1+(e^{-nw_{0,1-d}(y)})_-\big),\label{eq:KJ}\\
 \mathcal K(y)&=\sum_{d,n>0}\frac{q^{dn}}n(K_{d,n}(y)-1).\notag
\end{align}
For two independent pairs~$(d,n),(e,m)$ of positive integers, write~$K_d,J_d$ for~$K_{d,n},J_{d,n}$ and~$K_e,J_e$ for~$K_{e,m},J_{e,m}$. These one-subscript abbreviations for~$J$ replace the Fourier notation of Section~\ref{sec:path}. The modes~$n,m$ remain separate even on~$d=e$. The shifts in~\eqref{eq:KJ} follow from~\eqref{eq:inverseflow}. In particular $J_d-1$ has only strictly negative powers of $y$ at every label degree.

\begin{lemma}\label{lem:endmatching}
On~$q<|x|<1/q$ the field~$\mathcal H_1$ is holomorphic and~$\mathcal Q_1$ is meromorphic with only a possible pole at~$1$. On~$1<|x|<1/q$ we have
\begin{equation}\label{eq:ends}
 \mathcal Q_0(qx)=\mathcal Q_1(x),\qquad \mathcal H_0(qx)=\mathcal H_1(x).
\end{equation}
In the coordinate~$y=1+f_1(x)$ we have
\begin{equation}\label{eq:principal}
 \widehat{\mathcal Q}_1(y)=-\sum_{d,n>0}\frac{q^{dn}}n(K_d-J_d),\qquad
 (\widehat\Psi_1)_+=-\mathcal K_+\pmod{\text{constants in }y}.
\end{equation}
\end{lemma}
\begin{proof}
At~$s=1$ the multiplier in~\eqref{eq:Hpath} is~$\rho(a)-1=q^a\rho(a)$ for almost every~$u$. Thus the positive modes of~$\mathcal H_1$ gain a factor~$q^a$ relative to~$\mathcal H_0$, giving the larger annulus of convergence. Comparing all modes, including the zero modes, proves the second equality of~\eqref{eq:ends}.

In~$\mathcal Q_1$ the summand with~$l=0$ vanishes because~$w_{1,0}(y)=w(y+1)$ has only negative powers, so~$(E_{1,0,n})_+=1$. For~$l\le-1$ the factor~$q^{-ln}$ gives convergence up to~$|x|<1/q$ away from the poles of~$f_1$. At fixed labels the polynomial degrees in~$f_1$ are bounded independently of~$l,n$, giving at most a pole at~$1$. To compare with~$\mathcal Q_0(qx)$, the term indexed by~$l\le0$ there has factor~$q^{-(l-1)n}x^n$. It matches the term indexed by~$l-1$ in~$\mathcal Q_1(x)$ since
\begin{equation*}
 w_{1,l-1}(y)=w_{0,l}(y+1),\qquad f_0(qx)=1+f_1(x)
\end{equation*}
and translation in~$y$ commutes with both Laurent projections.

For the expansion at~$1$ put~$l=-d$ in~$\mathcal Q_1$. Then~$w_{1,-d}(y-1)=w_{0,1-d}(y)$ and~$x^n=e^{nw(y)}$. Thus
\begin{equation*}
 x^n\big(1-(E_{1,-d,n})_+(y-1)\big)=J_d-K_d\,.
\end{equation*}
This proves the first identity in~\eqref{eq:principal}. The second follows because~$J_d-1$ has only negative powers and~$\mathcal H_1$ is regular at~$1$.
\end{proof}

Extend~$\mathcal B$ in~\eqref{eq:bracket} by~$\E$-linearity and apply it coefficientwise in the labels. Give~$d,e,n,m$ weight one.

\begin{lemma}\label{lem:endcorrection}
The endpoint term has the following decomposition with correction polynomial~$P_{\rm end}$.
\begin{align}
 P_{\rm end}&=\frac1{nm}\Res_y\big(J_d' K_e+J_e' K_d\big),\notag\\
 \left[\CT_x \mathcal Q_s\partial\Psi_s\right]_0^1
 &=\Res_y \widehat{\mathcal Q}_1(y)\widehat\Psi_1'(y)\notag\\
 &=-\Res_y\mathcal K(y)\widehat\Psi_1'(y)+\mathcal B(P_{\rm end})\,.\label{eq:endremainder}
\end{align}
At each label coefficient~$P_{\rm end}$ is polynomial in~$d,e,n,m$ over~$\E$. It has bound~$-2$ before label extraction.
\end{lemma}
\begin{proof}
Take both constant terms in the bracket of~\eqref{eq:split} on a circle of radius~$R\in(q,1)$. Write~$\partial\Psi_s\,\dd x/x=\dd\Psi_s$ and substitute~$qx$ for~$x$ in the time-zero integral. By~\eqref{eq:ends} the bracket becomes the inner integral minus the outer one at time one, with radii~$R$ and~$R/q$. The difference is~$-\Res_{x=1}\mathcal Q_1\,\dd\Psi_1$. This minus sign cancels the sign from the simple pole of~$y$ at~$x=1$.

By~\eqref{eq:principal}, $\widehat{\mathcal Q}_1+\mathcal K=\sum_{d,n>0}q^{dn}(J_d-1)/n$ has strictly negative powers. Only the derivative of the polynomial part of~$\widehat\Psi_1$ contributes against it. Integrating by parts gives
\[
 \Res_y (J_d-1)\widehat\Psi_1'
 =-\Res_y (J_d-1)\mathcal K_+'=\Res_y J_d'\mathcal K .
\]
On expanding~$\mathcal K$, the factor accompanying~$q^{dn+em}$ is~$\Res_y J_d' K_e/(nm)$ since~$\Res_y J_d'=0$. Grouping the two orders of the independent levels gives~$P_{\rm end}$. On~$d=e$ the two terms agree after exchanging~$n,m$ in the sum, accounting for the half weight in~\eqref{eq:bracket}.

The derivative~$J_d'$ is divisible by~$n$ and~$K_e-1$ by~$m$, so both denominators cancel inside the residue. At fixed label degree every exponential has finitely many positive powers and polynomial Laurent coefficients by~\eqref{eq:inverse}. The residue thus uses only finitely many of these coefficients. Each inverse has bound~$-1$ by~\eqref{eq:inverse}, so the exponentials have bound zero. The derivative lowers the bound by one, the residue raises it by one and division by~$nm$ leaves bound~$-2$.
\end{proof}

\subsection{Reconstruction from the principal part}\label{sec:reconstruct}
To estimate~$\Res_y\mathcal K\widehat\Psi_1'$ in~\eqref{eq:endremainder}, we reconstruct a field for each summand of the principal part in~\eqref{eq:principal}. This lets us control the powers of the two summation indices separately.

Put~$A_{d,n}(y)=(K_d(y)-1)/n$, so~$\mathcal K=\sum_{d,n>0}q^{dn}A_{d,n}$. The Laurent coefficients of~$A_{d,n}$ are polynomials in~$d,n$ over~$\E$ with the labels adjoined. Every Laurent coefficient of $\Delta_d$ is polynomial in $d$ and vanishes at zero. For each integer~$h\ge1$, the term~$n^{h-1}\Delta_d^h/h!$ has a factor~$d^h$. Hence every monomial~$d^a n^c$ satisfies~$a>c$. The bound on $A_{d,n}$ is $-1$.

For each~$d,n$ consider a field~$Z_s(x;d,n)$ on~$q<|x|<1$, holomorphic in~$x$ and differentiable in~$s$, coefficientwise in the labels. Require~$Z_1$ to extend to~$q<|x|<1/q$ with only a possible pole at~$1$. Suppressing the parameters, impose
\begin{equation}\label{eq:lift}
 \mathcal L_s Z_s=0,\qquad Z_0(qx)=Z_1(x),\qquad
 (\widehat Z_1)_+=-(A_{d,n})_+ .
\end{equation}
The first two equalities are modulo functions independent of~$x$, the third modulo constants in~$y$. The matching in the second equality is on~$1<|x|<1/q$.

\begin{lemma}\label{lem:reconstruct}
The conditions~\eqref{eq:lift} determine~$Z_s$ uniquely modulo functions independent of~$x$. There is a representative polynomial in~$\Phi$ and its Euler derivatives with coefficients in~$\E[d,n,s]$ at every label degree. It has bound~$-1$ before label extraction, and every monomial~$d^a n^c$ in this expression has~$a>c$.
\end{lemma}
\begin{proof}
We construct the solution by induction on label degree. For the time-dependent part put
\[
 R_s(x)=-\int_0^s T(f_u(x))\,\partial Z_u(x)\,\dd u\,.
\]
Since~$T$ has positive label degree, the current coefficient of~$R_s$ is known from lower degrees. Inductively it is polynomial in~$\Phi$ and its derivatives with coefficients in~$\E[d,n,s]$. At this degree take~$Z_s=F+R_s$ with~$F$ independent of time. As~$R_0=0$, matching requires~$F(qx)-F(x)=R_1(x)$ up to constants. The finite antiderivative in the proof of Lemma~\ref{lem:CT} gives a polynomial solution even before taking the quotient by constants.

The prescribed principal part at~$1$ is that of~$-(A_{d,n})_+(1+f_1(x))$, with the substitution made before taking label coefficients. Correct the discrepancy by a time-independent linear combination of~$\partial^j\Phi(x)$ for~$j\ge0$. In the local parameter~$v=\log x$ the leading term of~$\partial^j\Phi$ is~$(-1)^{j+1}j!v^{-j-1}$. Subtract the discrepancy from the highest pole down. These corrections have constant~$q$-differences, so matching modulo constants is preserved even for a simple pole. They leave the transport equation unchanged at the current degree, since the spatial derivative there is multiplied by~$T(f_s)$. This proves existence.

Suppose two solutions first differ modulo constants at a given label degree. The transport equation makes the difference at that degree independent of time modulo constants. The prescribed principal parts agree, so this difference is regular at~$1$. It is therefore holomorphic on $q<|x|<1/q$ with constant $q$-difference on the overlap. For the Laurent coefficients $D_a$ of this difference on the larger annulus, matching gives $(q^a-1)D_a=0$ for $a\ne0$. This leaves only a constant.

The construction is linear in the prescribed input and introduces no further powers of~$d,n$. Thus they retain the inequality~$a>c$ in the chosen representative. If~$Z_u$ has bound~$-1$ in lower degrees, then~$R_s$ has bound~$-2$ since~$T(f_u)$ has bound~$-2$ and~$\partial$ costs one. Hence~$F$ has bound~$-1$. The desired principal part has the same bound since~$1+f_1$ has bound one. By~\eqref{eq:local} the variable~$v$ has weight~$-1$, so the coefficient of~$v^{-j-1}$ has bound $-1-(j+1)$ before label extraction. The correction by $\partial^j\Phi$ restores at most $j+1$.
\end{proof}

\begin{lemma}\label{lem:lift}
For even $D$ the coefficient $[t_{[r]}]\Res_y\mathcal K\widehat\Psi_1'$ belongs to $\eqp{W}{0}$.
\end{lemma}
\begin{proof}
The sum of the solutions from Lemma~\ref{lem:reconstruct} with coefficients~$q^{dn}$ satisfies the same transport, matching and principal part conditions as~$\Psi_s$ by~\eqref{eq:transport}, \eqref{eq:ends} and~\eqref{eq:principal}. The uniqueness argument applies to this sum, giving
\[
 \Psi_s(x)=\sum_{d,n>0}q^{dn}Z_s(x;d,n)\pmod{\text{functions independent of }x}.
\]
The sum and its derivatives converge normally on compact subsets away from the poles, by polynomial dependence on~$d,n$ and geometric decay in~$dn$. At each label degree the pole order is bounded independently of~$d,n$, so principal parts can be summed termwise.

For parity display the dependence on~$\mathbf t=(t_i)_{i=1}^r$ and set~$\mathbf t^*=((-1)^{k_i}t_i)_{i=1}^r$. For negative levels and modes evaluate the coefficient polynomials before summing in~$q$. The reflection in the proof of Proposition~\ref{prop:one} gives
\begin{equation}\label{eq:reflecttwo}
 w(1-y;\mathbf t^*)=-w(y;\mathbf t),\qquad
 \Delta_{-d}(1-y;\mathbf t^*)=-\Delta_d(y;\mathbf t)
\end{equation}
by signed polynomial summation. Thus $A_{-d,-n}(1-y;\mathbf t^*)=-A_{d,n}(y;\mathbf t)$. Define the reflected field
\[
 F_s(x)=Z_{1-s}(q/x;-d,-n;\mathbf t^*).
\]
Reflection reverses both derivatives in $\mathcal L_s$ and preserves the coefficient $T(f_s)$ after the label change, so $F_s$ satisfies the transport equation. Suppress the reflected parameters on the right below and write $\equiv$ for equality up to a spatial constant. On $q<|x|<1$ we have $1<|1/x|<1/q$, and hence
\[
 F_1(x)=Z_0(q/x)\equiv Z_1(1/x).
\]
The last expression continues $F_1$ to $q<|x|<1/q$ and agrees modulo constants with~$F_0(qx)$ on $1<|x|<1/q$. Thus the reflected field satisfies the matching condition. In the inverse coordinate,
\[
 \widehat F_1(y)\equiv\widehat Z_1(1-y;-d,-n;\mathbf t^*).
\]
By~\eqref{eq:reflecttwo} the prescribed principal part changes sign. Uniqueness gives $F_s(x)\equiv-Z_s(x;d,n;\mathbf t)$.

For a second pair~$(e,m)$, substitute the reconstructed series for~$\Psi_s$ in the residue. The coefficient multiplying~$q^{dn+em}$ from these two pairs is
\[
 [t_{[r]}]\Res_y A_{d,n}(y) \frac{\dd}{\dd y}\widehat Z_1(y;e,m)
\]
and is invariant under simultaneous negation of~$d,e,n,m$ for even~$D$. Indeed both factors before differentiation change sign under reflection. The derivative and the residue each introduce a further minus sign, and extracting the labels contributes~$(-1)^D=1$.

Passing to the inverse coordinate preserves the bound on~$Z_1$. Indeed in~\eqref{eq:local} at~$x=1$ we substitute~$v=w(y)$ for~$\log x$. The series~$w(y)$ has bound~$-1$ and leading term~$-1/y$. Its reciprocal has bound one by geometric expansion. Hence~$\widehat Z_1'$ has bound~$-2$. Including~$A_{d,n}$, the residue and the label extraction gives bound~$W-2$ for the displayed polynomial. Every monomial~$d^a e^b n^c m^h$ satisfies~$a>c$ and~$b>h$. Summation against~$q^{dn+em}$ gives a product of independent single sums of bounds~$a+c+1$ and~$b+h+1$ by~\eqref{eq:Lambert}. Their sum is even, so~\eqref{eq:prod} gives the required even bound~$W$.
\end{proof}

\section{A primitive for the local term}\label{sec:primitive}

The local term~\eqref{eq:localterm} and the correction~$\mathcal B(P_{\rm end})$ from Lemma~\ref{lem:endcorrection} both involve two levels. We represent their sum by a single polynomial and apply the substitutions of~\eqref{eq:subs}. They permute the endpoints of an integral. The resulting difference of integrands has a primitive whose boundary values cancel~$P_{\rm end}$, leaving the divisibility required by Lemma~\ref{lem:three}.

\subsection{Three positions and two Fourier modes}
In~\eqref{eq:localterm}, fix the two positive modes~$n,m$ and their nonpositive shifts from~\eqref{eq:modes} and~\eqref{eq:transportfields} before moving the contour. The remaining dependence on $x$ is $x^{n+m}$ times a polynomial in $\Phi(x)$ and its derivatives. Compute the constant term by inward residues with differential~$\dd x/x$ at~$x=q^j$, $j\ge1$, as for~\eqref{eq:modes}. At this pole write the two shifts as~$j-d,j-e$, respectively, defining levels~$d,e\ge j$. The total power is $q^{j(n+m)-(j-d)n-(j-e)m}=q^{dn+em}$, with $1\le j\le\min(d,e)$. At fixed labels the displaced contours tend to zero for each pair of modes, and the residue sums below have polynomial coefficients and geometric decay. This justifies grouping by $d,e$.

Write~$u\in[0,1]$ for time, reserving~$s,t$ for the substitutions in~\eqref{eq:subs}. For~$i=1,2,3$ introduce integer positions~$x_i$ along the sequence of poles and exponents~$p_i$, called momenta, by
\[
 (x_1,x_2,x_3)=(0,d,e),\qquad (p_1,p_2,p_3)=(p,b,c)=(n+m,-n,-m).
\]
Thus~$p+b+c=0$, and~$b=-n$ is a momentum, distinct from the source~$b_u$. Call the copy of $0\le u\le1$ at the pole $q^j$ segment $j$. On this segment use the coordinate~$y=f_u(x)-j+1$ near~$x=q^j$. Define the three inverse functions~$W_i$, their common velocity~$\Theta$ and their exponentials~$A,B,C$ by
\begin{equation}\label{eq:paths}
 W_i=w_{u,j-x_i}(y+j-1),\quad
 \Theta=T(y+j-1),\qquad
 A=e^{pW_1},\quad B=e^{bW_2},\quad C=e^{cW_3}.
\end{equation}
A dot denotes~$\partial_u$ at fixed~$y$ and a prime denotes~$\dd/\dd y$ at fixed~$u$. Thus~$\dot W_i=\Theta$ for all three positions. By~\eqref{eq:inverseflow} the end of segment $j$ at $u=1$ agrees with the start of segment $j+1$ at $u=0$ for the three $W_i$. Write~$\langle i\rangle$ for the start of segment~$x_i+1$. For~$i,k\in\{1,2,3\}$ and a segment integrand~$F(j,u)$ define
\[
 \int_{\langle i\rangle}^{\langle k\rangle} F
   =\sum_{j=x_i+1}^{x_k}\int_0^1 F(j,u)\,\dd u
\]
with signed summation. Reversing the endpoints reverses the sign and coincident endpoints give zero. Integrate coefficientwise in~$u$ with~$y$ fixed. For polynomial integrands the formula extends to all integer endpoints by summation of powers. Only the $W_i$ must agree at successive endpoints in the evaluation of a primitive depending on these three inverses. The factor $\Theta$ itself need not agree.

Use the projections~$+,-$ in~$y$ as in Section~\ref{sec:path}, differentiating after projection in expressions such as~$A_-'=(A_-)'$. Define the first segment integrand~$\ell_1$ by
\begin{align}
 2\ell_1=\Res_y\bigg[&
 \big(\Theta(1+B_-)\big)_+
       \left(\frac{A_-'}p C-A\frac{C_+'}c\right)\notag\\
 &+\big(\Theta(1+C_-)\big)_+
       \left(\frac{A_-'}p B-A\frac{B_+'}b\right)\bigg].
 \label{eq:localform}
\end{align}
Define~$\ell_2$ by interchanging~$(A,p)$ and~$(B,b)$ in~\eqref{eq:localform}.

\begin{lemma}\label{lem:loc}
Define the local polynomial~$P_{\rm loc}$ by
\begin{equation}\label{eq:Ploc}
 P_{\rm loc}=-2\int_{\langle 1\rangle}^{\langle 3\rangle} \ell_1 .
\end{equation}
Before label extraction the local term~\eqref{eq:localterm} equals~$\mathcal B(P_{\rm loc})$. At every label coefficient~$P_{\rm loc}$ is a polynomial in~$d,e,n,m$ over~$\E$. Its bound before extraction is~$-2$.
\end{lemma}
\begin{proof}
Fix~$n,m,d,e,j$ as above. First take the projections in the inverse variable in~\eqref{eq:localterm}, then substitute the field. Translation by~$j-1$ commutes with the Laurent projections and preserves the residue. In the shifted variable~$y$ the three polynomial factors are
\[
 M_B=(\Theta(1+B_-))_+,\qquad
 N_{BC}=(\Theta(1+B_-)(1+C_-))_+,\qquad I_C=1-C_+.
\]
Indeed, suppressing the powers of~$q$ from the two shifts, the factors~$1+B_-$ and~$1+C_-$ come from~\eqref{eq:modes}. The first summand in~\eqref{eq:localterm} evaluates to~$x^{n+m}N_{BC}$ by the same geometric expansion as in~\eqref{eq:source}. In the second summand the corresponding factors of~$b_u$ and~$\mathcal Q_u$ are~$x^n M_B$ and~$x^m I_C/m$, respectively. Since~$y=f_u(x)-j+1$,
\begin{equation*}
 \partial(x^m I_C/m)=x^m I_C+x^m I_C'\,\partial f_u/m\,.
\end{equation*}

At~$x=q^j e^{W_1}$ we have~$\dd x/x=W_1'\,\dd y$, $(\partial f_u)W_1'=1$ and~$AW_1'=A'/p$. The original residue is minus the coefficient of~$y^{-1}$, as in~\eqref{eq:modes}. Removing the common factor~$-q^{dn+em}$ leaves
\[
  \Res_y\left(\frac{A'}p(N_{BC}-M_B I_C)-\frac{A M_B I_C'}m\right).
\]
Now $1+C_-$ has no positive powers, so $N_{BC}=(M_B(1+C_-))_+$ and~$N_{BC}-M_B I_C=(M_B C)_+$. The identity~$\Res_y A'R_+=\Res_y A_-' R$ holds for every Laurent series~$R$ bounded above in~$y$. Indeed~$A_+'R_+$ is polynomial and~$A_-'R_-$ has no~$y^{-1}$ term. Using this with $R=M_B C$, together with~$I_C'=-C_+'$ and $c=-m$, gives the ordered residue
\[
 \Res_y M_B\left(\frac{A_-'}p C-A\frac{C_+'}c\right).
\]
Exchanging~$(d,n)$ with~$(e,m)$ preserves~$q^{dn+em}$ and the range of~$j$. In the unrestricted sum we can therefore average the ordered residue with its exchange, giving~$\ell_1$ in~\eqref{eq:localform}. The individual residues need not agree. Restoring the common factor, the local term is
\begin{equation*}
 -\sum_{d,e,n,m>0}q^{dn+em}
       \sum_{j=1}^{\min(d,e)}\int_0^1\ell_1\,\dd u\,.
\end{equation*}

On~$d>e$ the upper limit is~$e$, corresponding to~$\langle3\rangle$. The range~$e>d$ gives another copy by exchange. The diagonal gives only one, so the factor~$-2$ in~\eqref{eq:Ploc} and the half diagonal in~\eqref{eq:bracket} give exactly this sum.

Each differentiated exponential divided by its momentum has polynomial coefficients in that momentum. At fixed labels a residue takes only finitely many terms by the negative zero-label inverses. Thus the result is polynomial by~\eqref{eq:inverse} and finite summation. Give~$j$ weight one. Then~$W_i$ has bound~$-1$, $\Theta$ has bound~$-2$, and each differentiated exponential divided by its momentum has bound~$-2$. The residue adds one and the sum over $j$ adds at most one.
\end{proof}

\subsection{The action on segments}
For the fixed list~$\bk$ with~$D$ even, combine~\eqref{eq:Ploc} and~\eqref{eq:endremainder} into the polynomial
\begin{equation}\label{eq:Pfull}
 P=[t_{[r]}](P_{\rm loc}+P_{\rm end}).
\end{equation}
The following identity reduces the arithmetic test to an integral between two fixed endpoints.

\begin{lemma}\label{lem:segmentaction}
The polynomial~$P$ has bound~$W-2$, has only terms of even total degree in~$d,e,n,m$, and is symmetric in~$n,m$ on~$d=e$. For the right action~$P^t=P\circ t$, $P^{st}=(P^s)^t$ of~\eqref{eq:subs}, we have
\begin{equation}\label{eq:telpath}
 P-P^t+P^{st}
 =[t_{[r]}]\left(-2\int_{\langle1\rangle}^{\langle3\rangle}(\ell_1-\ell_2)
                  +P_{\rm end}\right).
\end{equation}
\end{lemma}
\begin{proof}
Lemmas~\ref{lem:loc} and~\ref{lem:endcorrection} give the bound. On $d=e$, exchanging $(d,n)$ and $(e,m)$ simply swaps $n$ and $m$. Equations~\eqref{eq:localform} and~\eqref{eq:endremainder} are symmetric under this exchange.

Negate~$d,e,n,m$ simultaneously and replace~$\mathbf t$ by~$\mathbf t^*$. In the endpoint term, both~$w$ and~$w_{0,1-d}=w-\Delta_d$ change sign under~$y\mapsto1-y$ by~\eqref{eq:reflecttwo}. This affine substitution preserves each Laurent projection. Thus~$K_d,J_d$ and their counterparts at~$e$ are preserved, and the sign of differentiation cancels that of the residue in~\eqref{eq:endremainder}.

For the local term substitute~$x=q^j e^{w_{u,j}(y;\mathbf t^*)}$ in the field reflection of Section~\ref{sec:one}. Since~$q/x$ is near the reflected pole of index~$1-j$, uniqueness of the inverse gives
\begin{equation}\label{eq:inverse-reflection}
 w_{u,j}(y;\mathbf t^*)=-w_{1-u,1-j}(-y;\mathbf t).
\end{equation}
Under negation the sum from $1$ to $-e$ is minus the sum from $1-e$ to zero. Reindex by $j\mapsto1-j$ and replace $u$ by $1-u$ and $y$ by $1-y$. In~\eqref{eq:paths} the index~$j-x_i$ becomes~$1-(j-x_i)$ and the argument~$y+j-1$ becomes its negative. Thus each~$W_i$ changes sign by~\eqref{eq:inverse-reflection}, as does its momentum. The factor $\Theta$ is preserved since $T(-Y;\mathbf t^*)=T(Y;\mathbf t)$ for any argument~$Y$. Differentiation and division by a momentum contribute cancelling signs. Finally the residue sign cancels the reversal of the sum. The extracted labels have sign $(-1)^D=1$, as required.

By evenness, on either extracted polynomial we may replace~$t$ by~$-t$, negating all four outputs. This is useful because $-t$ gives positions $(0,-d,e-d)$ and momenta $(b,p,c)$. These are the old data after exchanging points $1,2$ and translating all positions by $-d$. For the transposition~$\pi=(1\,2)$ set~$\widetilde x_i=x_{\pi(i)}-d$, $\widetilde j=j-d$ and~$\widetilde y=y+d$. Then
\[
 \widetilde j-\widetilde x_i=j-x_{\pi(i)},\qquad \widetilde y+\widetilde j-1=y+j-1.
\]
Thus~\eqref{eq:paths} is unchanged up to the permutation. Translation in $y$ respects the projections and the residue. Under~$-t$ the first endpoint becomes the old second point, and~$\ell_1$ becomes~$\ell_2$. The substitution~$s$ exchanges points two and three, preserving~$\ell_1$ and changing the final point to point two. For~$P^{st}$ this new final point is then carried by~$-t$ to the old first point. The local contributions to~$P,P^t,P^{st}$ are the coefficients of~$t_{[r]}$ in the respective expressions
\[
 -2\int_{\langle1\rangle}^{\langle3\rangle} \ell_1,\qquad
 -2\int_{\langle2\rangle}^{\langle3\rangle} \ell_2,\qquad
 -2\int_{\langle2\rangle}^{\langle1\rangle} \ell_2.
\]
In the alternating sum, the last two integrals combine by additivity of signed segment integration. Since~$P_{\rm end}^s=P_{\rm end}$, its contributions under~$t$ and~$st$ cancel. This proves~\eqref{eq:telpath}.
\end{proof}

\subsection{An exact derivative}
To use Lemma~\ref{lem:segmentaction} we need a primitive of~$\ell_1-\ell_2$ that agrees at the ends of consecutive segments. The functions~$W_i$ have this property by~\eqref{eq:inverseflow}. Differentiating their exponentials in time introduces the common factor~$\Theta$ in~\eqref{eq:localform}. We include bilinear terms to account for the constant~$1$ in each factor~$1+B_-$ or~$1+C_-$, which represents a signed leg.

On each segment define~$G_{12}$ by
\begin{align}
 2G_{12}=\Res_y\bigg[&
 \frac{C_+}{c}\left(
 \frac{A_-'}p B-A_-\frac{B'}b+
 \frac{A'}p B_- -A\frac{B_-'}b\right)\notag\\
 &+\frac{A'B}{pb}-\frac{B_-' C}{bc}+\frac{A_-' C}{pc}\bigg].
 \label{eq:Gprimitive}
\end{align}
We call a term trilinear if it contains one factor from each of $A,B,C$, allowing projections and derivatives. The terms involving only two of them are bilinear. We compare these terms separately, keeping $\Theta$ fixed in this classification.

\begin{lemma}\label{lem:trilinear}
The trilinear parts of $\dot G_{12}$ and $\ell_1-\ell_2$ agree on each segment.
\end{lemma}
\begin{proof}
Treat~$b,c$ as indeterminates with~$p=-b-c$ and work over~$\Q(b,c)$, extending scalars in the Laurent coefficients. This allows the momentum denominators in~\eqref{eq:Gprimitive}. We will specialize only after cancellation. Each residue computation below is finite at a fixed label coefficient, as in Lemma~\ref{lem:loc}.

Let~$a_1,a_2,a_3,h$ be the integer exponents of~$y$ chosen from~$A,B,C,\Theta$, respectively. We have $h\ge0$ since $\Theta$ is polynomial. One $y$-derivative lowers the exponent by one, so the residue requires $a_1+a_2+a_3+h=0$. We list the coefficients multiplying the product of the four chosen Laurent coefficients. For~$k=1,2,3$ put
\[
 i_k=\mathbf1_{a_k<0},\qquad j_k=\mathbf1_{a_k+h\ge0},\qquad
 X=a_1/p,\quad Y=a_2/b,\quad Z=a_3/c.
\]
The coefficient in $2\ell_1$ is
\[
 i_2j_2\{Xi_1-Z(1-i_3)\}+i_3j_3\{Xi_1-Y(1-i_2)\}.
\]
The coefficient in~$2\ell_2$ is obtained by interchanging indices one and two and exchanging~$X,Y$.

Before differentiating in time, for $a_1+a_2+a_3=0$ the trilinear coefficient in $2G_{12}$ is $(X-Y)(1-i_3)(i_1+i_2)/c$. Differentiating in time shifts one exponent by $h$ and multiplies by the corresponding momentum, since $\dot A=p\Theta A$ and likewise for $B,C$. Thus the coefficient in $2\dot G_{12}$ is
\begin{align*}
 &(Y-Z)(1-i_3)(1-j_1+i_2)
 +(Z-X)(1-i_3)(i_1+1-j_2)\\
 &\hspace{28mm}+(X-Y)j_3(i_1+i_2).
\end{align*}
For example, differentiating $A$ replaces $i_1$ by $1-j_1$ and makes the first multiplier $(a_1+h-pY)/c=Y-Z$, using $p+b+c=0$. Subtract these three terms from the coefficient in~$2(\ell_1-\ell_2)$. Since~$h\ge0$, a nonnegative exponent remains nonnegative after the shift, so~$(1-i_k)(1-j_k)=0$. Collecting the coefficients of~$X,Y$ and~$Z$ then leaves
\[
 X i_2 j_2(i_1+i_3-1)-Y i_1 j_1(i_2+i_3-1)
 +(X-Y)i_3 j_3(1-i_1-i_2).
\]
If all three exponents are negative, all~$j_k$ equal one, and the sum is~$X-Y-(X-Y)=0$. Otherwise examine any term with~$i_kj_k=1$. Then~$a_k<0$ and the other two exponents sum to~$-a_k-h\le0$. At most one of them is negative. If exactly one is negative the parenthesis vanishes. If neither is negative both are zero, so the multiplier~$X$, $Y$ or~$X-Y$ vanishes. This proves equality of the trilinear parts.
\end{proof}

\begin{lemma}\label{lem:primitive}
On each segment $\dot G_{12}=\ell_1-\ell_2$, and $G_{12}(\langle3\rangle)=0$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:trilinear} it remains to check the bilinear terms and the boundary value. Keep the exponent notation $a_k,h$ and the abbreviations $i_k,X,Y,Z$ from its proof. The coefficients in $2G_{12}$ omitting $C,B,A$ in turn are
\[
 \frac{a_1}{pb},\qquad
 \frac{\min(a_1,0)}{pc},\qquad -\frac{\min(a_2,0)}{bc},
\]
with the two remaining exponents summing to zero. After differentiation the two surviving exponents and $h$ sum to zero. For instance, in the term omitting $B$, differentiating $A$ and then, separately, $C$ gives the sum
\[
 \frac{\min(a_1+h,0)}{c}+\frac{\min(a_1,0)}p
 =-Z(1-i_3)+Xi_1
\]
because $a_1+h=-a_3$. Applying the same rule to the three terms gives, respectively,
\[
 X-Y,\qquad Xi_1-Z(1-i_3),\qquad -Yi_2+Z(1-i_3).
\]
These are exactly the terms with one missing exponential in $2(\ell_1-\ell_2)$.

At $\langle3\rangle$, $W_3=w(y+e)$, so $C_+=1$. The trilinear coefficient for $a_3=0$, $a_1+a_2=0$ is $-a_1/(pb)$, cancelling the term omitting $C$. The other two bilinear residues vanish because $C$ has no positive powers, while $A_-'$ and $B_-'$ start at order $y^{-2}$. This proves both assertions.
\end{proof}

\subsection{Cancellation at the first point}
At the first endpoint we can express the primitive in terms of the factors~$K_d,J_d,K_e,J_e$ of Lemma~\ref{lem:endcorrection}. This identifies the terms that cancel.
The polynomial~$P$ in~\eqref{eq:Pfull} includes the endpoint term. Its cancellation with the mixed terms takes place in the polynomial identity, before applying~$\mathcal B$. The three-term combination itself need not vanish, as the index-six calculation in Appendix~\ref{sec:sixexample} shows.

\begin{lemma}\label{lem:kernelcancel}
For the polynomial~$P$ in~\eqref{eq:Pfull} we have
\begin{equation}\label{eq:finalkernel}
 \addtolength{\abovedisplayskip}{3.4pt}
 \addtolength{\belowdisplayskip}{3.4pt}
 P-P^t+P^{st}=-[t_{[r]}]\frac{1}{nm}\Res_y K_d'K_e\,.
\end{equation}
\end{lemma}
\begin{proof}
At~$\langle1\rangle$ the three inverses are~$w(y),w_{0,1-d}(y),w_{0,1-e}(y)$. In particular~$A_-=A-1$. We first show that~\eqref{eq:Gprimitive} reduces to
\begin{equation}\label{eq:Geval}
 2c G_{12}(\langle1\rangle)=
 \Res_y A\left((1+B+B_-)w'-\frac{B'+B_-'}b\right)(C_+-1).
\end{equation}
To see this put
\[
 F=\frac{A'}p(1+B+B_-)-\frac{A}{b}(B'+B_-').
\]
Substituting~$A_-=A-1$ into~$2cG_{12}$ produces~$C_+B'/b$. Its residue cancels that of~$-B_-'C/b$ because only~$B_-'C_+$ can contribute in either product. Also~$\Res_y A_-'C=\Res_y A'C_+$, so the last term in~\eqref{eq:Gprimitive} supplies the constant~$1$ in~$1+B+B_-$. Thus
\[
 2cG_{12}(\langle1\rangle)=\Res_y\left(C_+F+\frac{cA'B}{pb}\right).
\]
The terms~$A'B_-$ and~$AB_-'$ have zero residue since~$A$ has no positive powers. Integration by parts now gives
\[
 \Res_y F=\left(\frac1p+\frac1b\right)\Res_y A'B
          =-\frac{c}{pb}\Res_y A'B .
\]
This changes $C_+F$ to $(C_+-1)F$ in the preceding formula and removes the second term. Using $A'/p=Aw'$ proves~\eqref{eq:Geval}.

At this endpoint $K_d=e^{nw}B$ and $J_d=e^{nw}(1+B_-)$. Hence
\[
 \begin{aligned}
 K_d'+J_d'&=n e^{nw}\left((1+B+B_-)w'-\frac{B'+B_-'}b\right),\\
 K_e-J_e&=e^{mw}(C_+-1).
 \end{aligned}
\]
Since $A=e^{(n+m)w}$ and $c=-m$, we obtain
\begin{align*}
 2G_{12}(\langle1\rangle)
 &=-\frac1{nm}\Res_y(K_d'+J_d')(K_e-J_e)\\
 &=-\frac1{nm}\Res_y(K_d'K_e+J_d'K_e+J_e'K_d).
\end{align*}

Indeed~$J_d'$ starts at order~$y^{-2}$ and~$J_e$ has no positive powers, so~$\Res_y J_d'J_e=0$. For the mixed term we used~$-\Res_y K_d'J_e=\Res_y J_e'K_d$.

The primitive agrees at consecutive segment endpoints since it depends on~$j,u$ only through the three inverses. By Lemma~\ref{lem:primitive},
\[
 -2\int_{\langle1\rangle}^{\langle3\rangle}(\ell_1-\ell_2)
 =2G_{12}(\langle1\rangle)-2G_{12}(\langle3\rangle)
 =2G_{12}(\langle1\rangle).
\]
In~\eqref{eq:telpath} the two mixed terms now cancel against~$P_{\rm end}$ from~\eqref{eq:endremainder}, leaving~\eqref{eq:finalkernel}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:two}]
Lemma~\ref{lem:segmentaction} supplies the degree, parity and diagonal conditions of Lemma~\ref{lem:three}. We verify~\eqref{eq:Gtest} by rewriting the residue in Lemma~\ref{lem:kernelcancel} in terms of~$\Lambda=dn+em$ and~$\Xi=d^2 n+e^2 m$. Introduce the divided differences~$v_d,R_{d,e}$ and a scalar~$\beta$ by
\[
 v_d=\Delta_d/d,\qquad R_{d,e}=\frac{v_e-v_d}{d-e},\qquad
 \beta=d\Lambda-\Xi=me(d-e).
\]
Since $\Delta_d$ vanishes at $d=0$, each Laurent coefficient of $v_d$ is polynomial in $d$. Its difference at $e$ and $d$ is divisible by $d-e$, so $R_{d,e}$ also has polynomial coefficients, including on the diagonal. As $\beta R_{d,e}=me(v_e-v_d)$, the exponent in $K_d K_e$ is $\Lambda v_d+\beta R_{d,e}$. Each~$v_d'v_d^h$ for~$h\ge0$ is a derivative in~$y$, so~$\Res_y v_d'\exp(\Lambda v_d)=0$ without dividing by~$\Lambda$. With an interpolation parameter~$\theta\in[0,1]$ the right side of~\eqref{eq:finalkernel} becomes
\begin{equation}\label{eq:weakkernel}
 -[t_{[r]}]de(d-e)\Res_y v_d' R_{d,e}
       \int_0^1\exp\big(\Lambda v_d+\theta\beta R_{d,e}\big)\,\dd\theta .
\end{equation}
Indeed $K_d'=nd\,v_d'K_d$. Subtracting the zero residue replaces the exponential by
\[
 e^{\Lambda v_d}\big(e^{\beta R_{d,e}}-1\big)
 =\beta R_{d,e}\int_0^1 e^{\Lambda v_d+\theta\beta R_{d,e}}\,\dd\theta .
\]
The resulting prefactor $-d\beta/m$ equals $-de(d-e)$. At zero labels both divided differences have strictly negative powers of $y$. All nonnegative powers need labels, so the indicated residue is finite after label extraction. The result belongs to~$de(d-e)\E[d,e,\Lambda,\Xi]$. The identity is now polynomial and holds even at~$d=e$ or a zero momentum. With $v_d$ of bound $-2$ and $R_{d,e}$ of bound $-3$, the bound before extraction is $3-3-3+1=-2$. Here $\Lambda,\Xi$ have weights $2,3$, so the exponential has bound zero. Extracting the labels gives $W-2$.

Applying Lemma~\ref{lem:three} with coefficients in~$\E$ as explained at the end of Section~\ref{sec:criterion}, we get~$\mathcal B(P)\in\eqp{W}{0}$. By Lemmas~\ref{lem:markedpath} and~\ref{lem:pathtransport}, $S_{++}$ is the label coefficient of the sum of the local and endpoint terms. Lemmas~\ref{lem:loc} and~\ref{lem:endcorrection} therefore give
\[
 S_{++}=\mathcal B(P)-[t_{[r]}]\Res_y\mathcal K\widehat\Psi_1'.
\]
Lemma~\ref{lem:lift} bounds the remaining term. Lemma~\ref{lem:cuts} now gives~$B_{\bk}\in\eqp{W}{0}$. All contour calculations are identities of formal series, since for sufficiently small positive $q$ the initial Fourier sums and the final series of polynomially weighted terms converge normally on the fixed interior contours or as scalar series at $q=0$.
\end{proof}

\section{From centered operators to mixed integrals}\label{sec:transfer}
The estimates of Sections~\ref{sec:zero}--\ref{sec:primitive} concern centered operators. We now combine them and pass to the insertions of Theorem~\ref{th:ext}. For $H^{\mathrm{odd}}(S)=0$ we express each connected coefficient as a sum of single integrals over $S$ with universal series as coefficients. Section~\ref{sec:tuples} removes the cohomology hypothesis before we impose the half-canonical condition.

\subsection{The centered estimate}
Let $M$ be any line bundle on $S$. For a nonempty list $H_{j_i}(\alpha_i)$, $1\le i\le r$, as in~\eqref{eq:H}, let $J=\sum_i j_i$ and $w_H=J+2r$. We use the cumulant of Section~\ref{sec:graph} with the total Chern class of $T_n(M)$.

\begin{prop}\label{prop:centered}
For homogeneous surface labels $\alpha_i$ and nonnegative indices $j_i$,
\begin{equation}\label{eq:centerbound}
 \left\langle H_{j_1}(\alpha_1),\ldots,H_{j_r}(\alpha_r)\right\rangle_M^c
 \in\eqp{w_H}{J}.
\end{equation}
More precisely, the cumulant is a finite sum of terms
\[
 f(q)\int_S U\prod_i\alpha_i ,
 \qquad f\in\eqp{w_H}{J},
\]
where $U$ is a polynomial in $K,c_2(S),\mu$ and $f$ is independent of $S,M$ and the labels. For a term with $m$ marks, $U$ is divisible by $K^m$ and $m\equiv J\pmod2$. For $m=0$ the series $f$ has an expression of bound $w_H$ in the even Lambert algebra $\E$.
\end{prop}
\begin{proof}
Apply the reversal of Lemma~\ref{lem:parity} before evaluating the surface integral. In the unmarked case fix the graph, including its choice of vertex terms. The power of $a=1+\mu-K/2$ is the number of legs, independent of the modes. Section~\ref{sec:zero} gives the bound for the scalar sum. With one mark all contributions share~\eqref{eq:geo}, with the exponent of $a$ equal to $J+1$. Proposition~\ref{prop:one} bounds their sum. With two marks only the constant part of $a$ survives next to $K^2$, and Proposition~\ref{prop:two} applies. No higher mark count survives. For fixed indices the lengths in~\eqref{eq:table} are bounded, so only finitely many graph types occur. In all three cases the surface trace multiplies the labels, with no division by their product or by an intersection number.
\end{proof}

For example, take the rank $H_0(1)=n$. The two signed legs have opposite modes, so $S_{++}=0$ and $S(1)=\CT_x\Phi^2=-2Z(2)$. Hence~\eqref{eq:proj} gives $B_{(0)}=Z(2)/4$. The surface trace is $-\int_S$, so the two marks contribute $-K^2 Z(2)/4$. With $a=1+\mu-K/2$, the unsigned legs contribute $a^2 Z(2)$ under the integral. The loop contributes $c_2(S)Z(2)$ since its cycle class cancels the sign of the trace. In total,
\[
 F^{(0)}_{S,L;M}=\left(\int_S\big(a^2-\tfrac14 K^2+c_2(S)\big)\right)Z(2)
                 =e_M(S)Z(2).
\]
This agrees with logarithmic differentiation of the denominator in~\eqref{eq:twisted}. Appendix~\ref{sec:supp} computes the untwisted rank cumulants at every order of the refinement.

\subsection{The weight of an Ext insertion}
We now allow arbitrary $M$ and $P_a$ as in~\eqref{eq:extmoment}.
Put $s(u)=2\sinh(u/2)/u$, with $s(0)=1$. Hyperbolic addition gives
\begin{equation*}
 \frac{Q_z(x)}{1+x}=\frac{s(z(1+x))}{s(zx)s(z)}\,.
\end{equation*}
For $m\ge1$ put $b_{2m}=[u^{2m}]\log s(u)$. Write $R_n^M(z)$ for the logarithm of the ratio of the refined class to the total Chern class of $T_n(M)$. This logarithm is additive on virtual bundles. Applying the root identity to both terms of a presentation of~\eqref{eq:ext} gives
\begin{equation}\label{eq:ratio}
 R^M_n(z):=\log\frac{\T_z(T_n(M))}{c(T_n(M))}=
 \sum_{m\ge1}b_{2m}z^{2m}\sum_{j=1}^{2m-1}\binom{2m}{j}j!\,\ch_j(T_n(M))\,.
\end{equation}
The coefficient of $b_{2m}z^{2m}$ for one root is $(1+x)^{2m}-x^{2m}-1$, so both endpoint powers cancel. In particular the first insertion is~$\ch_1(T_n(M))/12$.

Give an occurrence of~$H_i(\alpha)$ the bound~$i+2$ regardless of~$\alpha$, and add these bounds on products. Put~$\gamma_i=\ch_{i+2}(\mathcal O_{\mathcal Z_n})$ for~$i\ge0$. There are no lower terms since the family has codimension two. Let $A=\td(S)^{-1}e^{-K/2}$ and $A_b=[A]_b$. With $p_*$ denoting integration along $S$, we obtain for each homogeneous label $\alpha$ from~\eqref{eq:H}
\begin{equation}\label{eq:unshift}
 p_*(\gamma_i\alpha)=\sum_{b=0}^i H_{i-b}(\alpha A_b)\,.
\end{equation}
Indeed $H_j(\alpha)=\sum_{a=0}^j p_*(\gamma_{j-a}\alpha[\td(S)e^{K/2}]_a)$, so the right side of~\eqref{eq:unshift} inverts this convolution. The degree-one part of~$A$ vanishes. Equivalently~$\td(S)e^{K/2}$ is the product of the even series~$1/s(x)$ over the roots of~$TS$.

\begin{lemma}\label{lem:tangent}
For any line bundle $P$ and $j\ge0$, the class $\ch_j(T_n(P))$ is a linear combination of single or paired $H$ insertions of total bound at most $2\lfloor j/2\rfloor+2$. The sum of the $H$ indices in each term is even. If $j$ is odd, the surface labels contain a factor $\beta_P/2$ in addition to any diagonal pairing.
\end{lemma}
\begin{proof}
The rank is $2n=2H_0(1)$. For positive indices apply Grothendieck--Riemann--Roch to~\eqref{eq:ext} with $P$ in place of $M$. Write $\Theta(P)=e^{c_1(P)}\td(S)$. Put $\Theta_b(P)=[\Theta(P)]_b$. Write $C=\ch(\mathcal U_n)=\sum_{i\ge0}\gamma_i$ and $C^\vee=\ch(\mathcal U_n^\vee)$. We obtain
\begin{equation}\label{eq:tangent}
 \ch(T_n(P))=p_*\big((C+C^\vee-CC^\vee)\Theta(P)\big),\qquad
 C^\vee=\sum_{i\ge0}(-1)^i \gamma_i\,.
\end{equation}
For $P=\mathcal O_S$ this is the tangent formula of~\cite[Proposition 2.2]{EGL}. The linear terms of index $j$ use even $i\le j$ with factor $2\Theta_{j-i}(P)$. The quadratic terms use ordered pairs with even $i+i'\le j-2$ and factor $-(-1)^{i'}\Theta_{j-2-i-i'}(P)$. Odd sums cancel on interchange.

In a homogeneous basis~$\{\eta_a\}$ of~$H^*(S)$ with dual basis~$\{\eta^a\}$ for~$\int_S$, one has
\begin{equation}\label{eq:diagonal}
 p_*(\gamma_i \gamma_{i'}\alpha)=\sum_a p_*(\gamma_i\alpha\eta_a)\,p_*(\gamma_{i'}\eta^a)\,.
\end{equation}
Equation~\eqref{eq:diagonal} follows by decomposing the diagonal class of $S\times S$ as $\sum_a\eta_a\otimes\eta^a$. The assumption on cohomology eliminates all signs from odd basis elements. Now apply~\eqref{eq:unshift}. Its inverse factor $A$ is independent of $P$, since $\Theta(P)$ is part of the surface label. The bounds are at most~$i+2$ and~$i+i'+4$ respectively, and the shifts~$b$ are even. For $j$ odd the even integers $i$ and $i+i'$ are at most $j-1$ and $j-3$ in the respective terms. Both bounds are then at most $j+1$. In this case only the odd component $\Theta_1(P)=c_1(P)-K/2=\beta_P/2$ can occur on a surface. In particular
\[
 \ch_1(T_n(P))=2p_*(\gamma_0\Theta_1(P))=H_0(\beta_P).
\]
\end{proof}

For $1\le j\le2m-1$ we have $2\lfloor j/2\rfloor+2\le 2m$. Thus each term in $R^M_{n,m}=[z^{2m}]R^M_n(z)$ has bound at most $2m$. All have even total $H$ index. These two facts give the weight and parity of the refinement.

\subsection{Connected products and the surface degree}\label{sec:products}
For the list $\mathcal J$ in~\eqref{eq:extmoment}, use commuting square-zero variables $t_i$ for the tautological factors and $u_a$ for the Ext factors. Put
\[
 Y_n(t,u)=\sum_i t_i\ch_{k_i}(L_i^{[n]})+\sum_a u_a\ch_{j_a}(T_n(P_a)).
\]
With $u_{[\ell]}=\prod_{a=1}^\ell u_a$ and empty products equal to one, we have
\begin{equation}\label{eq:log}
 \sum_{g\ge0}\mathsf C_{g,M}(\mathcal J)z^{2g}
 =[t_{[r]}u_{[\ell]}]\log\left\langle\exp\big(Y_n(t,u)+R^M_n(z)\big)\right\rangle_M .
\end{equation}
Indeed the normalization in~\eqref{eq:extmoment} subtracts $\log\langle\exp R^M_n(z)\rangle_M$, which contains no sources. Its indicated coefficient is zero since $r+\ell>0$. This argument does not require a product formula for the twisted denominator.

Write $\kappa_M$ for the joint cumulant\phantomsection\label{nt:kap} with respect to $\langle\cdot\rangle_M$, with $\kappa_0=\kappa_{\mathcal O_S}$. A list in the argument of $\kappa_M$ stands for its individual entries. Introduce an auxiliary variable $v$ multiplying $R^M_n(z)$ in~\eqref{eq:log}. The $h$th derivative at $v=0$ inserts $h$ labelled copies of $R^M_n(z)$ into the cumulant. Since $R^M_n(z)$ starts in degree two, only $h\le g$ survive at order $z^{2g}$. Taylor expansion at $v=0$ thus gives
\begin{equation}\label{eq:refcumulant}
 \mathsf C_{g,M}(\mathcal J)=
 \sum_{h=0}^g\frac1{h!}
 \sum_{\substack{m_1+\cdots+m_h=g\\m_i\ge1}}
 \kappa_M(\mathcal J,R^M_{n,m_1},\ldots,R^M_{n,m_h}) .
\end{equation}
For $h=0$ the inner sum contributes only at $g=0$, when it is $\kappa_M(\mathcal J)$.

Expand each tautological insertion by~\eqref{eq:L} and each Ext insertion by Lemma~\ref{lem:tangent}, including those supplied by~\eqref{eq:ratio}. Call each occurrence of $H_j(\alpha)$ a slot. The slots coming from one insertion form a group of size one or two. Hold the basis indices in~\eqref{eq:diagonal} fixed for the moment.

\begin{lemma}\label{lem:groups}
The cumulant of the group products is the sum over partitions of the slots into blocks whose graph is connected. Its vertices are the blocks, and each two-slot group gives an edge joining the blocks of its slots. The contribution of a partition is the product of the centered cumulants on its blocks.
\end{lemma}
\begin{proof}
The moment of the group products is the moment of all the slots. Expand the latter by~\eqref{eq:connected} into a sum of products of block cumulants. In each partition, both slots of every two-slot group lie in the same graph component. Thus the components partition the groups. Conversely, for a partition of the groups, choosing a connected slot partition on each part gives exactly one slot partition with those components. We have recovered the moment as a sum over partitions of the groups of products of connected sums. Inverting this relation by the labelled logarithm proves the claim. A loop never joins different components, and repeated insertions remain distinguished by their labels.
\end{proof}

Choose shifts $0\le a_i\le k_i$ in~\eqref{eq:L}, so the tautological slots are $H_{k_i-a_i}(\delta_i^{a_i}/a_i!)$. Put $A_*=\sum_i a_i$ and $w=W_{\mathcal J}+2g$. Count marks after expanding the block cumulants by Proposition~\ref{prop:centered}. The number $m$ below is the sum of the mark counts over the blocks. It does not include the edges of Lemma~\ref{lem:groups}.

\begin{lemma}\label{lem:surface}
For each summand in~\eqref{eq:refcumulant}, the contribution of fixed shifts is a finite sum of terms
\begin{equation}\label{eq:singleint}
 f(q)\int_S K^m\bigg(\prod_i\delta_i^{a_i}\bigg)U,\qquad
 f\in\eqp{w-A_*}{D-A_*},\qquad m\equiv D-A_*\pmod 2 .
\end{equation}
Here $f$ is independent of the surface and bundles, and $U$ is a universal polynomial in the Chern classes of the surface and the line bundles. Each occurrence of an odd Ext index with twist $P$, including one from the refinement, supplies a factor $\beta_P/2$ in $U$. If $m=0$ the series $f$ has an expression in $\E$ of bound $w-A_*$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:groups} the graph of blocks is connected. Apply Proposition~\ref{prop:centered} to its blocks before summing any basis indices. The scalar series do not depend on the labels. We may therefore perform every pairing in~\eqref{eq:diagonal} inside the product of surface integrals.

Choose a spanning tree of the graph. For $v_1,v_2\in H^*(S)$ an edge in the tree merges two integrals by the ordinary Poincar\'e pairing,
\[
 \sum_a\left(\int_S v_1\eta_a\right)\left(\int_S v_2\eta^a\right)=\int_S v_1v_2 .
\]
The signs from the traces in Section~\ref{sec:graph} are already included in the block coefficients. Once the tree has been contracted, every remaining edge inserts $\sum_a\eta_a\eta^a=c_2(S)$ by diagonal self-intersection. We obtain one integral. The shifts, marks and factors $\Theta_1(P)$ of Lemma~\ref{lem:tangent} supply the asserted divisors.

The tautological slots contribute bound $D+2r-A_*$. The specified Ext slots contribute at most $\sum_a(2\lfloor j_a/2\rfloor+2)$, and the extra slots at most $\sum_b 2m_b=2g$. The sum of all slot indices is congruent to $D-A_*$ because each Ext group has even index sum, even when its slots belong to different blocks. The mark congruence follows by adding the block congruences. Equation~\eqref{eq:prod} gives the bound and parity in~\eqref{eq:singleint}. When there are no marks the final assertion follows by multiplying the expressions in $\E$.
\end{proof}

\subsection{Universality for tuples of line bundles}\label{sec:tuples}
With $J=[1+r+\ell]$, use the tuple $\mathbf B=(B_i)_{i\in J}$ consisting of $M,L_1,\ldots,L_r,P_1,\ldots,P_\ell$, with independent entries even when the intended line bundles coincide. Put $\xi_i=c_1(B_i)$ and
\begin{equation}\label{eq:numbers}
 \mathbf v(S;\mathbf B)=
 \left(\left(\int_S\xi_i\xi_j\right)_{i,j\in J,\,i\le j},
       \left(\int_S K\xi_i\right)_{i\in J},\int_S K^2,e(S)\right).
\end{equation}
By Lemma~\ref{lem:surface} the graph formula on surfaces with even cohomology is linear in these numbers. We now establish linearity for the geometric series on an arbitrary smooth complex projective surface, allowing disjoint unions throughout.

\begin{lemma}\label{lem:poly}
For fixed insertion indices and $g$, each $q$-coefficient of $\mathsf C_{g,M}(\mathcal J)$ is a universal rational polynomial in~\eqref{eq:numbers}.
\end{lemma}
\begin{proof}
For ordinary tangent and tautological classes the polynomial dependence of the unnormalized coefficients follows from~\cite[Theorem 4.1]{EGL}. At fixed $n$ and $z$-order only a polynomial in Chern classes is required. The same is true for the virtual classes in~\eqref{eq:extmoment}, since inverse Chern classes truncate in each codimension. We give the extension of the induction to all entries of the tuple.

For any entry $B$ of the tuple, write $\xi=c_1(B)$. Grothendieck--Riemann--Roch gives
\begin{align*}
 \ch(T_n(B))&=p_*\big((C+C^\vee-C^\vee C)e^\xi\td(S)\big),\\
 \ch(B^{[n]})&=p_*\big(Ce^\xi\td(S)\big).
\end{align*}
Express the Chern classes by Newton's identities. For a product of $b$ such pushforwards, give each factor its own copy of $S$. The projection formula and base change replace the integral by one on $X_n\times S^b$. Since $C=1-\ch(\mathfrak I_n)$, the resulting factors come from the universal ideal on the marked copies of $X_n\times S$ and from $TS$ and the entries of $\mathbf B$ on the surface factors.

The induction in~\cite[Proposition 3.1 and proof of Theorem 4.1]{EGL} lowers $n$ by one and adds one surface factor. The classes of the $B_i$ on the old factors pull back identically along the two maps of the incidence correspondence, so they pass through the induction by the projection formula. Iteration leaves the surface classes and pairwise diagonal sheaves on $S^{n+b}$. For the diagonal embedding $\Delta:S\to S^2$ use $\ch(\mathcal O_\Delta)=\Delta_*(\td(S)^{-1})$. Regard each diagonal as an edge between the two factors. The diagonals in a spanning forest meet transversely, identifying all copies of $S$ in each component. Every further edge restricts on this locus to the pullback of the diagonal class along $\Delta$, which is $c_2(S)$ since the normal bundle is $TS$. The Todd factors pull back to the corresponding copies of $S$ as well. We are left with a product of integrals over $S$. The only codimension-two monomials are those in~\eqref{eq:numbers}, up to $c_1(S)=-K$. This proves polynomial dependence without any restriction on odd cohomology.

This argument includes the denominators. Their $q$-constant is one, so formal division preserves polynomial dependence at each $q$-order. The logarithm in the square-zero sources is a finite polynomial, which proves the claim.
\end{proof}

\begin{lemma}\label{lem:tuple}
For fixed insertion indices and $g$, each $q$-coefficient of $\mathsf C_{g,M}(\mathcal J)$ is a universal rational linear form in~\eqref{eq:numbers}. Its values on surfaces with even cohomology determine it.
\end{lemma}
\begin{proof}
On $S'\sqcup S''$ sum over $n'+n''=n$ as in~\cite[proof of Theorem 4.2]{EGL}. Each corresponding component of the Hilbert scheme is a product. The tautological and tangent bundles split as direct sums of pullbacks, as does~\eqref{eq:ext} since the two universal families have disjoint supports. The exponential of the Chern character sources and the multiplicative class thus factor, as does the denominator. Taking the logarithm proves additivity of the connected coefficient.

To apply additivity to the polynomial of Lemma~\ref{lem:poly}, we exhibit a basis of the rational coordinate space in~\eqref{eq:numbers}. Take $S=\PP^2$ and $B_i=\mathcal O(d_i)$ for $i\in J$. The rows~\eqref{eq:numbers} are
\[
 \left((d_i d_j)_{i\le j},\,(-3d_i)_i,\,9,\,3\right).
\]
Use the degree vectors $0$, $e_i$, $2e_i$ for each $i\in J$ and $e_i+e_j$ for $i<j$ in $J$, with $e_i$ the standard basis vectors. Add the row $(0,0,8,4)$ of $\PP^1\times\PP^1$ with all bundles trivial, with zeros denoting the first two blocks. These rows form a basis. Differences at $0,e_i,2e_i$ recover the linear and square terms, and those at $e_i+e_j$ recover the mixed terms. The last two coordinates are separated by $9\cdot4-3\cdot8\ne0$. 

By additivity on disjoint unions, the polynomial agrees with the linear form determined by this basis on all nonnegative integral combinations of its rows. In basis coordinates the difference is a polynomial vanishing on every tuple of positive integers. Fixing all but one coordinate and using the univariate root bound successively in each variable shows that the difference is identically zero. The identity therefore holds on all surfaces, and the test surfaces have even cohomology.
\end{proof}

\subsection{The weight and parity bounds}\label{sec:provebounds}
\begin{proof}[Proof of Theorem~\ref{th:ext}]
The sum of~\eqref{eq:singleint} with the coefficients in~\eqref{eq:refcumulant} defines a linear form in~\eqref{eq:numbers} with coefficients in $\Q[[q]]$. At each $q$-order it agrees with the geometric coefficient on the test basis of Lemma~\ref{lem:tuple}, hence on every surface. This transfers the entire expression, including its decomposition by marks and shifts. We need no separate geometric interpretation of an individual graph in odd cohomology.

For arbitrary $L_i$ each term has bound $W_{\mathcal J}+2g-A_*$ and thus satisfies the unrestricted bound. We can now impose $2\lambda_i=K$ for all $i$, killing all terms with $A_*>0$ without requiring half-canonical test bundles.

For each block $B$ of a set partition $\pi$ of the specified insertions write $\mathcal J|_B$ for the sublist on $B$ and $g_B$ for the order assigned to it. Exponentiating the connected series gives
\[
 \mathsf M_{g,M}(\mathcal J)=\sum_\pi
 \sum_{\substack{g_B\ge0\ (B\in\pi)\\\sum_Bg_B=g}}
 \prod_{B\in\pi} \mathsf C_{g_B,M}(\mathcal J|_B).
\]
The bounds add to $W_{\mathcal J}+2g$, and the parities add to $D$ modulo two in the half-canonical case. Equation~\eqref{eq:prod} gives both assertions for the moment.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{th:main}, \ref{th:refined} and~\ref{th:mixed}]
At $z=0$ the denominator in~\eqref{eq:extmoment} reduces to the product in~\eqref{eq:twisted}. Taking $\ell=0$ and all $L_i=L$ proves Theorem~\ref{th:main} for arbitrary $M$. With $M=P_a=\mathcal O_S$ we obtain Theorem~\ref{th:mixed} at every order by~\eqref{eq:ext}. Taking $\ell=0$ and $L_i=L$ in Theorem~\ref{th:mixed} gives Theorem~\ref{th:refined}, since $D\equiv W\pmod 2$.
\end{proof}

\paragraph{The free energy.}
In~\eqref{eq:free}, let $m_{i,k}$ and $h_j$ be the exponents of $x_{i,k}$ and $y_j$ in a nonconstant monomial. Its coefficient is
\[
 \frac{C_0(\mathcal I)}
 {\prod_{i,k}m_{i,k}!\prod_j h_j!}
\]
for the nonempty list with these multiplicities. Replacing a variable of multiplicity $m$ by a sum of $m$ labelled square-zero variables multiplies its coefficient by $m!$, since all permutations contribute the same product. This agrees with the normalization in~\cite[(5), (7)--(10)]{WZ}. The constant term is zero. Theorem~\ref{th:mixed} thus gives the bound $W_{\mathcal I}$ for every nonconstant coefficient of the free energy.

\section{Quasimodularity and odd Ext indices}\label{sec:quasi}
The weight bound in Theorem~\ref{th:ext} holds for every choice of twists. To study quasimodularity we return to the individual terms in~\eqref{eq:singleint}. The scalar series of an unmarked term lie in the even Lambert algebra $\E$. For every even $b\ge2$,
\begin{equation}\label{eq:evenqm}
 \mathsf L_b=\frac{\mathsf B_b}{2b}(1-\mathsf E_b)\in\QM_{\le b}.
\end{equation}
The identity follows from the Fourier expansion in Section~\ref{sec:main}. For $b\ge4$ use the description of level-one modular forms as polynomials in $\mathsf E_4,\mathsf E_6$, homogeneous for their weights, as in~\cite[(69)--(70), Remark 3.2]{HM}. Thus every expression of bound $w$ in $\E$ lies in $\QM_{\le w}$. It remains to determine which marked terms survive the surface integral.

\subsection{A criterion for quasimodularity}\label{sec:qm}
The two lowest positive tautological indices detect all the intersection numbers in Theorem~\ref{th:qin}\textup{(ii)}. To prove this we need to exclude $Z(3)$ from the full ring $\QM$. We treat its derivative at the same time for use in Section~\ref{sec:obstruction}.

\begin{lemma}\label{lem:mellin}
Neither $Z(3)$ nor $\D Z(3)$ belongs to $\QM$.
\end{lemma}
\begin{proof}
For $\tau$ in the upper half-plane write $\mathsf E_b(\tau)$ for the value at $q=e^{2\pi\mathrm i\tau}$. Take $q=e^{-t}$ for $t>0$. If $f\in\QM$ has zero constant term, then $f(e^{-t})=O(e^{-t})$ as $t\to\infty$. As $t$ tends to zero there are a polynomial $P$ and a constant $c>0$ such that
\[
 f(e^{-t})=P(t^{-1})+O(e^{-c/t})\qquad(t\downarrow0).
\]
Indeed, at $\tau=\mathrm i t/(2\pi)$ the substitution $\tau\mapsto-1/\tau$ replaces $q$ by $e^{-4\pi^2/t}$. The transformations of the generators are
\[
 \mathsf E_b(-1/\tau)=\tau^b\mathsf E_b(\tau)\quad(b=4,6),\qquad
 \mathsf E_2(-1/\tau)=\tau^2\mathsf E_2(\tau)+\frac{6\tau}{\pi\mathrm i}
\]
in the usual $\tau$ notation~\cite[pp.~734--736]{Za}. Solving for the values at $\tau$ gives the asserted expansion, since powers of $t^{-1}$ in the error can be absorbed by decreasing $c$. For a complex variable $s$ of sufficiently large real part, split the Mellin integral $\int_0^\infty f(e^{-t})t^{s-1}\,\dd t$ at $1$ and subtract $P(t^{-1})$ on $(0,1)$. The remainder is entire in $s$, while a term $t^{-j}$ of the polynomial gives $1/(s-j)$ with $j\ge0$. Hence the Mellin transform has no pole at a negative integer.

On the other hand $Z(3)=\sum_{m,d\ge1}d^2q^{md}$. Let $\Gamma$ be the Euler gamma function and $\zeta$ the Riemann zeta function. For $a=0,1$, absolute convergence for $\operatorname{Re}s>3+a$ gives
\begin{equation}\label{eq:mellin}
 \int_0^\infty (\D^a Z(3))(e^{-t})\,t^{s-1}\,\dd t
 =\Gamma(s)\sum_{m,d\ge1}\frac{d^2}{(md)^{s-a}}
 =\Gamma(s)\zeta(s-a)\zeta(s-a-2).
\end{equation}
At $s=-j$ the residue of $\Gamma(s)$ is $(-1)^j/j!$ for $j\ge0$. Using $\zeta(1-b)=-\mathsf B_b/b$ for even $b\ge2$, we obtain the following two poles. For $a=0$ the residue at $s=-1$ is $-\zeta(-1)\zeta(-3)=1/1440$. For $a=1$ the residue at $s=-2$ is $\zeta(-3)\zeta(-5)/2=-1/60480$. Both contradict the pole restriction. Equality of formal series would give equality on $0<q<1$ and hence the same meromorphic continuation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:qin}]
For \textup{(i)}$\Rightarrow$\textup{(ii)}, let $L$ be any member of the family and $\lambda=c_1(L)$. With $R_1,R_2$ denoting the respective remainders after isolating $Z(3)$, we have by~\cite[(1.4) and Theorem 1.3]{AQ}
\begin{equation}\label{eq:low}
 \begin{aligned}
 F^{(1)}_{S,L,0}&=-\tfrac12 K^2 Z(3)+R_1,\\
 F^{(2)}_{S,L,0}&=\big(\tfrac12 K\cdot\lambda-\tfrac14 K^2\big)Z(3)+R_2,
 \end{aligned}
 \qquad R_1,R_2\in\QM_{\le4}.
\end{equation}
Indeed the remainders are linear combinations of $Z(2)$, $Z(2)^2$ and $Z(4)$, where $Z(2)=\mathsf L_2$ and $6Z(4)=\mathsf L_4-\mathsf L_2$. By Lemma~\ref{lem:mellin} the first line forces $K^2=0$, since the family is nonempty. The second then forces $K\cdot\lambda_i=0$ for every $i$.

For \textup{(ii)}$\Rightarrow$\textup{(iii)}, use~\eqref{eq:singleint} as transferred in Section~\ref{sec:provebounds}. Each mark contributes a factor $K$. So does each odd tangent index, since $\Theta_1(\mathcal O_S)=-K/2$ in~\eqref{eq:tangent}. After the diagonal contractions a connected term contains just one surface integral. Any term containing $K$ is therefore proportional to $K^2$ or to $K\cdot\lambda_i$ for a member of the fixed family. All these terms vanish by \textup{(ii)}.

All surviving terms are unmarked. Lemma~\ref{lem:surface} and~\eqref{eq:evenqm} give the bound $W_{\mathcal I}+2g$ for the connected coefficient. If any specified tangent index is odd, every term vanishes. In the partition expansion of the moment the bounds add, and any specified odd tangent insertion belongs to a block with zero contribution. Finally, \textup{(iii)} implies \textup{(i)} by taking $g=0$ and one tautological insertion.
\end{proof}

Keeping the quasimodular part of the divisor formula gives a shorter test.
\begin{cor}\label{cor:finite}
In Theorem~\ref{th:qin} put~$f_i=F^{(1)}_{S,L_i,0}$. The conditions of the theorem are equivalent to
\begin{equation*}
 [q]f_i=0\quad(1\le i\le N),\qquad [q^2]f_1=0\,.
\end{equation*}
The coefficients of~$q$ alone do not suffice uniformly for this list of series.
\end{cor}
\begin{proof}
Specialize the divisor formula~\eqref{eq:divisor}, proved independently in Section~\ref{sec:div}, to~$\mu=0$. Since~$Z(2)=q+3q^2+O(q^3)$ and~$Z(3)=q+5q^2+O(q^3)$, we obtain
\begin{equation*}
 [q]f_i=-K\cdot\lambda_i,\qquad [q^2]f_i-3[q]f_i=-K^2\,.
\end{equation*}
Their vanishing is precisely condition~\textup{(ii)} of Theorem~\ref{th:qin}. With a single trivial line bundle, a projective K3 surface and~$\PP^2$ both give~$[q]f_1=0$, whereas~$K^2$ equals zero and nine, respectively.
\end{proof}

\paragraph{A functional for the twisted tests.}
For later use we also record the four-coefficient test on~$F^{(1)}_{S,L_1,0}$ and all~$F^{(2)}_{S,L_i,0}$.\phantomsection\label{nt:dtest}
For~$f=\sum_{n\ge0}a_nq^n$ put~$\mathfrak d(f)=2a_1+a_2-3a_3+a_4$.
The space $\QM_{\le4}$ is spanned by $1,\mathsf L_2,\mathsf L_4,\mathsf L_2^2$. The divisor sums give
\[
\begin{array}{c|rrrr|r}
 f &[q]f &[q^2]f &[q^3]f &[q^4]f &\mathfrak d(f)\\ \hline
 \mathsf L_2 &1&3&4&7&0\\
 \mathsf L_4 &1&9&28&73&0\\
 \mathsf L_2^2 &0&1&6&17&0\\
 Z(3)&1&5&10&21&-2
\end{array}
\]
so~\eqref{eq:low} gives the exact identities
\[
 \mathfrak d(F^{(1)}_{S,L_1,0})=K^2,\qquad
 \mathfrak d(F^{(2)}_{S,L_i,0})=\tfrac12K^2-K\cdot\lambda_i.
\]
Their simultaneous vanishing is precisely condition \textup{(ii)}. The test works because~\eqref{eq:low} identifies the entire remainder in each series.

\paragraph{An alternative argument for positive indices.}
For positive indices one can also deduce \textup{(ii)}$\Rightarrow$\textup{(iii)} from~\cite[Theorems 1.2 and 1.6]{WZ}. At $g=0$ condition \textup{(ii)} leaves only the $e(S)$ and $\lambda_i\cdot\lambda_j$ terms in the free energy of~\cite[(22)]{WZ}. These terms contain no odd tangent sources. Denote the universal source series multiplying $e(S)$ and $\lambda_i\cdot\lambda_j$ in~\cite[(22)]{WZ} by $\mathcal H_e$ and $\mathcal H_{ij}$, respectively, taking $1\le i\le j\le N$. To separate them take a projective K3 surface $Y$ with ample line bundle $A$. For an integer vector $d=(d_1,\ldots,d_N)$ set $L_i=A^{\otimes d_i}$. Since $e(Y)=24$, the resulting free energy is
\[
 24\mathcal H_e+\left(\int_Y c_1(A)^2\right)\sum_{i\le j}d_i d_j \mathcal H_{ij}.
\]
Evaluate at $d=0$, each standard basis vector $e_i$ and each $e_i+e_j$ with $i<j$. Taking differences recovers all the displayed series since $\int_Y c_1(A)^2>0$. For even tangent indices the moment bounds of~\cite[Theorem 1.6]{WZ} pass to connected coefficients by the partition formula. The same bounds therefore hold for these universal coefficients and hence on every surface satisfying \textup{(ii)}. For the refinement use~\eqref{eq:refcumulant}. Each extra insertion from~\eqref{eq:ratio} has positive index $j\le2m-1$ at order $z^{2m}$, hence contributes at most $2\lfloor j/2\rfloor+2\le 2m$ to the bound. These increments sum to at most $2g$. The proof above covers ranks as well.

\subsection{Counting odd Ext indices}\label{sec:odd}
The intersection conditions of Theorem~\ref{th:qin} eliminate every marked term. We now drop these conditions and require an odd Ext index. Its divisor factor leaves room for at most one mark in~\eqref{eq:singleint}. To identify the possible contribution in the space $\mathcal V_w$ of Theorem~\ref{th:odd}, we refine the one-mark bound.

\begin{lemma}\label{lem:oddscalar}
Consider a term with exactly one mark in the decomposition~\eqref{eq:singleint} constructed in Lemma~\ref{lem:surface}. Its scalar coefficient $f$ belongs to $\mathcal V_{w-A_*}$.
\end{lemma}
\begin{proof}
Let $B$ be the unique block with one mark. Its index sum is odd by Lemma~\ref{lem:parity}. Write $W_B$ for the sum of its slot bounds. For $b\ge2$ let $c_j$ be the coefficient of $d^j$ in the residue of $U_d^b$ after extracting the block labels, as in the proof of Proposition~\ref{prop:one}. Put $a_{b,j}=-c_j/(2b!)$, including the factor from~\eqref{eq:res}. By~\eqref{eq:Lambert} each term of the resulting finite sum has the form
\[
 a_{b,j}\sum_{n,d>0} n^{b-2}d^j q^{nd}
  =a_{b,j}(j-b+2)!\,\D^{b-2}g_{(j-b+3)}.
\]
Here $j\ge b$, $a_{b,j}\in\E$ has bound $W_B-b+1-j$, and $j-b$ is even by reflection. The basis change in Section~\ref{sec:arith} expresses $g_{(j-b+3)}$ as a rational linear combination of $Z(s)$ for odd $3\le s\le j-b+3$. Thus $s+2(b-2)\le b+j-1$. The remaining blocks are unmarked and their bounds sum to at most $w-A_*-W_B$. By~\eqref{eq:evenqm}, the coefficient multiplying $\D^{b-2}Z(s)$ has quasimodular bound at most
\[
 (W_B-b+1-j)+(w-A_*-W_B)
 \le w-A_*-s-2(b-2).
\]
This is the required allowance in $\mathcal V_{w-A_*}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:odd}]
Recall that $o$ counts the specified odd Ext indices and $w=W_{\mathcal J}+2g$. Let $o'$ count the odd indices supplied by the extra insertions $R^M_{n,m_b}$ in~\eqref{eq:refcumulant}. In~\eqref{eq:singleint}, each of these $o+o'$ indices, each mark and each unit of shift contributes one divisor. Since the integral is over a surface, a nonzero contribution requires
\begin{equation}\label{eq:count}
 o+o'+m+A_*\le2,\qquad m+A_*\equiv D\pmod2 .
\end{equation}
The congruence is the second assertion of~\eqref{eq:singleint}.

For $o\ge3$ the inequality is impossible. For $o=2$ it forces $o'=m=A_*=0$, so $D$ must be even. The two divisors already account for the full degree. They give the factor $\beta_P\cdot\beta_{P'}$ up to a rational scalar. All blocks are unmarked, hence contribute series in the even Lambert algebra $\E$ with combined bound at most $w$. Equation~\eqref{eq:evenqm} puts them in $\QM_{\le w}$.

For $o=1$ and $D$ even we again have $m=A_*=0$. One more divisor is needed besides $\beta_P$. An odd index from the refinement supplies $\beta_M/2$. If there is no such index, the only possible divisor comes from an unsigned leg, whose factor is $1+\beta_M/2$ by~\eqref{eq:leg}. Indeed the shifts in~\eqref{eq:unshift} are even, and an even Ext index uses only $\Theta_0$ or $\Theta_2$ in~\eqref{eq:tangent}. Thus the surface factor is proportional to $\beta_P\cdot\beta_M$. The same unmarked bound proves \textup{(ii)}.

Suppose finally that $o=1$ and $D$ is odd. Then $o'=0$ and $m+A_*=1$. If $A_*=1$, a single index $k_i>0$ drops by one. This gives the divisor $\delta_i$ and reduces the bound to $w-1$. There are no marks, giving the first sum in~\eqref{eq:oddcase}. If $m=1$, the surface factor is proportional to $\beta_P\cdot K$. Exactly one block has a mark, and its index sum is odd.

Lemma~\ref{lem:oddscalar} now puts the product of the scalar series in $\mathcal V_w$. In each case the two divisor factors exhaust the surface degree. The scalar series are thus independent of the bundles and surface.
\end{proof}

\paragraph{Fixed orders and disconnected moments.}
At the first positive order~\eqref{eq:ratio} and~\eqref{eq:log} give
\[
 \mathsf C_{1,M}(\mathcal J)=
 \tfrac1{12}\mathsf C_{0,M}\big(\mathcal J,\ch_1(T_n(M))\big),
\]
where the last argument appends one insertion. Appending this odd index brings the count to $o+1$. For $o\ge1$, parts \textup{(i)} and \textup{(ii)} of Theorem~\ref{th:odd} therefore give quasimodularity, and vanishing if $D$ is odd. Thus a criterion uniform in $g$ need not be necessary at a single order.

Also, vanishing for $o\ge3$ concerns connected series. For example take $M=\mathcal O_S$, $g=0$ and three copies of $\ch_1(T_n)$. The connected three-point series is zero, but the moment has $q^2$-coefficient $3(K^2)^2$. Indeed each one- or two-point series has $q$-coefficient $K^2$ on $X_1=S$, and precisely the three partitions into a pair and a singleton contribute.

\section{Divisor formulas and the odd-index criterion}\label{sec:end}
Theorem~\ref{th:odd}\textup{(iii)} leaves open whether the term proportional to $K\cdot\beta_P$ can actually obstruct quasimodularity. One tautological divisor paired with one Ext divisor detects this term. We first compute the one-point series and then the connected pair, giving an independent derivation from known two-point formulas in the ordinary tangent case.

\subsection{One divisor insertion}\label{sec:div}

\begin{lemma}\label{lem:smallH}
Assume $H^{\mathrm{odd}}(S)=0$. For a homogeneous label $\alpha$ and $a=1+\mu-K/2$,
\begin{align*}
 \langle H_0(\alpha)\rangle_M
 &=Z(2)\int_S\alpha\big((1+\mu-K)(1+\mu)+c_2(S)\big),\\
 \langle H_1(\alpha)\rangle_M
 &=\tfrac12 Z(3)\int_S K a^2\alpha .
\end{align*}
\end{lemma}
\begin{proof}
Only the length-two row for $k=0$ in~\eqref{eq:table} contributes to $H_0$. The two orders of the modes $n,-n$, $n>0$, cancel the factorial. For two legs use $\rho(n)\rho(-n)=-q^n/(1-q^n)^2$ and the surface trace $-\int_S$. For a loop the cycle class is $-c_2(S)$ and the sum of the edge weights is $\sum_{n>0}nq^n/(1-q^n)=Z(2)$, by interchanging the two summation indices. This proves the first formula, including the rank case $\alpha=1$.

For $H_1$ only one mark is possible by Lemma~\ref{lem:parity}. In~\eqref{eq:diff} take $T(y)=t_1y$. The part of $U_d$ independent of $t_1$ starts with $-d/y^2$, and the coefficient of $t_1$ has polynomial part $dy-d(d+1)/2$ and no $y^{-1}$ term. The latter assertion follows because translation preserves the residue of $w$. Hence the only way to obtain $t_1y^{-1}$ in $\exp(nU_d)$ is to multiply the leading $-nd/y^2$ by $nt_1dy$. The coefficient is $-n^2d^2$. Equation~\eqref{eq:res} gives $S_{(1)}=Z(3)/2$, and~\eqref{eq:geo} supplies the factor $\int_S K a^2\alpha$.
\end{proof}

Take $\bk=(1)$ in~\eqref{eq:L}. The two terms are $H_1(1)$ and $H_0(\lambda-K/2)$. Applying Lemma~\ref{lem:smallH} and then Lemma~\ref{lem:tuple} to the resulting one-point series gives, on every surface,
\begin{equation}\label{eq:divisor}
 F^{(1)}_{S,L;M}=
 \left(\int_S(\lambda-K/2)(2\mu-K)\right)Z(2)
 +\frac12\left(\int_S K(2\mu-K)\right)Z(3).
\end{equation}
The coefficient of $q$ is $\int_S\lambda(2\mu-K)$, as it must be since $X_1=S$ and $T_1(M)=TS\otimes M$ by~\eqref{eq:ext} on the diagonal. At $\lambda=0$ this agrees with~\cite[Corollary 3, (8)]{CO} and~\cite[\S2.6]{O} at mass one. At $2\lambda=K$ only the odd letter remains for every $M$.

As a check on the refined normalization, put $B_P=\ch_1(T_n(P))$ and write $(B_P)$ for the one-element list. At $n=1$ the degree-one part of $\T_z(TS\otimes M)$ is $h(z)\beta_M$. Hence
\[
 [q]\sum_{g\ge0}\mathsf M_{g,M}((B_P))z^{2g}
 =h(z)(\beta_P\cdot\beta_M).
\]
For instance on a K3 surface with $P=M$ ample the constant term in $z$ here is $4\int_S\mu^2>0$. The vanishing in Theorem~\ref{th:qin} uses the ordinary tangent bundle.

\subsection{Mixed divisors and the first refinement}\label{sec:obstruction}
We first compute the ordinary tangent case directly from known two-point formulas. The independent twists will follow from the centered estimate.

\begin{prop}\label{prop:divisors}
For any smooth complex projective surface $S$ and line bundle $L$ on $S$, put $\delta=\lambda-K/2$. Then
\begin{equation}\label{eq:pairdiv}
 \begin{aligned}
 12F^{(1)}_{S,L,1}
 &=\kappa_0\big(\ch_1(L^{[n]}),\ch_1(T_n)\big)\\
 &=-\tfrac12 K^2\D Z(3)-(K\cdot\delta)\D Z(2).
 \end{aligned}
\end{equation}
This series belongs to $\QM$ if and only if $K^2=0$.
\end{prop}
\begin{proof}
The first equality follows by taking the coefficient of $z^2$ in~\eqref{eq:log} with one tautological insertion. Indeed the corresponding term in~\eqref{eq:ratio} is $\ch_1(T_n)/12$, and normalization subtracts the product of the two one-point moments.

For the second equality we give a calculation independent of the Fourier cancellations in Sections~\ref{sec:one}--\ref{sec:primitive}. By~\eqref{eq:H},~\eqref{eq:L} and the degree-one part of~\eqref{eq:tangent},
\[
 \ch_1(L^{[n]})=G_1(1)+G_0(\lambda),\qquad
 \ch_1(T_n)=-G_0(K).
\]
For the first Chern class $\beta$ of a line bundle, the one-point formula~\cite[(1.4)]{AQ} at $L=\mathcal O_S$ and its difference for two line bundles give
\[
 \langle G_1(1)\rangle_0=\tfrac12K^2(Z(2)-Z(3)),\qquad
 \langle G_0(\beta)\rangle_0=-(K\cdot\beta)Z(2).
\]
Subtracting the products of these moments in Alhwaimel's formulas~\cite[Lemmas 6.3--6.4, pp.~21--22 of arXiv v1]{Al} yields
\begin{align*}
 \kappa_0(G_0(\lambda),G_0(K))&=(K\cdot\lambda)\D Z(2),\\
 \kappa_0(G_1(1),G_0(K))&=\tfrac12 K^2\D\big(Z(3)-Z(2)\big).
\end{align*}
In the first line the sum at the end of the proof of~\cite[Lemma 6.3]{Al} is
$\sum_{d\ge1}d(q^d+q^{2d})/(1-q^d)^3=\D Z(2)$.
In the second line the product subtracted is
$\tfrac12(K^2)^2(Z(3)-Z(2))Z(2)$.
Negating the sum gives~\eqref{eq:pairdiv}. Its $q$-coefficient is $-K\cdot\lambda$, in agreement with $X_1=S$.

Finally $Z(2)=(1-\mathsf E_2)/24$, so Ramanujan's differential equation~\cite[p.~736]{Za} gives
\[
 \D Z(2)=\frac{\mathsf E_4-\mathsf E_2^2}{288}\in\QM_{\le4}.
\]
The equivalence now follows from Lemma~\ref{lem:mellin}.
\end{proof}

\paragraph{Independent twists in the divisor formulas.}
Write $A_L=\ch_1(L^{[n]})$ and $\delta=\lambda-K/2$. Thus $A_{L_i}=A_i$ in Theorem~\ref{th:twistedqm}. Recall that $B_P=\ch_1(T_n(P))$.

\begin{prop}\label{prop:independent}
For arbitrary line bundles $M,P,P',L$ on $S$ we have
\begin{equation}\label{eq:independent}
 \begin{aligned}
 \kappa_M(B_P)&=(\beta_P\cdot\beta_M)Z(2),\\
 \kappa_M(B_P,B_{P'})&=(\beta_P\cdot\beta_{P'})\D Z(2),\\
 \kappa_M(A_L,B_P)&=(\delta\cdot\beta_P)\D Z(2)
                      +\tfrac12(K\cdot\beta_P)\D Z(3).
 \end{aligned}
\end{equation}
Both connected two-point series are independent of $M$ when the insertion twists are fixed. For $P=M$ the last line is twelve times the coefficient of $z^2$ for the single insertion $A_L$ in~\eqref{eq:extmoment}.
\end{prop}
\begin{proof}
First assume $H^{\mathrm{odd}}(S)=0$. We have $B_P=H_0(\beta_P)$ and $A_L=H_1(1)+H_0(\delta)$. Lemma~\ref{lem:smallH} gives the first identity because $\beta_P$ is a divisor.

For the two-point functions, Proposition~\ref{prop:centered} shows that a cumulant of centered operators depends on the surface labels only through their product. In particular, for $j=0,1$,
\[
 \kappa_M\big(H_j(\alpha),H_0(\beta_P)\big)
 =\kappa_M\big(H_j(\alpha\beta_P),H_0(1)\big)
 =\D\langle H_j(\alpha\beta_P)\rangle_M .
\]
For the last equality use $H_0(1)=n$. Differentiating the numerator of the normalized moment inserts $n$, and differentiating the reciprocal denominator subtracts the product of the one-point moments.

Apply Lemma~\ref{lem:smallH} with the new label. For $j=0$ the products $\beta_{P'}\beta_P$ and $\delta\beta_P$ already have codimension two, so only the constant part of the factor in parentheses contributes. For $j=1$ the same holds for $K\beta_P$ and $a^2$. This proves both two-point identities and explains their independence of $M$. The assertion at $P=M$ follows from~\eqref{eq:refcumulant} with $g=1$. Lemma~\ref{lem:tuple} transfers all three identities to arbitrary surfaces since the right sides are linear in~\eqref{eq:numbers}.
\end{proof}

\subsection{A criterion for connected series with an odd index}

\begin{cor}\label{cor:odd}
Fix $S,M$, a nonempty family of tautological line bundles $L$ and a nonempty family of Ext twists $P$. Allow repetitions and arbitrary nonnegative indices. The bound $\mathsf C_{g,M}(\mathcal J)\in\QM_{\le W_{\mathcal J}+2g}$ holds for all $g\ge0$ and all lists with at least one odd Ext index if and only if
\begin{equation}\label{eq:oddcrit}
 K\cdot\beta_P=0 \qquad\text{for every allowed } P.
\end{equation}
All these connected coefficients vanish if and only if, in addition,
\[
 \beta_P\cdot\beta_M=\beta_P\cdot\beta_{P'}=
 \beta_P\cdot(c_1(L)-K/2)=0
\]
for every allowed $P,P',L$, including $P=P'$.
\end{cor}
\begin{proof}
Theorem~\ref{th:odd} gives both sufficiency statements. Conversely, take $g=0$ and use any allowed $L$ in the last line of~\eqref{eq:independent}. Since $\D Z(2)\in\QM_{\le4}$ and $\D Z(3)\notin\QM$ by Lemma~\ref{lem:mellin}, even membership in $\QM$ forces~\eqref{eq:oddcrit}. If all the coefficients vanish, the three lines of~\eqref{eq:independent} now give the remaining conditions, since $Z(2)$ and $\D Z(2)$ both start with $q$.
\end{proof}

If the only allowed Ext twist is $P=\mathcal O_S$, condition~\eqref{eq:oddcrit} is $K^2=0$, independently of $M$. If the only allowed twist is $P=M$, it is $2K\cdot\mu=K^2$. If every $P$ is allowed, taking first $P=\mathcal O_S$ and then the line bundle of each curve shows that the condition is numerical triviality of $K$. The hypothesis that tautological insertions are available is essential for necessity. Pure Ext lists have $D=0$, so those with $o\ge1$ always satisfy the quasimodular bound by Theorem~\ref{th:odd}.

\subsection{A counterexample with one odd tangent index}
Take $S=Y=\PP^1\times\PP^1$ and $L=L_Y=\mathcal O_Y(-1,-1)$, the line bundle of bidegree $(-1,-1)$. Then $K^2=8$ and $\delta=0$. Thus
\begin{equation}\label{eq:first}
 \kappa_0\big(\ch_1(L_Y^{[n]}),\ch_1(T_n)\big)=-4\D Z(3)\notin\QM.
\end{equation}
For each $m\ge1$ the coefficient of $q^m$ is $-4m\sum_{d\mid m}d^2$, where $d$ runs over the positive divisors of $m$. The first seven coefficients are
\[
 -4,\quad -40,\quad -120,\quad -336,\quad -520,\quad -1200,\quad -1400.
\]
Equation~\eqref{eq:first} contradicts the first assertion of~\cite[Theorem 1.8, p.~11]{WZ}, version~1, in the case of exactly one odd tangent index. In the conventions of~\cite[(3)--(8), (25)]{WZ} the tautological and tangent lists $\mathbf n,\mathbf k$ each consist of a single $1$. Thus $d_{\mathbf n,\mathbf k}=1+2\lfloor1/2\rfloor+2=3$ and the proposed weight bound is $3+2+2-2=5$. One can check the failure at weight five directly. The functional~$\mathfrak d$ defined after Corollary~\ref{cor:finite} vanishes on $\QM_{\le5}=\QM_{\le4}$, whereas $\mathfrak d(\D Z(3))=2+10-3\cdot30+84=6$. Proposition~\ref{prop:divisors} excludes every finite weight whenever $K^2\ne0$, for every $L$.

The coefficient comparison in~\cite[proof of Proposition 6.4(2), p.~50]{WZ} is used on p.~55 for precisely this case. Fix a reflection parameter $w$ and an integer $d\ge1$. Consider a polynomial $P(x)=\sum_{j=0}^d a_jx^j$. If $P(x)=P(w-x)$, then
\[
 a_d=(-1)^d a_d,\qquad
 a_{d-1}=(-1)^{d-1}(a_{d-1}+dw a_d).
\]
For the bound $d=3$ the first identity gives $a_3=0$, and the second leaves $a_2$ undetermined. Thus the reflection does not give the required coefficient in this case.

The example is consistent with the non-equivariant predictions of~\cite[Conjecture 1(b) and the ensuing weight bound]{WZ}. Lemma~\ref{lem:deriv} puts~\eqref{eq:first} in $\eqp{5}{1}$, as do Theorems~\ref{th:refined} and~\ref{th:mixed} through the two interpretations in~\eqref{eq:pairdiv}. The corresponding moment differs by a product of one-point series of bounds three and two. The example concerns a mixed insertion on a surface with $K^2\ne0$ and leaves the numerically trivial case of~\cite[Theorem 1.6]{WZ} untouched.

\subsection{The choice of line bundles}

\paragraph{Two different line bundles.}
Take $k_1=k_2=1$ and no tangent insertions in~\eqref{eq:mixed}. At $q^1$ the normalization leaves the numerator unchanged, and both single-insertion moments have zero constant term in $q$. As $X_1=S$ and $L_i^{[1]}=L_i$, we obtain
\[
 [q]M_g(\mathcal I)=[q]C_g(\mathcal I)
 =\mathbf1_{g=0}\int_S\lambda_1\lambda_2 .
\]
Indeed the product already has codimension two, and the degree-zero term of $\T_z(T_1)$ is one. On a product of two elliptic curves the line bundles of the two fibres have zero self-intersection and mutual intersection one. This explains why the mixed entries of~\eqref{eq:numbers} are needed even in Theorem~\ref{th:qin}.

\paragraph{Nine points in the plane.}
Let $S$ be the blow-up of $\PP^2$ at nine distinct points. Write $H$ for the pullback of the line class and $E_i$ for the exceptional divisors, using the same letters for their classes. Here $\mathcal O_S(B)$ denotes the line bundle of a divisor $B$. Then
\[
 K=-3H+\sum_{i=1}^9E_i,\qquad K^2=0,\qquad K\cdot E_i=-1.
\]
The canonical class is numerically nontrivial. Nevertheless, for $L=\mathcal O_S(E_1-E_2)$ we have $K\cdot\lambda=0$. Theorem~\ref{th:qin} applies to all repetitions of $L$ and all tangent insertions. For example $[q]F^{(1,1)}_{S,L,0}=(E_1-E_2)^2=-2$. If we replace $L$ by $\mathcal O_S(E_1)$, the second line of~\eqref{eq:low} gives $F^{(2)}_{S,\mathcal O_S(E_1),0}=-Z(3)/2+R_2\notin\QM$.

This surface also illustrates the restriction on the twist in Theorem~\ref{th:qin}. Take $L=\mathcal O_S$ and $M=\mathcal O_S(E_1)$. Although $K^2=K\cdot\lambda=0$, equation~\eqref{eq:divisor} gives $F^{(1)}_{S,L;M}=Z(2)-Z(3)\notin\QM$.

We can instead twist an insertion. Keep $L=\mathcal O_S$, let $P=\mathcal O_S(E_1)$ and allow any $M$. Then $K\cdot\beta_P=-2$, so~\eqref{eq:independent} gives
\[
 \kappa_M(A_L,B_P)=\D Z(2)-\D Z(3)\notin\QM.
\]
The ordinary tangent insertion $P=\mathcal O_S$ with $L=\mathcal O_S(E_1)$ gives $\D Z(2)$, which is quasimodular and nonzero.

\section{Quasimodularity with independent twists}\label{sec:twistedqm}
Corollary~\ref{cor:odd} concerns connected series with an odd Ext index. Theorem~\ref{th:twistedqm} also requires quasimodularity for purely tautological lists. In the untwisted case of Theorem~\ref{th:qin}, a single tautological divisor detects $K^2$. For general $M$ the same test detects only $K\cdot\beta_M$ by~\eqref{eq:divisor}. To separate $K^2$ from $K\cdot\mu$, we compute the fourth centered insertion modulo $\QM_{\le6}$. Throughout this section a congruence modulo $\QM_{\le w}$ means that the difference belongs to this rational vector space.

\subsection{The even space through weight six}\label{sec:six}
The centered estimate of Proposition~\ref{prop:centered} gives an expansion in words of even weight when the index sum is even. Through weight four these words are quasimodular. At weight six one additional series occurs. We identify it and give a linear functional that measures its coefficient.

\begin{lemma}\label{lem:evensix}
We have
\begin{equation*}
 \eqp{4}{0}=\QM_{\le4},\qquad
 \eqp{6}{0}=\QM_{\le6}\oplus\Q Z(3)^2,\qquad Z(3)^2\notin\QM\,.
\end{equation*}
\end{lemma}
\begin{proof}
By~\eqref{eq:evenqm} the space~$\QM_{\le6}$ is spanned by
\begin{equation*}
 1,\quad\mathsf L_2,\quad\mathsf L_4,\quad\mathsf L_2^2,\quad
 \mathsf L_6,\quad\mathsf L_2\mathsf L_4,\quad\mathsf L_2^3\,.
\end{equation*}
The first four span~$\QM_{\le4}$. All have even word expressions within these bounds by~\eqref{eq:Lambert} and~\eqref{eq:prod}, which also give~$Z(3)^2\in\eqp{6}{0}$. Conversely, the even single letters are quasimodular by the change of basis in Section~\ref{sec:arith}. The words~$(2,2)$ and~$(2,2,2)$ give elementary symmetric functions of the values~$q^d/(1-q^d)^2$ for~$d>0$. The power sums of these values of orders~$a=1,2,3$ are~$Z(2a)$, so Newton's identities give the required bounds. This proves the first equality.

For the remaining words use the power sums of Section~\ref{sec:arith} without factorials. For~$a,b\ge2$ put
\begin{equation*}
 G_{a,b}=\sum_{\substack{d>e>0\\n,m>0}}n^{a-1}m^{b-1}q^{dn+em}\,.
\end{equation*}
The remaining two-letter sums of even weight at most six are~$G_{2,4},G_{4,2},G_{3,3}$. Write~$\equiv$ for equality modulo the additive subspace~$\QM_{\le6}$. Sorting the levels in~$\mathsf L_2\mathsf L_4$ and~$Z(3)^2$ gives
\begin{equation*}
 G_{2,4}+G_{4,2}\equiv0,\qquad 2G_{3,3}\equiv Z(3)^2\,.
\end{equation*}
Indeed each product at equal levels is a proper function of pole order at most six invariant under inversion, so its sum uses only even single letters. Now write the powers on the levels instead of the multiplicities in the difference of the two products. The diagonal cancels and the two orders give
\begin{equation*}
 \mathsf L_2\mathsf L_4-Z(3)^2
 =\sum_{\substack{d>e>0\\n,m>0}}de(d-e)^2q^{dn+em}
 =G_{2,4}+G_{3,3}\,.
\end{equation*}
The last equality uses the conjugation~$\iota$ of~\eqref{eq:subs}, which changes the polynomial to~$(n+m)nm^2$. Hence
\[
 G_{2,4}\equiv-\tfrac32 Z(3)^2,\qquad G_{4,2}\equiv\tfrac32 Z(3)^2,\qquad
 G_{3,3}\equiv\tfrac12 Z(3)^2.
\]
Conversely $Z(3)^2$ itself lies in~$\eqp{6}{0}$ by~\eqref{eq:prod}.

To prove directness, take~$q=e^{-t}$ with~$t>0$. Apply Mellin inversion to~\eqref{eq:mellin} with~$a=0$ and shift the line from~$\operatorname{Re}s=4$ to~$\operatorname{Re}s=-6$. Stirling's estimate for~$\Gamma$ and polynomial growth of~$\zeta$ on fixed vertical strips at large imaginary part give an error~$O(t^6)$ from the new line. The trivial zeros cancel the poles of~$\Gamma$ at nonpositive even integers. The residues at~$3,1,-1,-3,-5$ give
\begin{equation*}
 Z(3)(e^{-t})=\frac{2\zeta(3)}{t^3}-\frac1{12t}+\frac{t}{1440}
       +\frac{t^3}{181440}+\frac{t^5}{7257600}+O(t^6)\,.
\end{equation*}
On squaring, the remainder contributes~$O(t^3)$ and the coefficient of~$t^2$ is
\begin{equation*}
 \frac{4\zeta(3)}{7257600}-\frac1{6\cdot181440}+\frac1{1440^2}
 =\frac{\zeta(3)-19/24}{1814400}>0\,.
\end{equation*}
This contradicts the expansion of a quasimodular form as a polynomial in~$t^{-1}$ up to exponentially small error, proved in Lemma~\ref{lem:mellin}.
\end{proof}

For~$f=\sum_{j\ge0}a_jq^j$ define
\begin{equation}\label{eq:dsix}
 \mathfrak d_6(f)=82a_1-32a_2-45a_3+40a_4-5a_5-6a_6+2a_7\,.
\end{equation}
Using~$[q^j]\mathsf L_b=\sum_{d\mid j}d^{b-1}$ and~$[q^j]Z(3)=\sum_{d\mid j}d^2$ for~$j>0$, convolution gives
\begin{equation*}
 \begin{array}{c|rrrrrrrr}
 f&1&\mathsf L_2&\mathsf L_4&\mathsf L_2^2&\mathsf L_6&
       \mathsf L_2\mathsf L_4&\mathsf L_2^3&Z(3)^2\\ \hline
 \mathfrak d_6(f)&0&0&0&0&0&0&0&-4
 \end{array}\,.
\end{equation*}
Thus for~$f\in\eqp{6}{0}$ the coefficient of~$Z(3)^2$ in Lemma~\ref{lem:evensix} is~$-\mathfrak d_6(f)/4$.

\subsection{The fourth centered insertion}
We first explain how to separate the shifts in~\eqref{eq:L} after transfer to arbitrary surfaces. For a line bundle~$L$ put~$\delta=c_1(L)-K/2$. For each integer~$h$ take the auxiliary line bundle~$L(h)=L^{\otimes(2h+1)}\otimes K_S^{\otimes(-h)}$. Its shift is~$(2h+1)\delta$. Thus for~$k\ge0$,
\begin{equation}\label{eq:centerinterp}
 F^{(k)}_{S,L(h);M}=
 \sum_{a=0}^{\min(k,2)}\frac{(2h+1)^a}{a!}
       \langle H_{k-a}(\delta^a)\rangle_M\,.
\end{equation}
The transferred graph expression in Section~\ref{sec:provebounds} has the same polynomial dependence, since~$L(h)$ occurs only through its shift. Comparing the two expressions at~$h=-1,0,1$ identifies each coefficient. In particular the constant coefficient in~$2h+1$ gives the centered formula without assuming a square root of~$K_S$.

\begin{lemma}\label{lem:fourth}
For every smooth complex projective surface~$S$ and every line bundle~$M$ on~$S$,
\begin{equation*}
 \langle H_4(1)\rangle_M\equiv-\frac{K^2}{8}Z(3)^2
      \pmod{\QM_{\le6}},\qquad
 \mathfrak d_6\big(\langle H_4(1)\rangle_M\big)=\frac{K^2}{2}\,.
\end{equation*}
\end{lemma}
\begin{proof}
Apply Proposition~\ref{prop:centered} with the transfer just established. The unmarked terms lie in~$\QM_{\le6}$ by~\eqref{eq:evenqm}, and reversal excludes a single mark. The two marks supply~$K^2$, so all unsigned legs use the constant part of their surface factor. Including the sign of the surface trace gives the contribution~$-K^2 B_{(4)}$. By~\eqref{eq:proj} we have~$8B_{(4)}=4S_{++}-S(1)$. The proof of Lemma~\ref{lem:cuts} expresses~$S(1)$ by constant terms of bound six, hence in~$\QM_{\le6}$ by Lemma~\ref{lem:CT} and~\eqref{eq:evenqm}. It remains to compute~$S_{++}$ modulo this space.

With just one vertex the two marks lie at the same point. In~\eqref{eq:fullpath} and~\eqref{eq:localterm} the fields~$b_s,\mathcal H_s,\mathcal Q_s$ are divisible by the sole label~$t_1$. For~$\mathcal Q_s$ this follows from~\eqref{eq:transportfields} since at zero labels each exponential has polynomial part one. As~$t_1^2=0$, both products involving~$b_s$ vanish. Lemma~\ref{lem:loc} now gives~$S_{++}=\mathcal B([t_1]P_{\rm loc})$.

We compute~$[t_1]P_{\rm loc}$ on each segment of Section~\ref{sec:primitive}. In~\eqref{eq:paths} put~$v=y-1/2$ and~$a_j=j-1/2$ on segment~$j$. Since~$\Theta=t_1(v+a_j)^4/24$, all three inverses can be taken at zero labels. By~\eqref{eq:local} they are~$\varphi(v),\varphi(v+d),\varphi(v+e)$, where~$\varphi$ is the inverse at infinity determined by
\begin{equation*}
 \Phi(qe^{\varphi(v)})=v+\tfrac12,\qquad
 \varphi(v)=-v^{-1}+\gamma v^{-3}+O(v^{-5}),\qquad
 \gamma=2\mathsf L_2-\tfrac1{12}\,.
\end{equation*}
Indeed the regular terms after removing the constant in~\eqref{eq:local} are odd. In~\eqref{eq:localform} we now have~$A_+=B_+=C_+=1$. The factors~$A'C$ and~$A'B$ start at order~$v^{-2}$, so we may drop the outer polynomial projections in the residue. The two summands therefore agree, with~$A'/p=A\varphi'(v)$. Writing~$\Res_v$ for~$[v^{-1}]$ and recalling~$\Lambda=dn+em$ and~$\Xi=d^2n+e^2m$, we obtain
\begin{align*}
 24[t_1]\ell_1
 &=\Res_v (v+a_j)^4\varphi'(v)
    \exp\big((n+m)\varphi(v)-n\varphi(v+d)-m\varphi(v+e)\big)\\
 &=4a_j^3-12\gamma a_j-4a_j\Lambda+\Xi\,.
\end{align*}
The exponent starts with~$-\Lambda v^{-2}+\Xi v^{-3}$, so its square cannot contribute. There is no time dependence. Summing over~$1\le j\le e$ in~\eqref{eq:Ploc} uses~$\sum_j a_j=e^2/2$ and~$\sum_j a_j^3=e^4/4-e^2/8$. Hence
\begin{equation*}
 S_{++}=\mathsf L_2\mathcal B(e^2)-\frac1{12}\mathcal B(P_4),
 \qquad P_4=e^4+e\Xi-2e^2\Lambda\,.
\end{equation*}
Lemma~\ref{lem:twolevels} gives~$\mathcal B(e^2)\in\eqp{4}{0}$ and~$\mathcal B(P_4)\in\eqp{6}{0}$. The first term is therefore in~$\QM_{\le6}$ by Lemma~\ref{lem:evensix}.

For the second term we evaluate~\eqref{eq:dsix} using the half diagonal in~\eqref{eq:bracket}. For a positive integer~$\nu$ and~$dn+em=\nu$ put~$r=\nu-em$. For fixed~$e$ the contribution to~$[q^\nu]\mathcal B(P_4)$ is
\begin{equation*}
 \sum_{\substack{m\ge1\\r=\nu-em\ge e}}
 \sum_{\substack{d\mid r\\d\ge e}}
 \left(1-\tfrac12\mathbf1_{d=e}\right)
       \big(e^4-e^2\nu+e(d-e)r\big)\,,
\end{equation*}
since~$n=r/d$. Only~$2e\le\nu$ occurs. For~$\nu\le7$ this gives
\begin{equation*}
 \begin{array}{c|rrrrrr|r}
  &q^2&q^3&q^4&q^5&q^6&q^7&\mathfrak d_6\\ \hline
 e=1&-1/2&-2&-5/2&0&13/2&26&19\\
 e=2&0&0&0&2&0&12&14\\
 e=3&0&0&0&0&27/2&30&-21\\ \hline
 \mathcal B(P_4)&-1/2&-2&-5/2&2&20&68&12
 \end{array}\,.
\end{equation*}
Thus~$\mathfrak d_6(S_{++})=-1$, so~$S_{++}\equiv Z(3)^2/4$ modulo~$\QM_{\le6}$. Multiplication by~$-K^2/2$ gives both assertions.
\end{proof}

\subsection{Proof of the criterion}

We first pass from centered insertions to the line bundles in Theorem~\ref{th:twistedqm}. The fourth character detects two intersections at once. We separate them by two terms in a Mellin expansion. Recall that $\delta_i=\lambda_i-K/2$.

\begin{lemma}\label{lem:shiftedtests}
For any line bundles $L_i,M$ on $S$ one has
\begin{equation}\label{eq:secondtest}
 F^{(2)}_{S,L_i;M}\equiv\tfrac12(K\cdot\delta_i)Z(3)
             \pmod{\QM_{\le4}}.
\end{equation}
For the fourth insertion we have
\begin{equation}\label{eq:fourthtest}
 F^{(4)}_{S,L_i;M}\equiv-\tfrac18 K^2 Z(3)^2+(K\cdot\delta_i)S_{(3)}
              \pmod{\QM_{\le6}}\,,
\end{equation}
where~$S_{(3)}=(\mathsf L_5-\D Z(3))/24-\mathsf L_2 Z(3)/2$. In particular, for every~$M$,
\begin{equation*}
 F^{(4)}_{S,L_i;M}\in\QM
 \quad\Longleftrightarrow\quad K^2=K\cdot\lambda_i=0\,.
\end{equation*}
\end{lemma}
\begin{proof}
By~\eqref{eq:L}, the second insertion gives
\[
 F^{(2)}_{S,L_i;M}=\langle H_2(1)\rangle_M+
 \langle H_1(\delta_i)\rangle_M+\tfrac12\langle H_0(\delta_i^2)\rangle_M.
\]
The interpolation in~\eqref{eq:centerinterp} lets us use the centered formulas for each term on an arbitrary surface. By Proposition~\ref{prop:centered} and Lemma~\ref{lem:evensix}, the first term belongs to $\QM_{\le4}$. Lemma~\ref{lem:smallH} gives $\tfrac12(K\cdot\delta_i)Z(3)$ for the second term and $\tfrac12(\delta_i\cdot\delta_i)Z(2)$ for the last. This proves~\eqref{eq:secondtest} and recovers the second line of~\eqref{eq:low} when $M=\mathcal O_S$.

For the fourth insertion the same expansion terminates after three terms because $\delta_i^3=0$ on $S$. It gives
\[
 F^{(4)}_{S,L_i;M}=\langle H_4(1)\rangle_M+
 \langle H_3(\delta_i)\rangle_M+\tfrac12\langle H_2(\delta_i^2)\rangle_M.
\]
The first term is given by Lemma~\ref{lem:fourth}. The last has no room for a mark and belongs to~$\QM_{\le4}$. In the middle term the odd index forces one mark, and the divisor label exhausts the remaining degree. Thus~\eqref{eq:geo} gives~$(K\cdot\delta_i)S_{(3)}$.

To evaluate~$S_{(3)}$, inversion of~\eqref{eq:local} gives~$\varpi_0=-1$ and~$\varpi_1=2\mathsf L_2-1/12$ in~\eqref{eq:oddtranslate}. Since~$\sum_{i=1}^d(i-1/2)^3=d^2(2d^2-1)/8$ and~$\sum_{i=1}^d(i-1/2)=d^2/2$, the residue for~$b=1$ is~$-d^4/2+6\mathsf L_2d^2$. For~$b=2$ only the leading terms~$dY^3$ and~$-dY^{-2}$ of~$B_{3,d}$ and~$\nabla_d$ contribute, giving residue~$d^3$. In~\eqref{eq:oddone} these terms give the stated expression for~$S_{(3)}$.

Set~$q=e^{-t}$ and let~$[t^j]$ refer here to the asymptotic expansion at~$t=0^+$. A quasimodular form has no positive powers by Lemma~\ref{lem:mellin}. The expansion in Lemma~\ref{lem:evensix} gives~$[t]Z(3)^2=0$. To compute~$[t]S_{(3)}$, the Mellin integrands for~$\mathsf L_5$ and~$\D Z(3)$, apart from~$t^{-s}$, are
\begin{equation*}
 \Gamma(s)\zeta(s)\zeta(s-4),\qquad
 \Gamma(s)\zeta(s-1)\zeta(s-3)\,.
\end{equation*}
Shifting to~$\operatorname{Re}s=-3/2$ as in Lemma~\ref{lem:evensix} gives respective residues~$-1/3024$ and zero at~$s=-1$. The transformation of~$\mathsf E_2$ gives~$\mathsf L_2=\zeta(2)t^{-2}-1/(2t)+1/24+O(e^{-c/t})$ for some~$c>0$. Hence
\begin{equation*}
 [t]S_{(3)}=-\frac1{24\cdot3024}
 -\frac12\left(\frac{\zeta(2)}{181440}+\frac1{24\cdot1440}\right)
 =-\frac{41+4\zeta(2)}{1451520}\ne0\,.
\end{equation*}
If the fourth series is quasimodular, its coefficient of~$t$ forces~$K\cdot\delta_i=0$. Lemma~\ref{lem:evensix} then forces~$K^2=0$, so~$K\cdot\lambda_i=0$. Conversely, these two vanishings put the fourth series in~$\QM_{\le6}$ by~\eqref{eq:fourthtest}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:twistedqm}]
Condition \textup{(i)} implies \textup{(ii)} by taking $g=0$ and the indicated one- and two-element lists.

Assume~\textup{(ii)}, even with~$F^{(2)}_{S,L_1;M}$ omitted. Lemma~\ref{lem:shiftedtests} applied to the fourth insertion gives~$K^2=K\cdot\lambda_1=0$. For~$2\le i\le N$, formula~\eqref{eq:secondtest} and Lemma~\ref{lem:mellin} give~$K\cdot\delta_i=0$, hence~$K\cdot\lambda_i=0$. By~\eqref{eq:divisor} the divisor test forces~$K\cdot\beta_M=0$. For each~$P\in\mathcal P$, the last line of~\eqref{eq:independent} forces~$K\cdot\beta_P=0$, since~$\D Z(2)\in\QM_{\le4}$ and~$\D Z(3)\notin\QM$. As~$K^2=0$, these are precisely the remaining conditions in~\textup{(iii)}.

Conversely, assume \textup{(iii)}. In the transferred formula~\eqref{eq:singleint} each marked term contains at least one factor $K$ in a single surface integral. Its remaining divisor factor is a linear combination of $K,\mu,\lambda_i$ and $c_1(P)$ for the allowed twists. This includes extra insertions from~\eqref{eq:ratio}, which use $M$. All such integrals vanish. For the unmarked terms, Lemma~\ref{lem:surface} and~\eqref{eq:evenqm} give the required bound on the connected coefficient. The partition formula in Section~\ref{sec:provebounds} adds the bounds over the blocks, giving the same bound on the moment.
\end{proof}

\paragraph{Why the fourth index occurs.}
Take $S=\PP^1\times\PP^1$, $L_1=M=\mathcal O_S(-1,-1)$ and $\mathcal P=\{M\}$. Here $\beta_M=\delta_1=0$, but $K^2=8$. Both divisor tests vanish by~\eqref{eq:divisor} and~\eqref{eq:independent}, and the second-index moment is quasimodular by~\eqref{eq:secondtest}. The fourth-index moment is congruent to $-Z(3)^2$ modulo $\QM_{\le6}$. Thus deleting that moment from \textup{(ii)} would change the criterion.

\paragraph{Detecting the obstructions separately.}
The functionals $\mathfrak d$ defined after Corollary~\ref{cor:finite} and $\mathfrak d_6$ of~\eqref{eq:dsix} give a direct test. From $\mathfrak d(Z(3))=-2$ and $\mathfrak d(\D Z(3))=6$ we obtain
\[
 \begin{aligned}
 \mathfrak d(F^{(1)}_{S,L_1;M})&=-K\cdot\beta_M,\\
 \mathfrak d(F^{(2)}_{S,L_i;M})&=-K\cdot\delta_i,\\
 \mathfrak d(\kappa_M(A_1,B_P))&=3K\cdot\beta_P.
 \end{aligned}
\]
By the formula in Lemma~\ref{lem:shiftedtests}, we have
\[
 24S_{(3)}=-5q^2-44q^3-159q^4-440q^5-946q^6-1836q^7+O(q^8)\,.
\]
Hence~$\mathfrak d_6(S_{(3)})=-2/3$, and~\eqref{eq:fourthtest} gives
\begin{equation*}
 \mathfrak d_6(F^{(4)}_{S,L_1;M})=\tfrac12 K^2-\tfrac23 K\cdot\delta_1\,.
\end{equation*}
The simultaneous vanishing of these numbers is equivalent to Theorem~\ref{th:twistedqm}\textup{(iii)}. This procedure uses coefficients through $q^7$. Combining coefficients from different series shortens it.

\subsection{Finite tests and optimal truncation orders}\label{sec:finite}

Comparing coefficients of different moments lets us recover the intersection numbers in Theorem~\ref{th:twistedqm}\textup{(iii)}. We use the full list displayed in part~\textup{(ii)}, including~$F^{(2)}_{S,L_1;M}$. For this list the coefficients through~$q^3$ suffice. Adding a rank and a moment with two insertions reduces the required order to~$q^2$.

Fix~$S,M$ as in Theorem~\ref{th:twistedqm}. For a line bundle~$L$ put~$\lambda=c_1(L)$ and write~$F_L^{\bk}=F^{\bk}_{S,L;M}$ for the moment in~\eqref{eq:twisted}. For~$j\ge1$ set
\begin{equation*}
 a_j(L)=[q^j]F_L^{(2)},\qquad b_j(L)=[q^j]F_L^{(4)},\qquad
 c_{1,3}(L)=[q^2]F_L^{(1,3)},\qquad r=[q]F_L^{(0)}\,.
\end{equation*}
Both insertions in~$F_L^{(1,3)}$ use~$L$. The rank~$\ch_0(L^{[n]})=n$ is independent of~$L$. For divisor classes we write squares for self-intersection numbers in numerical formulas.

\begin{lemma}\label{lem:finiteGcoeff}
For every~$L$, each coefficient in the left column is the linear combination of the five numbers in the header with the indicated entries.
\begin{equation*}
\renewcommand{\arraystretch}{1.18}
\begin{array}{c|rrrrr}
 &e(S)&K^2&K\cdot\lambda&\lambda^2&\mu^2-K\cdot\mu\\ \hline
 r      &1&0&0&0&1\\
 a_1(L) &0&0&0&1/2&0\\
 a_2(L) &-5/4&1/4&1&3/2&-3/2\\
 a_3(L) &-20/3&5/6&3&2&-10\\
 b_2(L) &1/48&-1/48&-1/12&-1/8&0\\
 b_3(L) &19/36&-7/18&-1&-5/6&5/12\\
 c_{1,3}(L)   &1/12&-1/12&-5/12&-3/4&0
\end{array}
\end{equation*}
\end{lemma}
\begin{proof}
On~$X_1=S$ the two bundles are~$L$ and~$TS\otimes M$, giving~$a_1(L)=\lambda^2/2$ and~$r=e_M(S)$. To compute the remaining one-point coefficients, we use the graph with a single vertex in Lemma~\ref{lem:centeredgraphs}. We first assume~$H^{\mathrm{odd}}(S)=0$ and transfer the resulting formulas for the moments by Lemma~\ref{lem:tuple}.

For $l\ge2$ and a function~$F$ on ordered lists~$\nu$ of~$l$ nonzero integer modes put
\begin{equation*}
 \mathcal S_l(F)=\frac1{l!}\sum_{\nu_1+\cdots+\nu_l=0}
 F(\nu)\prod_{i=1}^l\rho(\nu_i),\qquad
 u_l=\mathcal S_l(1),\qquad v_l=\mathcal S_l(p_2-2)\,,
\end{equation*}
where~$p_2=\sum_i\nu_i^2$. Put~$s=\sum_i\sgn(\nu_i)$ and recall the ordered cut sums~$B_l,R_l$ preceding~\eqref{eq:table}. For~$k=2,4$ the two-mark scalar including the surface trace sign is
\begin{equation*}
 w_k=-\frac{\mathcal S_k(R_k)+\mathcal S_{k+1}(sB_{k+1})}{8k!}
      -\frac{\mathcal S_{k+2}(s^2-k-2)}8\,.
\end{equation*}
The three terms come from two cuts, a cut and a signed leg, and two signed legs. For the last term the sum of sign products over unordered pairs is~$(s^2-l)/2$. With~$\delta=\lambda-K/2$, write~$\langle H_j(\delta)\rangle_M=(K\cdot\delta)x_j$ for~$j=1,3$. These are the scalars~$S_{(j)}$ in~\eqref{eq:oddone}, defined before taking the intersection. By Lemma~\ref{lem:smallH} and the two choices for a single mark in~\eqref{eq:table}--\eqref{eq:leg},
\begin{equation*}
 x_1=\frac12Z(3),\qquad
 x_3=-\frac{\mathcal S_4(B_4)}{24}-\frac{\mathcal S_5(s)}2\,.
\end{equation*}

For~$k=2,4$ apply~\eqref{eq:L} and put~$e=e(S)$. The result is
\begin{equation*}
\begin{aligned}
 F_L^{(k)}
 &=-\binom{k+2}{2}\frac{\beta_M^2}{4}\,u_{k+2}
   +e\mathsf L_2 u_k+\left(\frac e{24}-\frac{K^2}{48}\right)v_k\\
 &\hspace{12mm}{}+K^2w_k+(K\cdot\delta)x_{k-1}-\frac{\delta^2}{2}u_k\,.
\end{aligned}
\end{equation*}
Indeed the first three terms are unmarked contributions to~$\langle H_k(1)\rangle_M$. With~$k+2$ legs we take the quadratic part of~$(1+\beta_M/2)^{k+2}$ and apply~$-\int_S$. With one loop the two orders of the opposite modes give~$2\binom{k+2}{2}/(k+2)!=1/k!$ and the cycle class~$-c_2(S)$ cancels the trace sign. The loop sum is~$\mathsf L_2$. The unmarked part at length~$k$ gives the term in~$v_k$. Reversal excludes one mark at even index. The last two terms are the shifts by one and two, since the label~$\delta^2$ leaves room only for unsigned legs.

To evaluate~$\mathcal S_l(F)$ through~$q^3$, split each list into a positive ordered composition of~$p$ and the negatives of another ordered composition of~$p$, with~$1\le p\le3$. For the symmetric functions above, a pair of lengths~$i,l-i$ with $1\le i<l$ contributes
\begin{equation*}
 \frac{(-1)^{l-i}q^p F(\nu)}{i!(l-i)!}
 \prod_{j=1}^l(1-q^{|\nu_j|})^{-1}\,,
\end{equation*}
where the factorials account for the interleavings. Thus one needs only~$(1)$, then~$(2),(1,1)$, then~$(3),(1,2),(2,1),(1,1,1)$. Expanding the product through degree~$3-p$ gives
\begin{equation*}
\renewcommand{\arraystretch}{1.18}
\begin{array}{c|rrrrrrrr}
 &u_2&u_4&u_6&v_2&v_4&w_2&w_4&x_3\\ \hline
 {[q]}   &-1&0&0&0&0&1/8&0&0\\
 {[q^2]} &-3&1/4&0&-6&1/2&11/8&-1/12&-5/24\\
 {[q^3]} &-4&5/3&-1/36&-16&20/3&5&-17/16&-11/6
\end{array}
\end{equation*}
For instance, at~$q^2$ the only list for~$w_4,x_3$ up to permutation is~$(1,1,-1,-1)$. Here~$R_4=64$ and~$B_4=20$, giving~$-64/(4\cdot8\cdot4!)$ and~$-20/(4\cdot24)$, respectively. Substitution using~$\beta_M=2\mu-K$ gives the stated one-point coefficients.

\paragraph{The two-insertion coefficient.}
For~$c_{1,3}(L)$ and~$b_2(L)$ the insertions already have codimension four. The numerators vanish through~$q$, so the coefficients at~$q^2$ are integrals over~$X_2$ independent of~$M$. Let~$\Delta\colon S\to S^2$ be the diagonal. The incidence variety~$S^{[1,2]}$ of a point in a length-two subscheme is the blowup~$\pi\colon Y\to S^2$ along~$\Delta$, with exceptional divisor~$E$. Indeed it is the projectivization of the diagonal ideal by~\cite[\S1]{EGL}, and the diagonal is a regular embedding. Forgetting the point gives a map of degree two to~$X_2$. With~$p_i\colon Y\to S$ the projections through~$\pi$, the two Chern roots on pullback of~$L^{[2]}$ are~$x=p_1^*\lambda$ and~$y=p_2^*\lambda-E$ by~\cite[Lemma 2.1, (8)]{EGL}, since the tautological quotient of the pulled-back ideal is~$\mathcal O_Y(-E)$.

On $Y$ the pullbacks of the two insertions for $c_{1,3}(L)$ have product $(x+y)(x^3+y^3)/6$. The pullback for $b_2(L)$ is $(x^4+y^4)/24$. Since $\dim S=2$, we have $x^3=0$. Dividing both integrals by the degree of the map to $X_2$ yields
\begin{equation*}
 48b_2(L)=\int_Y y^4,\qquad
 12c_{1,3}(L)-48b_2(L)=\int_Y xy^3=-3\lambda^2-K\cdot\lambda\,.
\end{equation*}
For the last equality use~$\pi_*E=0$, $\pi_*E^2=-\Delta_*1$ and~$\pi_*E^3=\Delta_*K$. Indeed~$E$ parametrizes lines in~$TS$ and~$E|_E=-\xi$ for the dual tautological class~$\xi$. The classes $\xi$ and $\xi^2$ push forward along~$E\to S$ to~$1$ and~$-c_1(S)=K$, respectively, by the projective bundle formula. This proves the last row.
\end{proof}

Write~$a_j=a_j(L_1)$, $b_j=b_j(L_1)$ and~$c=c_{1,3}(L_1)$. The two tests below share the following conditions. The second line is vacuous for $\mathcal P=\varnothing$ and the third for $N=1$.
\begin{equation}\label{eq:finiteGcommon}
\begin{aligned}
 ([q^2]-3[q])F_{L_1}^{(1)}&=0,\\
 ([q^2]-6[q])\kappa_M(A_1,B_P)&=0 &&(P\in\mathcal P),\\
 a_2(L_i)-3a_1(L_i)&=a_2-3a_1 &&(2\le i\le N)\,.
\end{aligned}
\end{equation}

\begin{cor}\label{cor:finiteG}
In the setting of Theorem~\ref{th:twistedqm}, each of the following tests is equivalent to the conditions of that theorem.
\begin{enumerate}
\item Use the full list displayed in Theorem~\ref{th:twistedqm}\textup{(ii)} through~$q^3$. Require~\eqref{eq:finiteGcommon} and
\begin{equation*}
 48a_1-10a_2+312b_2-36b_3=0,\qquad
 -12a_1-20a_2+3a_3-240b_2=0\,.
\end{equation*}
\item Add~$F_{L_1}^{(0)}$ and~$F_{L_1}^{(1,3)}$ and use coefficients only through~$q^2$. Require~\eqref{eq:finiteGcommon} and
\begin{equation*}
 48b_2-12c-6a_1=0,\qquad
 2a_2+3r-24b_2-12a_1=0\,.
\end{equation*}
\end{enumerate}
\end{cor}

\begin{proof}
By~\eqref{eq:divisor} and~\eqref{eq:independent} the first two left sides in~\eqref{eq:finiteGcommon} equal~$K\cdot\beta_M$ and~$2K\cdot\beta_P$, respectively. By Lemma~\ref{lem:finiteGcoeff} the difference of the two sides in the last line is~$K\cdot(\lambda_i-\lambda_1)$. It remains to test~$K^2=K\cdot\lambda_1=0$.

For the first test the same table gives
\begin{align*}
 48a_1-10a_2+312b_2-36b_3&=5K^2,\\
 -12a_1-20a_2+3a_3-240b_2&=7K^2+9K\cdot\delta_1\,.
\end{align*}
For the second test we have~$e(S)=2a_2+3r+24b_2$ and hence
\begin{align*}
 48b_2-12c-6a_1&=K\cdot\lambda_1,\\
 2a_2+3r-24b_2-12a_1&=K^2+4K\cdot\lambda_1\,.
\end{align*}
Thus either pair of equalities gives exactly the two remaining conditions.
\end{proof}

\begin{prop}\label{prop:sharp}
Suppose the only data supplied are the coefficients of the series in a test, truncated at a common order in $q$. For the series of Corollary~\ref{cor:finiteG}\textup{(i)}, order three is the smallest order that suffices uniformly. For the enlarged list in \textup{(ii)}, the smallest such order is two. Even allowing all moments and connected series in Theorem~\ref{th:twistedqm}\textup{(i)} at all $g$ does not reduce the order below two.
\end{prop}
\begin{proof}
For the first assertion take $N=1$, $L_1=\mathcal O_S$ and $\mathcal P=\{M\}$. Consider the following two surfaces, writing $E_j$ for the exceptional divisors of each blowup.
\begin{enumerate}
\item Blow up $\PP^2$ at nine distinct points and take $M=\mathcal O_S(E_1-E_2+E_3-E_4)$.
\item For an elliptic curve $C$, blow up $C\times\PP^1$ at six distinct points and take $M=\mathcal O_S(E_1+E_2+E_3)$.
\end{enumerate}
Each blowup at a point raises $e(S)$ by one and lowers $K^2$ by one. Using $E_j^2=K\cdot E_j=-1$ and $E_i\cdot E_j=0$ for $i\ne j$, we find that the tuples $(e(S),K^2,K\cdot\mu,\mu^2)$ are respectively
\[
 (12,0,0,-4)\qquad\text{and}\qquad(6,-6,-3,-3).
\]
Only the first surface satisfies Theorem~\ref{th:twistedqm}\textup{(iii)}. On both surfaces $K\cdot\beta_M=0$ and $\delta_1=-K/2$, so~\eqref{eq:divisor} and~\eqref{eq:independent} give
$F_{L_1}^{(1)}=\kappa_M(A_1,B_M)=0$. Also $a_1=b_1=0$, and Lemma~\ref{lem:finiteGcoeff} gives the same $a_2=-9$ and $b_2=1/4$ in both cases. Thus the original list through $q^2$ cannot distinguish them.

For the second assertion take $S=C\times\PP^1$ itself. Let~$f,h$ be the pullbacks of point divisors from~$\PP^1,C$, respectively. Then~$f^2=h^2=0$, $f\cdot h=1$ and~$K=-2f$. Take~$N=1$, $L_1=\mathcal O_S$ and~$\mathcal P=\{\mathcal O_S(-f)\}$. The intersection conditions hold for~$M=\mathcal O_S$ and fail for~$M=\mathcal O_S(h-f)$ since then~$K\cdot\mu=-2$.

On~$X_1=S$ we have~$T_1(P)=TS\otimes P$. For the allowed~$P$ the roots are~$-f,f$, so all specified insertions of positive index vanish, including those from~$L_1$. The two choices of~$M$ give roots~$(0,2f)$ and~$(h-f,h+f)$ for~$T_1(M)$. In both cases the square of the first Chern class and the second Chern class vanish. Thus the codimension-two part of~$\T_z(T_1(M))$ vanishes identically in~$z$, which also handles lists of ranks. Every nonempty list has zero constant term in~$q$, so normalization leaves the linear coefficient unchanged and the connected series has the same linear coefficient as the moment. All these coefficients vanish for both choices of~$M$.
\end{proof}

\appendix
\section{Supplementary calculations}\label{sec:supp}
\subsection{The untwisted denominator and rank insertions}
For a coherent sheaf $\mathcal G$ on a smooth projective variety $X$, let $H^b(X,\mathcal G)$ denote sheaf cohomology and $\chi(\mathcal G)=\sum_b(-1)^b\dim H^b(X,\mathcal G)$ its Euler characteristic. With $\Omega_X^a$ the sheaf of holomorphic $a$-forms, put $h^{a,b}(X)=\dim H^b(X,\Omega_X^a)$. Recall $s(u)=2\sinh(u/2)/u$ with $s(0)=1$ and put $v=e^{-z}$. Write $P(q,z)$ for the denominator of~\eqref{eq:moment}. The identity
\begin{equation*}
 Q_z(x)=\frac{zx(1-v e^{-zx})}{(1-v)(1-e^{-zx})}
\end{equation*}
gives by Hirzebruch--Riemann--Roch
\begin{equation*}
 \int_{X_n}\T_z(T_n)=s(z)^{-2n} v^{-n}\sum_{a,b}(-1)^{a+b}v^a h^{a,b}(X_n)\,.
\end{equation*}
Rescaling the Chern roots contributes $z^{2n}$ in top degree, and $(z/(1-v))^{2n}=s(z)^{-2n}v^{-n}$. Specializing the normalized Hodge polynomial product of G\"ottsche~\cite[(2.2), Theorem 2.1]{GGS} at~$(v,1)$ and replacing~$q$ by~$q/s(z)^2$ gives
\[
 P(q,z)=\prod_{m\ge1}\prod_{a,b=0}^2
 \left(1-v^{a-1}\big(q/s(z)^2\big)^m\right)^{(-1)^{a+b+1}h^{a,b}(S)} .
\]
In the logarithm of this product, the Hodge numbers contribute at each multiplicity $d\ge1$ the factor
\[
 \sum_{a,b}(-1)^{a+b}h^{a,b}(S)v^{d(a-1)}
 =v^{-d}\chi(\mathcal O_S)-\chi(\Omega_S^1)+v^d\chi(K_S).
\]
Serre duality gives $\chi(K_S)=\chi(\mathcal O_S)$, so
\begin{equation}\label{eq:den}
 \log P=\sum_{m,d\ge1}\frac{q^{md}}{d}\,s(z)^{-2md}
 \left(2\chi(\mathcal O_S)\cosh(dz)-\chi(\Omega^1_S)\right)\,.
\end{equation}
A source $t$ for a tautological rank replaces $q$ by $qe^t$ in the unnormalized partition function, since $\ch_0(L^{[n]})=n$. For a tangent rank the substitution is $qe^{2t}$. Thus a cumulant of $R\ge1$ ranks, $h$ of them tangent, is $2^h\D^R\log P$. In~\eqref{eq:den} the term with $(md)^i$ from $\exp(-2md\log s(z))$ has order at least $2i$ in $z$. The hyperbolic cosine contributes a factor $d^{2j}$ at order $2j$, and the term involving $\chi(\Omega_S^1)$ uses $j=0$. After the $R$ derivatives, the powers of $m,d$ at order $2g$ are therefore
\[
 R+i,\qquad R+i+2j-1,\qquad i,j\ge0,\quad i+j\le g .
\]
These exponents are nonnegative and of opposite parity. By~\eqref{eq:Lambert} the bound is $2R+2i+2j\le 2R+2g$, with even parity.

For a nonempty list of positive indices, adjoining $r_0$ ranks, $h$ of them tangent, acts on its connected series by $2^h\D^{r_0}$. Indeed the logarithm of the denominator is independent of the positive-index sources. Lemma~\ref{lem:deriv} therefore preserves the asserted multiple $q$-zeta estimates on adjoining ranks. Section~\ref{sec:transfer} treats ranks directly as insertions, including for Theorem~\ref{th:qin}.

\subsection{A two-vertex example}\label{sec:example}
We illustrate the arithmetic test for two vertices of indices~$(1,1)$. The two marks may lie on the same vertex. One can compute the entire positive-mode sum directly, without separating the endpoint. Recall that $S_{++}$ is the sum with both marked modes positive and $\mathcal B$ is the sum in~\eqref{eq:bracket} with half weight at equality. For this list $W=6$. In the level variables $d,e$ and multiplicities $n,m$ define
\begin{equation}\label{eq:exampleP}
 P_{(1,1)}=-2e(nd^2+me^2)+2en\big(em-(d-e)n\big).
\end{equation}
We will show that $S_{++}=\mathcal B(P_{(1,1)})$. With $\Lambda=dn+em$ and the substitutions of Section~\ref{sec:arith}, we have $P_{(1,1)}-P_{(1,1)}^t+P_{(1,1)}^{st}=-4de\Lambda$, so Lemma~\ref{lem:three} applies. Indeed $P_{(1,1)}(d,d,n,m)=-2d^3(n+m)+2d^2nm$ is symmetric in $n,m$. In~\eqref{eq:Pfull} the separable part of the endpoint is kept outside~$\mathcal B$. We compare the two polynomials below.

\paragraph{The two positions of the marks.} Use the field $\Phi$ and Euler derivative $\partial$ of~\eqref{eq:phi}. Write $p(x)=\sum_{n>0}\rho(n)x^n$ for its positive part. Let $\mathcal R$ act on the mode $x^n$ by multiplication by $n(\rho(n)-1/2)$ for $n\ne0$, and by zero for $n=0$. This averages the two edge orders. With both marks at one end the two choices of vertex cancel the factorial $2!$ at the opposite end. A cut term with one other positive leg has zero constant term, since it would pair two positive modes. Thus this part is $\CT_x p^2\mathcal R(\Phi^2)$. For distinct endpoints each factor is $p\Phi+\partial p$ and there are two assignments. For this example set $a=n+m$, $\tau_j=q^j/(1-q^j)$ and $h_j=1+2\tau_j$ for $j>0$. Summing over $n,m>0$ gives $S_{++}$ with summand
\[
 \rho(n)\rho(m)\left[
 \tau_a\frac{ah_a(a-h_a)}2-\tau_n \tau_m m(m+h_m)
 -\tau_n \tau_a\big(2n\rho(n)+(n-m)(a+h_a)\big)\right].
\]
Indeed the inward residues in~\eqref{eq:local} give
\[
 \CT_x x^j\Phi^2=\sum_{i>0}q^{ij}(j-2i+1)=\tau_j(j-h_j)\qquad(j>0).
\]
The multiplier of $\mathcal R$ at $-a$ is $ah_a/2$, producing the first term. For distinct endpoints take $q<|x|<|y|<1$. Taking the $x$ constant term by inward residues of $x^ny^m(\Phi(x)+n)(\Phi(y)+m)(\partial\Phi)(x/y)\,\dd x/x$ gives
\[
 \tau_n y^m(\Phi(y)+m)
 \left[-\partial\Phi(y)+y^n\{n\Phi(y)+n\rho(n)+n^2+\partial\Phi(y)\}\right].
\]
The first term comes from $x=q^i$ and the second from $x=q^i y$ for $i\ge1$. At the latter pole use the local coordinate $u=\log(x/(q^iy))$. Then $(\partial\Phi)(x/y)$ has leading term $u^{-2}$ and no $u^{-1}$ term. Differentiating the other factors and summing uses $\sum_{i>0}i q^{in}=\tau_n\rho(n)$. For the $y$ constant term we have
\[
 \CT_y y^j\partial\Phi=j\tau_j,\qquad
 \CT_y y^j\Phi\partial\Phi=-\frac j2\tau_j(j-h_j)
\]
by integration by parts. Doubling for the two assignments gives the last two terms inside the brackets.

\paragraph{Extraction of the two levels.}
Keep $X=q^n$ and $Y=q^m$ formally independent until after extracting $[X^dY^e]$. In the first term $\tau_a=XY/(1-XY)$, and the coefficients of $(XY)^j$ in $\tau_a h_a$ and $\tau_a h_a^2$ are $2j-1$ and $2j^2-2j+1$ for $j\ge1$. The factor $\rho(n)\rho(m)$ sums these coefficients up to $\min(d,e)$. For $d\ge e$ the coefficient of the first term inside the full summand is
$a(a e^2-e(2e^2+1)/3)/2$. The second gives $-de\,m(m+e)$. For the third, take minus the sum of
\[
 (d-j)\{n(d-j+1)+(n-m)(a+2j-1)\}
\]
from $j=1$ to $e$. To include $d<e$, add the coefficient with $(d,n)$ and $(e,m)$ exchanged. Both sums still stop at $e=\min(d,e)$. For the third term this means adding
\[
 -\sum_{j=1}^e(e-j)\{m(e-j+1)+(m-n)(a+2j-1)\}.
\] Summing $1,j,j^2$ yields
\[
 -2d^2en-2den^2-2e^3m+2e^2mn+2e^2n^2,
\]
which factors as in~\eqref{eq:exampleP}. The half diagonal in~\eqref{eq:bracket} compensates for the second copy when $d=e$.

\paragraph{The strict sum and the diagonal.}
The first part of~\eqref{eq:exampleP} is $-2e\Xi$ in the notation of Section~\ref{sec:criterion}. Lemma~\ref{lem:twolevels} applies to this polynomial. On the strict range of~\eqref{eq:bracket} the involution
\begin{equation}\label{eq:conj}
 (d,e,n,m)\longmapsto(n+m,n,e,d-e)
\end{equation}
preserves the exponent and negates the second part. Indeed~\eqref{eq:conj} fixes $en$ and negates $em-(d-e)n$. Grouping by $N=n+m$ on $d=e$, the half diagonal of the second part gives $\sum_{d,N>0}d^2(N^3-N)q^{dN}/6$, covered by~\eqref{eq:Lambert}. 

The two summands of~\eqref{eq:exampleP} do not coincide with the two choices of marked vertices. In the polynomial for coincident endpoints the coefficient of $n^2$ is $e^2$ after the two orders are combined. In~\eqref{eq:exampleP} it is $-2de+2e^2$, so distinct endpoints contribute $e^2-2de$. This coefficient is not divisible by $d^2$. Every input polynomial in Lemma~\ref{lem:twolevels} has its $n^2$ coefficient divisible by $d^2$, since each occurrence of $n$ brings at least one factor of $d$. Thus the lemma cannot be applied directly to the polynomial for distinct endpoints.

\paragraph{Comparison with the endpoint calculation.}
Write~$P_A=P_{(1,1)}$ for~\eqref{eq:exampleP} and~$P_*=[t_1t_2](P_{\rm loc}+P_{\rm end})$ for~\eqref{eq:Pfull} at the same indices. We will show that
\begin{equation}\label{eq:exampledifference}
 P_*-P_A=4de\Lambda\,.
\end{equation}
Both labels enter the fields and inverses through~$T(y)=(t_1+t_2)y$. We can therefore compute with~$T(y)=\tau y$ through degree two in an auxiliary variable~$\tau$ and use~$[t_1t_2]=2[\tau^2]$. Write~$w_0=w|_{\tau=0}$. By~\eqref{eq:inverseflow} and the reflection~$w_0(1-y)=-w_0(y)$ of Section~\ref{sec:one},
\begin{equation*}
 w_0=-y^{-1}-\tfrac12y^{-2}+O(y^{-3}),\qquad w-w_0=O(y^{-2})\,.
\end{equation*}

For the local term use the positions~$(x_1,x_2,x_3)=(0,d,e)$ of~\eqref{eq:paths} and put~$p=n+m$. For~$i=1,2,3$ define the following functions of the segment~$j$ and time~$u$.
\begin{equation*}
 r_i=j-1-x_i+u,\qquad s_i=(j-1)r_i-\frac{(j-x_i-1)(j-x_i)}2\,.
\end{equation*}
Summing the shifts in~\eqref{eq:inverseflow} gives~$W_i=w(y+x_i)+\tau(r_i y+s_i)$. In the first summand of~\eqref{eq:localform} the factor~$(\Theta(1+B_-))_+$ has linear coefficient~$y+j-1+n$ and quadratic coefficient constant in~$y$. Write~$R=A_-'C/p+AC_+'/m$ for the other factor. Since~$R|_{\tau=0}=O(y^{-2})$, the quadratic coefficient of the first factor gives no residue. The two coefficients of~$R$ needed here are
\begin{equation*}
 [\tau y^{-1}]R=n r_3,\qquad
 [\tau y^{-2}]R=p s_1-m s_3-\frac{p(p-1)}2(r_1+r_3)-m(1-n)r_3\,.
\end{equation*}
Indeed~$A|_{\tau=0}=1-p/y+p(p-1)/(2y^2)+O(y^{-3})$ and~$[\tau]A=p(r_1y+s_1+O(y^{-2}))A|_{\tau=0}$. For~$C$ use~$C|_{\tau=0}=1+m/y+O(y^{-2})$ and~$[\tau]C=-m(r_3 y+s_3+O(y^{-2}))C|_{\tau=0}$.

Multiply the first coefficient by~$j-1+n$ and add the second. Adding the contribution with~$(d,n)$ and~$(e,m)$ exchanged in~\eqref{eq:localform} and integrating the resulting affine function of~$u$ gives
\begin{align*}
 2[t_1t_2]\int_0^1\ell_1\,\dd u
 &=\Xi+(d-e)(n^2-m^2)+(1-2j)(dm+en+p^2)\\
 &\quad +p(3j^2-3j+1)\,.
\end{align*}
The last two factors in~$j$ are~$(j-1)^2-j^2$ and~$j^3-(j-1)^3$. Taking the negative sum from~$1$ to~$e$ as in~\eqref{eq:Ploc} yields
\begin{align*}
 [t_1t_2]P_{\rm loc}&=-e\Xi-e(d-e)(n^2-m^2)+e^2(dm+en+p^2)-pe^3\\
 &=P_A+de(\Lambda+n^2+m^2)\,.
\end{align*}

Put~$U=dy+d(d-1)/2$. By~\eqref{eq:KJ} we have~$\Delta_d=w(y)-w(y+d)+\tau U$. Hence
\begin{align*}
 K_d|_{\tau=0}=J_d|_{\tau=0}&=1-nd\,y^{-2}+O(y^{-3}),\\
 [\tau]K_d&=nU-n^2d^2y^{-1}+O(y^{-2}),\qquad
 [\tau^2]K_d=\tfrac12n^2U^2+O(1)\,.
\end{align*}
Since~$K_d-J_d=e^{nw}\big((e^{-nw_{0,1-d}})_+-1\big)$ and~$[\tau](e^{-nw_{0,1-d}})_+=nU+n^2d$, we obtain
\begin{equation*}
 [\tau y^{-1}]J_d=-n^2d^2-[y^{-1}]e^{nw_0}(nU+n^2d)
 =\frac{n^2d(n-d)}2\,.
\end{equation*}
Each coefficient of~$J_d'$ is~$O(y^{-2})$. Pairing its constant and linear terms in~$\tau$ with the quadratic and linear terms of~$K_e$ gives
\begin{equation*}
 \frac{2}{nm}[\tau^2]\Res_y J_d'K_e=2de^2m+nde(d-n)\,.
\end{equation*}
Adding the exchanged term in~\eqref{eq:endremainder} gives~$[t_1t_2]P_{\rm end}=de(3\Lambda-n^2-m^2)$. This proves~\eqref{eq:exampledifference}.

By symmetry and the half weight on the diagonal, $\mathcal B(de)=Z(2)^2/2$. Applying~$\D$ inserts~$\Lambda$ in the summand. Comparing the two formulas for~$S_{++}$ at the end of Section~\ref{sec:primitive} and in this example now gives
\begin{equation*}
 [t_1t_2]\Res_y\mathcal K\widehat\Psi_1'
 =\mathcal B(P_*)-\mathcal B(P_A)=4Z(2)\D Z(2)\,.
\end{equation*}
Thus~$S_{++}=\mathcal B(P_*)-4Z(2)\D Z(2)=\mathcal B(P_A)$. Under the substitutions of~\eqref{eq:subs}, $\Lambda$ is invariant and the three-term combination of~$de$ is~$de$. Consequently
\begin{equation*}
 P_*-P_*^t+P_*^{st}=0,\qquad P_A-P_A^t+P_A^{st}=-4de\Lambda\,.
\end{equation*}
The factor~$d-e$ in~\eqref{eq:weakkernel} applies to the first combination.

\subsection{A nonzero three-term combination}\label{sec:sixexample}
Take a single vertex of index~$6$ and write~$P$ for~\eqref{eq:Pfull} with this list. With~$\Lambda=dn+em$ and~$\Xi=d^2n+e^2m$ we obtain
\begin{equation}\label{eq:sixcombination}
 P-P^t+P^{st}=\frac{de(d-e)}{240}\big(3\Xi-2(d+e)\Lambda\big)\,.
\end{equation}
Here~$T(y)=t_1 y^6/720$. Put~$Y=y-1/2$ and write~$w_0=w|_{t_1=0}$. For each positive integer~$d$ define
\begin{equation*}
 D_d=w_0(y)-w_0(y+d),\qquad F_d=\frac1{720}\sum_{i=0}^{d-1}(y+i)^6\,.
\end{equation*}
By~\eqref{eq:KJ}, $\Delta_d|_{t_1=0}=D_d$ and~$[t_1]\Delta_d=F_d+O(Y^{-3})$, since the difference of translates of~$[t_1]w=O(Y^{-2})$ starts at~$Y^{-3}$. In~\eqref{eq:finalkernel} integrate the derivative of~$[t_1]K_d$ by parts. The strictly negative corrections to~$F_d,F_e$ give no residue since~$D_d,D_e$ have only negative powers. Put~$H=F_d D_e'-F_e D_d'$. Translation preserves the residue, so we get
\begin{equation*}
 P-P^t+P^{st}=\Res_Y H\exp(nD_d+mD_e)\,.
\end{equation*}

First we show that~$\Res_Y H=0$. Write~$D_e'$ as a telescoping sum of~$e$ consecutive differences of~$w_0'$. Translating the variable in each residue gives
\begin{equation*}
 720\Res_y F_d D_e'=\sum_{i=0}^{d-1}\sum_{h=0}^{e-1}
 \Res_y\big((y+i-h)^6-(y+i-h-1)^6\big)w_0'(y)\,.
\end{equation*}
Under~$y\mapsto1-y$, the derivative~$w_0'$ is invariant by reflection. The polynomial difference changes sign and exchanges~$i,h$. The residue also changes sign, so the sum is symmetric in~$d,e$.

It remains to compute the positive powers of~$H$. Since~$w_0$ is odd in~$Y$, write~$w_0=-Y^{-1}+\alpha Y^{-3}+O(Y^{-5})$. Expansion of the shifts and summation of the first two powers of~$i+1/2$ give
\begin{align*}
 D_d&=-dY^{-2}+d^2Y^{-3}+(3\alpha d-d^3)Y^{-4}+O(Y^{-5}),\\
 720F_d&=dY^6+3d^2Y^5+(5d^3-5d/4)Y^4+O(Y^3)\,.
\end{align*}
In~$F_d D_e'-F_e D_d'$ the cubic terms and the terms involving~$\alpha$ at degree one cancel. Thus
\begin{align*}
 H&=de(d-e)\left(\frac{Y^2}{80}+\frac{(d+e)Y}{120}\right)+O(1),\\
 \exp(nD_d+mD_e)&=1-\Lambda Y^{-2}+\Xi Y^{-3}+O(Y^{-4})\,.
\end{align*}
Taking the residue gives~\eqref{eq:sixcombination}. At~$(d,e,n,m)=(2,1,1,1)$ the value is~$2(15-18)/240=-1/40$.

\subsection{Sharp weights for odd one-point series}\label{sec:oddcusp}
Radial limits distinguish the top weight in Theorem~\ref{th:main}. Comparing different roots of unity also detects failure of quasimodularity without a weight restriction.

\begin{prop}\label{prop:oddcusp}
Let~$S$ be a smooth complex projective surface, let~$L,M$ be line bundles on~$S$, and put~$k=2r+1$ for an integer~$r\ge0$. For every primitive~$c$th root of unity~$\xi$, including~$\xi=1$ when~$c=1$, we have
\begin{equation}\label{eq:oddcusp}
 \lim_{t\downarrow0} t^{k+2} F^{(k)}_{S,L;M}(\xi e^{-t})
 =\frac{(r+1)(K\cdot\beta_M)}{c^{k+2}} A_r,\qquad
 A_r=\sum_{j=0}^r\frac{(-1)^j\pi^{2j}}{(2j+1)!}\zeta(2r+3-2j)\,.
\end{equation}
Here~$(-1)^r A_r>0$. If~$K\cdot\beta_M=0$, the series belongs to~$\QM_{\le k+1}$. Otherwise it belongs to~$\qspace{k+2}$ but to neither~$\qspace{k+1}$ nor~$\QM$.
\end{prop}

\begin{proof}
Apply~\eqref{eq:centerinterp} at~$h=0$ with~$\delta=\lambda-K/2$. The term~$H_k(1)$ requires exactly one mark, with factor~$\int_S K(1+\beta_M/2)^{k+1}=(r+1)K\cdot\beta_M$ by~\eqref{eq:geo}. The term~$H_{k-1}(\delta)$ is unmarked, since the index is even and the label leaves room for at most one mark. The shift by two, when present, requires a mark and has no room for it. Thus
\begin{equation*}
 F^{(k)}_{S,L;M}=(r+1)(K\cdot\beta_M)S_{(k)}+R,\qquad R\in\QM_{\le k+1}\,.
\end{equation*}
The unmarked remainder~$R$ also belongs to~$\qspace{k+1}$ by Section~\ref{sec:zero}.

For integers~$\ell>h\ge0$ we use the limit
\begin{equation}\label{eq:oddlimit}
 \lim_{t\downarrow0}t^{\ell+1}\sum_{n,d\ge1}n^h d^\ell \xi^{nd}e^{-tnd}
 =\ell!\,c^{h-\ell-1}\zeta(\ell+1-h)\,.
\end{equation}
Indeed~$\sum_{d\ge1}d^\ell x^d$ is obtained by applying~$(x\partial_x)^\ell$ to~$x/(1-x)$. For fixed~$n$ only~$c\mid n$ gives a pole at the limit, contributing~$\ell!\,n^{h-\ell-1}$. The same rational function gives~$\sup_{v>0}v^{\ell+1}\sum_{d\ge1}d^\ell e^{-vd}<\infty$, so a constant times~$n^{h-\ell-1}$ dominates the scaled sum over~$d$. This proves~\eqref{eq:oddlimit} by dominated convergence. In particular every element of~$\QM_{\le v}$ is~$O(t^{-v})$ by~\eqref{eq:evenqm} and the definitions of the generators.

In~\eqref{eq:oddone}, the coefficient of~$d^\ell$ in~$\Res_Y B_{k,d}\nabla_d^b$ belongs to~$\E$ with bound~$k+2-b-\ell$. Indeed~$B_{k,d}$ has degree at most~$k+1$ in~$Y,d$, and~$\nabla_d$ has bound~$-1$ by the inverse calculation in Section~\ref{sec:one}. Both are divisible by~$d$ coefficientwise, so~$\ell\ge b+1$. By~\eqref{eq:oddlimit} with~$h=b-1$, the contribution is~$O(t^{-(k+3-b)})$. Thus only~$b=1$ can contribute to the limit.

To evaluate~\eqref{eq:oddtranslate}, let~$q=\xi e^{-t}$. The Laurent expansion~\eqref{eq:local} at the pole~$q$ gives, coefficient by coefficient,
\begin{equation*}
 t\big(\Phi(qe^{tu})-\tfrac12\big)
 \longrightarrow -\frac1u+2\sum_{\substack{a\ge2\\a\ {\rm even}}}
              \frac{\zeta(a)}{c^a}u^{a-1}
 =-\frac{\pi}{c}\cot\frac{\pi u}{c}\,.
\end{equation*}
Here we used~\eqref{eq:oddlimit} and the partial fraction expansion of the cotangent. The identities of coefficients established for real~$q$ extend to~$|q|<1$ by their convergent series. Inverting at the pole uses only finitely many coefficients at each order, with leading term fixed. Thus
\begin{equation*}
 t^{-1}w_\circ(Y/t)\longrightarrow
 -\frac{c}{\pi}\arctan\frac{\pi}{cY},\qquad
 t^{2j}\varpi_j\longrightarrow\frac{(-1)^{j+1}(\pi/c)^{2j}}{2j+1}\,.
\end{equation*}
In the inner sum of~\eqref{eq:oddtranslate} only its leading term~$d^{k-2j+1}/(k-2j+1)$ survives after scaling. By~\eqref{eq:oddlimit} with~$h=0$ the resulting limit for~$t^{k+2}S_{(k)}$ is
\begin{equation*}
 \frac1{c^{k+2}}\sum_{j=0}^r
 \frac{\binom{k}{2j}(k-2j)!}{k!}
 \frac{(-1)^j\pi^{2j}}{2j+1}\zeta(k-2j+2)
 =\frac{A_r}{c^{k+2}}\,.
\end{equation*}

For the sign, let~$P_r(x)=\sum_{j=0}^r(-1)^j x^{2j+1}/(2j+1)!$. Taylor's formula with integral remainder gives, for~$x>0$,
\begin{equation*}
 (-1)^r(P_r(x)-\sin x)=\int_0^x\frac{(x-v)^{2r}}{(2r)!}(1-\cos v)\,\dd v>0\,.
\end{equation*}
At~$x=\pi m$ the sine vanishes. Summing with weights~$1/(\pi m^{k+3})$ for integers~$m\ge1$ gives~$(-1)^r A_r>0$. Every word of weight~$v$ is~$O(t^{-v})$ at~$q=e^{-t}$, since~$x^s p_s(e^{-x})/(1-e^{-x})^s$ is bounded for~$x>0$ and~$\sum_{n\ge1}n^{-s}$ converges for each letter. When~$K\cdot\beta_M\ne0$, the nonzero limit at~$c=1$ therefore excludes~$\qspace{k+1}$.

Finally take~$\xi=e^{2\pi\mathrm i/c}$ and~$\tau=1/c+\mathrm i t/(2\pi)$. The transformation~$\gamma u=u/(cu+1)$ sends~$u=-1/c+2\pi\mathrm i/(c^2t)$ to~$\tau$. For~$a=2,4,6$ the transformations in Lemma~\ref{lem:mellin} and periodicity give
\begin{equation*}
 \mathsf E_a(\tau)=\left(\frac{2\pi\mathrm i}{ct}\right)^a
             +\mathbf1_{a=2}\frac{12}{t}+O(e^{-\epsilon_c/t})
\end{equation*}
for some~$\epsilon_c>0$, since~$\gamma$ is inversion, translation by~$-c$, and inversion again. Consequently the coefficient of~$t^{-k-2}$ for any fixed element of~$\QM$ has the form~$P(c^{-2})$ for a polynomial~$P$ independent of~$c$. It cannot equal a nonzero constant times~$c^{-k-2}$ for all positive integers~$c$, since~$k+2$ is odd. This proves the last assertion.
\end{proof}

\paragraph{The quadric and the heat kernel.}
On~$S=\PP^1\times\PP^1$ with~$L=\mathcal O(-1,-1)$ and~$M=\mathcal O_S$, the limit at~$c=1$ is~$-8(r+1)A_r$. Since the coefficient of~$\zeta(2r+3)$ in~$A_r$ is one, these limits recover the odd zeta values successively, starting with~$A_0=\zeta(3)$.

The generating function of the constants~$A_r$ has a heat kernel interpretation. Following Liu's treatment of the square map~\cite[p.~536, after Proposition~4]{Liu}, take~$G=\mathrm{SU}(2)$ with its unit round three-sphere metric and probability Haar measure~$\dd g$. Write~$p_u$ for the heat kernel at the identity at time~$u>0$ relative to this measure. For the identity matrix~$I$ put
\begin{equation*}
 Z_{\rm heat}(u)=\int_{G^3}p_u\big(g_1^2g_2^2g_3^2(-I)^{-1}\big)\,\dd g_1\,\dd g_2\,\dd g_3\,.
\end{equation*}
For~$m\ge1$ let~$\chi_m$ be the character of~$\rho_m=\operatorname{Sym}^{m-1}\mathbb C^2$. At distance~$\theta$ from~$I$, one has~$\chi_m(\theta)=\sin(m\theta)/\sin\theta$. Applying the radial Laplacian~$-\partial_\theta^2-2\cot\theta\,\partial_\theta$ gives~$(m^2-1)\chi_m$. Since the characters form an orthonormal basis of square-integrable class functions and~$\chi_m(I)=m$, the heat kernel has expansion~$p_u=\sum_{m\ge1}m e^{-u(m^2-1)}\chi_m$. The bound~$|\chi_m|\le m$ gives uniform convergence for each~$u>0$.

The invariant bilinear form induced by the alternating form on~$\mathbb C^2$ has symmetry sign~$(-1)^{m-1}$. The Frobenius--Schur formula in Liu's paper and Schur's lemma give, with our probability normalization,
\[
 \int_G\chi_m(g^2)\,\dd g=(-1)^{m-1},\qquad
 \int_G\rho_m(g^2)\,\dd g=\frac{(-1)^{m-1}}m I_m\,.
\]
Indeed, the second integral is a scalar multiple of the identity~$I_m$ by conjugation invariance, and its trace is the first integral.

The central element~$-I$ supplies the same sign, so the four signs cancel. Taking the trace gives~$Z_{\rm heat}(u)=\sum_{m\ge1}m^{-1}e^{-u(m^2-1)}$. Hence for~$|x|<1$, with the sine quotient defined by continuity at zero,
\begin{equation*}
 \sum_{r\ge0}A_r x^{2r}
 =\frac{\sin\pi x}{\pi x}\sum_{m\ge1}\frac1{m(m^2-x^2)}
 =\frac{\sin\pi x}{\pi x}\int_0^\infty e^{-(1-x^2)u} Z_{\rm heat}(u)\,\dd u\,.
\end{equation*}
The first equality follows by multiplying the sine series by~$\sum_{r\ge0}\zeta(2r+3)x^{2r}$. The majorant~$\sum_{m\ge1}1/(m(m^2-|x|^2))$ justifies termwise integration even though the heat sum diverges at~$u=0$.

\clearpage
\section*{Index of notation}
\addcontentsline{toc}{section}{Index of notation}
\begingroup
\small
\renewcommand{\arraystretch}{1.34}
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llr@{}}
\hline
\textbf{Notation}&\textbf{Meaning}&\textbf{Page}\\
\hline
$K,\,\lambda,\,\mu$ & First Chern classes of $K_S$, $L$ and $M$ & \pageref{nt:K}, \pageref{nt:mu}\\
$Q_z(x),\,\T_z(V)$ & Hirzebruch factor and multiplicative class & \pageref{nt:hir}\\
$\bk,\,D,\,W$ & Tautological indices, their sum and the bound $D+2r$ & \pageref{nt:weights}\\
$\F^{\bk},\,F_g^{\bk}$ & Normalized moment and its coefficient of $z^{2g}$ & \pageref{eq:moment}\\
$C^{\bk},\,C_g^{\bk}$ & Joint cumulant and its coefficient of $z^{2g}$ & \pageref{eq:connected}\\
$Z(\bs),\,|\bs|$ & Multiple $q$-zeta value and weight of its word & \pageref{nt:words}\\
$\qspace{w}$ & Rational span of $Z(\bs)$ with $|\bs|\le w$ & \pageref{eq:filtration}\\
$\eqp{w}{a}$ & Same bound with $|\bs|\equiv a\pmod 2$ & \pageref{eq:filtration}\\
$T_n(M)$ & Diagonal Ext class with twist $M$ & \pageref{eq:ext}\\
$F^{\bk}_{S,L;M},\,C^{\bk}_{S,L;M}$ & Twisted moment and cumulant at $z=0$ & \pageref{eq:twisted}\\
$\mathcal I,\,W_{\mathcal I}$ & Mixed tautological and tangent list and its weight bound & \pageref{nt:mixedw}\\
$M_g(\mathcal I),\,C_g(\mathcal I)$ & Mixed moment and cumulant at order $z^{2g}$ & \pageref{eq:mixedcoeff}\\
$\QM_{\le w}$ & Level-one quasimodular forms of weight at most $w$ & \pageref{nt:qm}\\
$\mathcal J,\,W_{\mathcal J}$ & List with independent Ext twists and its bound & \pageref{eq:extmoment}\\
$\mathsf M_{g,M},\,\mathsf C_{g,M}$ & Moment and cumulant with twist $M$ at order $z^{2g}$ & \pageref{eq:extmoment}\\
$o,\,\beta_P,\,\delta_i$ & Odd Ext index count and divisors $2c_1(P)-K$, $\lambda_i-K/2$ & \pageref{nt:odd}\\
$\D,\,\mathcal V_w$ & Euler derivative in $q$ and the space of sums in Theorem~\ref{th:odd}(iii) & \pageref{nt:der}\\
$A_i,\,B_P$ & Tautological and Ext divisor insertions & \pageref{nt:tests}\\
\hline
$R(f),\,\mathcal B(P)$ & Weakly ordered sum and two-level sum & \pageref{eq:weak}, \pageref{eq:bracket}\\
$G_j(\alpha),\,H_j(\alpha)$ & Tautological operator and its centered form & \pageref{eq:H}\\
$\Phi,\,\partial$ & Leg series and Euler derivative in $x$ & \pageref{eq:phi}\\
$\mathsf L_b,\,\E$ & Lambert series and the algebra generated by the even ones & \pageref{nt:allLam}, \pageref{nt:Lam}\\
$f_s,\,w_{s,j}$ & Field at time $s$ and its local inverse at $q^j$ & \pageref{eq:field}, \pageref{eq:inverse}\\
$S(\chi),\,S_{++}$ & Ordered sum for two marks and its value at $\chi(n)=\mathbf1_{n>0}$ & \pageref{nt:modes}, \pageref{nt:pp}\\
$R_n^M(z),\,\kappa_M$ & Logarithm of the class ratio and total Chern class cumulant & \pageref{eq:ratio}, \pageref{nt:kap}\\
$\mathfrak d,\,\mathfrak d_6$ & Coefficient tests through $q^4$ and $q^7$ & \pageref{nt:dtest}, \pageref{eq:dsix}\\
\hline
\end{tabular*}
\endgroup

\section*{Acknowledgements}
\addcontentsline{toc}{section}{Acknowledgements}
The author thanks Professor Kefeng Liu for his guidance and support as an advisor.

\medskip
\noindent\textbf{Use of artificial intelligence.}
The author used OpenAI Codex (GPT-6.3~Astra) to help review the literature, develop and check proofs, verify calculations, and draft and revise the manuscript. The author takes full responsibility for the content of this paper.

\par\bigskip
\noindent\begin{minipage}{\linewidth}
\small\raggedright
\textbf{Yexu Xing}\\[3pt]
Fudan University, Shanghai, China\\
Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China\\[2pt]
\href{mailto:25114020022@m.fudan.edu.cn}{\nolinkurl{25114020022@m.fudan.edu.cn}}
\end{minipage}
\end{document}